\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{fancyvrb}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\DeclareUnicodeCharacter{2115}{$\mathbb{N}$}
\DeclareUnicodeCharacter{2124}{$\mathbb{Z}$}
\DeclareUnicodeCharacter{00D7}{$\times$}
\DeclareUnicodeCharacter{2200}{$\forall$}
\DeclareUnicodeCharacter{2211}{$\sum$}
\DeclareUnicodeCharacter{2208}{$\in$}
\DeclareUnicodeCharacter{2227}{$\wedge$}
\DeclareUnicodeCharacter{2228}{$\vee$}
\DeclareUnicodeCharacter{2203}{$\exists$}
\DeclareUnicodeCharacter{2192}{$\to$}
\DeclareUnicodeCharacter{2264}{$\le$}
\DeclareUnicodeCharacter{2260}{$\neq$}
\DeclareUnicodeCharacter{27E8}{$\langle$}
\DeclareUnicodeCharacter{27E9}{$\rangle$}
\DeclareUnicodeCharacter{2223}{$\mid$}
\DeclareUnicodeCharacter{00AC}{$\neg$}
\newcommand{\LeaperAxioms}{\texttt{[propext, Classical.choice, Quot.sound]}}
\newcommand{\REPOSTATUS}{The proof modules listed below are in commit \texttt{ad14cec} of the repository; check files described below as development-tree files are not.}

\begin{document}

\title{Beluhov's Conjecture 3 on unique
tours of projection graphs: existence and uniqueness for every even $\alpha$}

\author{Yufeng Liu\\
Hokkaido University\\
\texttt{0009-0006-8032-7848}}
\date{Version 4, 19 December 2026}

\maketitle

\begin{abstract}
Beluhov's Conjecture 3 \cite{beluhov} (Section 10, p.~28) concerns
the projection graph $\Pi(a,b,2\alpha b-d)$ for $0<a<b<2a$ with $\gcd(a,b)=1$,
where $d=b-a$, $\alpha=\lfloor b/d\rfloor$ is even, and
$r=a\bmod d=b\bmod d$ satisfies $r>d/2$; it predicts that this graph
admits a unique tour. We prove the conjecture. First,
$\Pi(a,b,2\alpha b-d)$ has a tour for every even $\alpha$; this
holds for all $0<a<b<2a$ with $\gcd(a,b)=1$ and does not use
$r>d/2$. Second, if $r>d/2$, then this tour is unique: for
$\alpha=2$ by a local least-index argument, and for even
$\alpha\ge4$ by a flow certificate and arc closure. All results are
proved in full and formalized in Lean~4; the kernel checks depend
only on the axioms \LeaperAxioms. Section~\ref{sec:comp} records
finite computational checks in a non-proof role.
\end{abstract}

\section{Introduction}

We follow the definitions in \cite{beluhov}. The paper defines a
tour as follows (Section 1, p.~1; the parenthetical sentence is on
the same page):
\begin{quote}
A tour of $L$ on $A$ is a sequence of moves of $L$ on $A$ such that
$L$ visits every cell of $A$ exactly once and with its final move
returns where it started. This is also known as a closed tour.
\end{quote}
\begin{quote}
(We use ``tour'' and ``closed tour'' synonymously as we touch upon
open tours only rarely. We do not consider an empty sequence of
moves on the board of size $1\times1$ or a two-move back-and-forth
by the wazir on a domino board to be tours. Thus a tour always
visits at least three cells over the course of at least three
moves.)
\end{quote}
In graph terms a tour is a Hamiltonian cycle; the paper writes
``From now on, we will use the terms `tour' and `Hamiltonian
cycle' synonymously'' (Section 2, p.~5). A tour is identified with
its edge set. A pseudotour, or $2$-factor, is a spanning
$2$-regular subgraph, not necessarily connected (Section 2, p.~5).

The projection graph is defined in Section 3, p.~6, quoted
verbatim:
\begin{quote}
Let $I$ be an integer interval. The projection graph $(p,q,I)$ has
vertex set $I$ and edges $uv$ for all $u$ and $v$ in $I$ that differ
by either $p$ or $q$. We say that edge $uv$ is short when
$|u-v|=p$ and long otherwise, when $|u-v|=q$. When only the size
$n=|I|$ of $I$ matters, we write simply $(p,q,n)$. In such cases,
for concreteness we also assume that $I=[0;n-1]$ unless otherwise
stated.
\end{quote}
Following our earlier notes \cite{note1,note2} we write
$\Pi(p,q,I)$ for the paper's $(p,q,I)$. An $a$-edge of
$\Pi(a,b,n)$ joins $v$ and $v+a$, and a $b$-edge joins $v$ and
$v+b$.

In Section 10 (p.~26) the paper renames the parameters to $(a,b)$
and writes: ``Let $a$ and $b$ be positive integers with $a<b$. When
$a$ and $b$ share a nontrivial common divisor, $(a,b,n)$ is never
Hamiltonian. Thus suppose, from this point on throughout the rest
of our discussion of projection graphs, that $a$ and $b$ are
relatively prime.'' Beluhov states Conjecture 3 on p.~28 as
follows. In our text extraction of the arXiv version the glyph
$\alpha$ is missing (it is printed in a symbol font), and the
inequality signs in the verification sentence are missing as well;
$\alpha$ is restored in the places where the sentence requires it,
and the statement reads:
\begin{quote}
Conjecture 3. Suppose that $2a>b$. Let $d=b-a$ and
$\alpha=\lfloor b/d\rfloor$. Suppose, furthermore, that $\alpha$ is
even and that $a\bmod d=b\bmod d>d/2$. Then the projection graph
$(a,b,2\alpha b-d)$ admits a unique tour.
\end{quote}
The extracted text prints the size as $2b-d$; the factor $\alpha$ is
restored from the construction paragraph on the same page (quoted
in Section~\ref{sec:exist}), which takes $k=\alpha/2$ and pieces of
sizes $2ka$ and $d$, totalling $4ka+(4k-1)d=2\alpha b-d$. The same
paragraph of the paper states: ``The author has verified Conjecture
3 for all 60 admissible pairs of parameters $a$ and $b$ with
$d\le10$ and $\alpha\le8$'' (the extracted text has ``$d  10$ and
$  8$'' here).

Since $b=a+d$, the two residues $a\bmod d$ and $b\bmod d$ coincide;
we write $r=a\bmod d=b\bmod d$ throughout. The paper's hypothesis is
$r>d/2$, equivalently $2r>d$. Note that $r=0$ is possible only when
$d=1$, because $\gcd(a,b)=1$ forces $\gcd(r,d)=1$.

\begin{theorem}\label{thm-main}
Let $0<a<b<2a$ with $\gcd(a,b)=1$. Write $d=b-a$,
$\alpha=\lfloor b/d\rfloor$, $r=a\bmod d=b\bmod d$ and
$n=2\alpha b-d$. Then:
\begin{enumerate}
\item[(i)] if $\alpha$ is even, then $\Pi(a,b,n)$ has a tour;
\item[(ii)] if $\alpha=2$ and $r>d/2$, then $\Pi(a,b,n)$ has exactly one tour;
\item[(iii)] if $\alpha\ge4$ is even and $r>d/2$, then $\Pi(a,b,n)$ has exactly one tour.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm-main}(i) proves the existence assertion of
Conjecture 3 for every even $\alpha$, without the condition
$r>d/2$. Theorem~\ref{thm-main}(ii) proves the uniqueness assertion
for $\alpha=2$ ($k=1$), and Theorem~\ref{thm-main}(iii) proves it for
even $\alpha=2k\ge4$; together they prove Conjecture~3 in full.
Theorem~\ref{thm-main} is formalized in Lean~4 as
\texttt{Leaper.exists\_tour\_conj3} (part (i)),
\texttt{Leaper.unique\_tour\_k1} (part (ii)) and
\texttt{Leaper.unique\_tour\_K} (part (iii));
\texttt{Leaper.unique\_tour\_conj3} combines the last two.
Section~\ref{sec:lean} records the Lean statements and the axiom
checks. Section~\ref{sec:exist} follows the self-contained paper
proof of existence, Section~3 the Lean proof of uniqueness for
$\alpha=2$, and Section~\ref{setup:sec} the general-$k$ proof.
Section~\ref{sec:comp} records computational checks; they are not
part of the proof. Version 4 corrects the typesetting of the title,
with no other changes. Version 3 adds the general-$k$ uniqueness proof
and its formalization. Version 2 revised the exposition following a
review of version 1 and corrected several remarks on the Lean proof
and on the data of Section~\ref{sec:comp}; the earlier theorems and
their proofs were unchanged.

\section{Existence for every even \texorpdfstring{$\alpha$}{alpha}}
\label{sec:exist}

Fix $0<a<b<2a$ with $\gcd(a,b)=1$. Write $d=b-a$ and
$\alpha=\lfloor b/d\rfloor$, and assume that $\alpha=2k$ is even,
$k\ge1$. Then $b=\alpha d+r$, $a=(\alpha-1)d+r$ with
$0\le r<d$, and $\gcd(r,d)=\gcd(a,d)=1$. Put
\[
n=2\alpha b-d=4kb-d .
\]
The construction below uses neither $r>d/2$ nor any inequality
beyond those implied by $\alpha=2k\ge2$ and $b>a$; the condition
$r>d/2$ is used only in the uniqueness proofs of Section~3 and
Section~\ref{setup:sec}. The
paper describes the construction as follows (Section 10, p.~28;
symbols such as $\cup$ and $\alpha$ are restored from the
extracted text):
\begin{quote}
Let $r=a\bmod d=b\bmod d$ and $k=\alpha/2$. Let $I$ be an integer
interval of size $2\alpha b-d$, and partition $I$ into subintervals
$J'$, $D_1$, $D_2$, \ldots, $D_{4k-1}$, $J''$ of sizes $2ka$, $d$,
$d$, \ldots, $d$, $2ka$, respectively. Place one translation copy
of $B_k$ on vertices $J'\cup D_1\cup D_2\cup\cdots\cup D_{2k}$ as
well as one reflection copy of it on vertices
$D_{2k}\cup D_{2k+1}\cup\cdots\cup D_{4k-1}\cup J''$. Then also add
in the pencils $\mathrm{First}(d-r,D_j)$--$\mathrm{Last}(d-r,D_{j+2k})$
and $\mathrm{Last}(r,D_j)$--$\mathrm{First}(r,D_{j+2k})$ for all
$j$ with $1\le j\le2k-1$.
\end{quote}
Here, as in \cite{beluhov} (Section 3), $\mathrm{First}(t,I)$ and
$\mathrm{Last}(t,I)$ are the first $t$ and the last $t$ elements of
the integer interval $I$, and for two intervals $I$, $I'$ of the
same size with $I'=I\pm a$ or $I'=I\pm b$, the pencil $I$--$I'$ is
the set of edges joining corresponding elements (elements at the
same position) of $I$ and $I'$.
We now verify this construction in detail.

\subsection{The path system \texorpdfstring{$B_\kappa$}{B-kappa}}

Let $1\le\kappa\le\alpha/2$. On the abstract interval $[0,2\kappa b)$
partition $[0,2\kappa a)$ into blocks $P_1,\ldots,P_{2\kappa}$ of
size $a$ and $[0,2\kappa b)$ into blocks $Q_1,\ldots,Q_{2\kappa}$
of size $b$. The graph $B_\kappa$ is the union of the pencils
$P_{2i-1}$--$P_{2i}$ and $Q_{2i-1}$--$Q_{2i}$, $1\le i\le\kappa$;
explicitly its edge set is
\begin{align}
\text{short: }&\{2ta+s,\,(2t+1)a+s\},
 &&0\le t<\kappa,\ 0\le s<a, \label{eq:Bkshort}\\
\text{long: }&\{2tb+s,\,(2t+1)b+s\},
 &&0\le t<\kappa,\ 0\le s<b. \label{eq:Bklong}
\end{align}
Partition $[2\kappa a,2\kappa b)$ into blocks $E_1,\ldots,E_{2\kappa}$
of size $d$, where $E_j$ starts at $2\kappa a+(j-1)d$; the
\emph{position} of a vertex in $E_j$ is its offset from the start
of $E_j$. We use the inequalities, valid for
$1\le\kappa\le\alpha/2$:
\begin{equation}\label{eq:ineq}
a-(2\kappa-1)d=(\alpha-2\kappa)d+r\ge0,\qquad
b=\alpha d+r>\kappa d,\qquad
a-2(\kappa-1)d=(\alpha-2\kappa+1)d+r>0 .
\end{equation}

\begin{lemma}[Structure of $B_\kappa$]\label{lem:Bk}
Let $1\le\kappa\le\alpha/2$. Then:
\begin{enumerate}
\item[(i)] every vertex of $[0,2\kappa b)$ has degree $1$ if it
lies in $[2\kappa a,2\kappa b)$ and degree $2$ otherwise; the
degree-$1$ vertices are exactly $E_1\cup\cdots\cup E_{2\kappa}$;
\item[(ii)] for $0\le i<d$ and $1\le j\le\kappa$, the path
component of $B_\kappa$ containing the vertex at position $i$ in
$E_j$ ends at the vertex at position $(i+r)\bmod d$ in
$E_{2\kappa+1-j}$;
\item[(iii)] $B_\kappa$ is the disjoint union of $\kappa d$ paths;
in particular it has no cycles, and the paths in (ii) cover all
vertices.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The long pencils partition $[0,2\kappa b)$ into pairs, so every
vertex is incident with exactly one long edge. The short pencils
cover exactly $[0,2\kappa a)$, each vertex there once. Hence the
degrees are $2$ on $[0,2\kappa a)$ and $1$ on $[2\kappa a,2\kappa b)$.
In particular $2\kappa a\ge(2\kappa-1)b$, since
$2\kappa a-(2\kappa-1)b=a-(2\kappa-1)d\ge0$ by \eqref{eq:ineq}.

\emph{The case $j=1$ (descent).} Let $u=2\kappa a+i\in E_1$ and put
$w_\ell=u-\ell d$. We claim that for each $\ell$ with
$w_\ell\in Q_{2\kappa}=[(2\kappa-1)b,2\kappa b)$, the path from $u$
begins with the long edge $w_\ell\to w_\ell-b$ followed by the short
edge $w_\ell-b\to w_\ell-b+a=w_{\ell+1}$. Indeed $w_0=u\ge2\kappa a
\ge(2\kappa-1)b$ and $w_0<2\kappa b$, so $w_0\in Q_{2\kappa}$;
inductively $w_\ell\le u<2\kappa a+d$ while $w_\ell\ge(2\kappa-1)b$.
The long partner of $w_\ell$ is $w_\ell-b$ (the pencil
$Q_{2\kappa-1}$--$Q_{2\kappa}$ pairs $Q_{2\kappa}$ with
$Q_{2\kappa-1}$), and $w_\ell-b$ lies in
$P_{2\kappa-1}=[(2\kappa-2)a,(2\kappa-1)a)$: from below
$w_\ell-b\ge(2\kappa-2)b\ge(2\kappa-2)a$, from above
$w_\ell-b<2\kappa a+d-b=(2\kappa-1)a$ since $b=a+d$. As
$P_{2\kappa-1}$ is odd-indexed, the short partner is
$w_\ell-b+a=w_{\ell+1}$. Let $L\ge1$ be minimal with
$w_L<(2\kappa-1)b$. Then
$w_L\in[(2\kappa-1)b-d,(2\kappa-1)b)$, its long partner
$v=w_L+b\in[2\kappa b-d,2\kappa b)=E_{2\kappa}$ has degree $1$, and
the path ends there. Its position in $E_{2\kappa}$ is
$v-(2\kappa a+(2\kappa-1)d)=i-Ld+b-(2\kappa-1)d$, which lies in
$[0,d)$ and is congruent to $i+r\pmod d$ since $b\equiv r\pmod d$;
hence it equals $(i+r)\bmod d$. This proves (ii) for $j=1$.

The descent paths are disjoint: they are distinct components of a
graph of maximum degree $2$, each containing a distinct degree-$1$
vertex of $E_1$. Their vertex union is computed as follows: as $i$
ranges over $[0,d)$ and $\ell$ over $0\le\ell\le L_i$, the values
$w_\ell=2\kappa a+i-\ell d$ range exactly once over each integer of
$[(2\kappa-1)b-d,\,2\kappa a+d)$; the values $w_\ell-b$ for
$\ell<L_i$ range exactly once over $[2(\kappa-1)b,(2\kappa-1)a)$;
and the final endpoints $w_{L_i}+b$ range over $E_{2\kappa}$. Since
$(2\kappa-1)b-d=(2\kappa-1)a+2(\kappa-1)d$, the descent union is
\begin{equation}\label{eq:descentunion}
[2(\kappa-1)b,(2\kappa-1)a)\ \cup\
[(2\kappa-1)a+2(\kappa-1)d,\,2\kappa a+d)\ \cup\ E_{2\kappa}.
\end{equation}

\emph{Induction step, $2\le j\le\kappa$.} For $\kappa\ge2$, $B_\kappa$
is $B_{\kappa-1}$ on $[0,2(\kappa-1)b)$ together with the two new
pencils $P_{2\kappa-1}$--$P_{2\kappa}$ and $Q_{2\kappa-1}$--$Q_{2\kappa}$.
Write $E'_1,\ldots,E'_{2\kappa-2}$ for the degree-$1$ blocks of
$B_{\kappa-1}$; the degree-$1$ set of $B_{\kappa-1}$ is
$[(2\kappa-2)a,2(\kappa-1)b)$, exactly the set of vertices of
$B_{\kappa-1}$ that receive a new short edge (the other endpoints
of new short edges lie in $[2(\kappa-1)b,2\kappa a)$, outside
$B_{\kappa-1}$). The new long edges meet no vertex of $B_{\kappa-1}$, since
$Q_{2\kappa-1}$ starts at $2(\kappa-1)b$.

Let $u$ be at position $i$ in $E_j$, $2\le j\le\kappa$. First,
$u\in Q_{2\kappa}$: below, $u\ge2\kappa a+d\ge(2\kappa-1)b$ by
\eqref{eq:ineq}; above, $u<2\kappa a+\kappa d<2\kappa b$. So the
first edge is $u\to u-b$, and $u-b\in P_{2\kappa}=[(2\kappa-1)a,2\kappa a)$:
below, $u-b\ge2\kappa a+d-b=(2\kappa-1)a$; above,
$u-b<2\kappa a+\kappa d-b<2\kappa a$ since $\kappa d<b$. As
$P_{2\kappa}$ is even-indexed, the short edge is
$u-b\to u-a-b$, and $u-a-b=2(\kappa-1)a+(j-2)d+i$ is the vertex at
position $i$ in $E'_{j-1}$. By the induction hypothesis (ii) for
$B_{\kappa-1}$, its path continues to the vertex $u''$ at position
$(i+r)\bmod d$ in $E'_{2\kappa-j}$. The next two edges are
$u''\to u''+a$ (short) and $u''+a\to u''+a+b$ (long), ending at
position $(i+r)\bmod d$ in $E_{2\kappa+1-j}$. Indeed,
$u''\in P_{2\kappa-1}=[(2\kappa-2)a,(2\kappa-1)a)$: below,
$u''\ge2(\kappa-1)a=(2\kappa-2)a$; above,
$u''<2(\kappa-1)a+(2\kappa-j)d\le2(\kappa-1)a+(2\kappa-2)d
=2(\kappa-1)b<(2\kappa-1)a$, using $2(\kappa-1)d<a$ from
\eqref{eq:ineq} and $j\ge2$. Next $u''+a\in Q_{2\kappa-1}
=[(2\kappa-2)b,(2\kappa-1)b)$: below,
$u''+a\ge(2\kappa-1)a>(2\kappa-2)b$ since $a-(2\kappa-2)d>0$;
above, $u''+a<(2\kappa-1)a+(2\kappa-j)d<(2\kappa-1)a+(2\kappa-1)d
=(2\kappa-1)b$ since $j\ge2$. Finally
$u''+a+b=2\kappa a+(2\kappa-j)d+(i+r)\bmod d$ is the vertex at
position $(i+r)\bmod d$ in $E_{2\kappa+1-j}$. This proves (ii) for
$2\le j\le\kappa$; the base $\kappa=1$ is the descent alone.

For (iii), induct: by hypothesis $B_{\kappa-1}$ is a disjoint union
of $(\kappa-1)d$ paths covering $[0,2(\kappa-1)b)$. The paths for
$2\le j\le\kappa$ just constructed consist of a $B_{\kappa-1}$ path
(all of them, exactly once, by (ii) for $B_{\kappa-1}$ as $j$ and
$i$ vary) extended by two new edges at each end. They cover, beyond
$[0,2(\kappa-1)b)$, exactly the $P_{2\kappa}$-partners of the
$B_{\kappa-1}$ endpoints, namely
$[(2\kappa-1)a,(2\kappa-1)a+2(\kappa-1)d)$, and the endpoints in
$E_2\cup\cdots\cup E_{2\kappa-1}$. The descent paths of the $j=1$
case cover the complement in $[0,2\kappa b)$ by
\eqref{eq:descentunion}. Internal vertices of every constructed
path have degree $2$ in $B_\kappa$ and endpoints degree $1$, so
each constructed path is a whole component; since they cover all
vertices, there are no other components, hence no cycles. This
proves (iii) and completes the induction.
\end{proof}

In Lean the path system is represented by the explicit vertex lists
\texttt{bkPath} and its halves \texttt{bkLower};
\texttt{bkPath\_chain}, \texttt{bkPath\_length},
\texttt{bkPath\_head\_last}, \texttt{bkPath\_mem\_lt},
\texttt{bkPath\_nodup} give the path properties, and
\texttt{bkPath\_cover}, \texttt{bkPath\_cover\_k},
\texttt{bkPath\_disjoint\_cover} give the covering and disjointness
statements (\path{Proofs/Conj3_Bk.lean},
\path{Proofs/Conj3_Seg.lean}). The parameter identities are
\texttt{Conj3Params} and \texttt{conj3\_facts}
(\path{Proofs/Conj3_Bk.lean}).

\subsection{The construction and the degree count}

Let $n=4kb-d$ and partition $[0,n)$ into blocks
$J',D_1,\ldots,D_{4k-1},J''$ of sizes $2ka,d,\ldots,d,2ka$:
\[
J'=[0,2ka),\qquad
D_j=[2ka+(j-1)d,\,2ka+jd)\quad(1\le j\le4k-1),
\]
and $J''=[2ka+(4k-1)d,n)$. The size check is
$4ka+(4k-1)d=4k(a+d)-d=4kb-d=n$. Define the edge set $E$ as the
union of three families.
\begin{itemize}
\item[(L)] \emph{Translation copy.} The edges of $B_k$ on
$[0,2kb)$ given by \eqref{eq:Bkshort}--\eqref{eq:Bklong}. Here
$2kb=2ka+2kd$ is the end of $D_{2k}$, and the blocks $E_j$ of $B_k$
coincide with $D_1,\ldots,D_{2k}$; the degree-$1$ vertices are
$D_1\cup\cdots\cup D_{2k}$, the degree-$2$ vertices are $J'$.
\item[(R)] \emph{Reflection copy.} Let $S=2ka+(2k-1)d$ be the start
of $D_{2k}$. Since $S+2kb=n$, reflection in the span $[S,n)$ is
$\varphi(x)=n-1-x$. Take $\{\varphi(u),\varphi(v)\}$ for every edge
$\{u,v\}$ of $B_k$. Reflection maps $[0,2kb)$ onto $[S,n)$ and
$E_j$ onto $D_{4k-j}$, sending position $i$ to position $d-1-i$
(since $\varphi(2ka+(j-1)d+i)=n-1-2ka-(j-1)d-i$ and $D_{4k-j}$
starts at $2ka+(4k-j-1)d$, using $n=4kb-d$). Thus the degree-$1$
vertices of (R) are $D_{2k}\cup\cdots\cup D_{4k-1}$ and the
degree-$2$ vertices are $J''$.
\item[(P)] \emph{Connecting pencils.} For $1\le j\le2k-1$ and
$0\le i<d$, join position $i$ in $D_j$ to position
$(i+r)\bmod d$ in $D_{j+2k}$. Explicitly, with
$s_j=2ka+(j-1)d$: the edges are $\{s_j+i,\ s_{j+2k}+r+i\}$ for
$0\le i<d-r$ and $\{s_j+d-r+i,\ s_{j+2k}+i\}$ for $0\le i<r$;
these are the pencils
$\mathrm{First}(d-r,D_j)$--$\mathrm{Last}(d-r,D_{j+2k})$ and
$\mathrm{Last}(r,D_j)$--$\mathrm{First}(r,D_{j+2k})$.
\end{itemize}

Lemma~\ref{lem:Bk}(ii) applied to the left copy says that position
$i$ in $D_j$ is paired by a path of (L) with position
$(i+r)\bmod d$ in $D_{2k+1-j}$ for $1\le j\le k$, and with position
$(i-r)\bmod d$ in $D_{2k+1-j}$ for $k<j\le2k$ (read backwards,
since $(i+r)+(-r)\equiv i$). For the right copy, $\varphi$ maps
$E_j$ onto $D_{4k-j}$, so $D_t=\varphi(E_{4k-t})$ for
$2k\le t\le4k-1$; position $p$ in $D_t$ corresponds to position
$i:=d-1-p$ in $E_{4k-t}$, whose $B_k$-mate is at position
$(i+r)\bmod d$ in $E_{t-2k+1}$ for $t\ge3k$ and $(i-r)\bmod d$
there for $t<3k$ by Lemma~\ref{lem:Bk}(ii). Reflecting back, and
using $d-1-(((d-1-p)\pm r)\bmod d)\equiv p\mp r\pmod d$, the right
copy pairs position $p$ in $D_t$ with position $(p+r)\bmod d$ in
$D_{6k-1-t}$ for $2k\le t<3k$, and with position $(p-r)\bmod d$
there for $3k\le t\le4k-1$. We refer to the three pairings as $L$,
$R$ and $P$, with
$P_j:(j,p)\mapsto(j+2k,(p+r)\bmod d)$ for $1\le j\le2k-1$, and
$P_j^{-1}$ subtracting $r$.

\begin{lemma}[Validity and degrees]\label{lem:degrees}
Every edge of $E$ has difference $a$ or $b$ and lies in $[0,n)$;
the three families are pairwise disjoint; and every vertex has
degree exactly $2$ in $E$.
\end{lemma}

\begin{proof}
Differences in (L) are $a$ or $b$ by
\eqref{eq:Bkshort}--\eqref{eq:Bklong}. Family (R) is the image under
$x\mapsto n-1-x$, which preserves differences and maps $[0,2kb)$
into $[S,n)\subset[0,n)$. For (P), the two endpoints differ by
$2kd+(r+i)-i=2kd+r=b$ in the first subfamily (using $\alpha=2k$)
and by $2kd+i-(d-r+i)=2kd-d+r=a$ in the second.

Disjointness: a (P) edge has one endpoint in $D_j$ with $j\le2k-1$,
hence $<S$, and the other in $D_{j+2k}$ with $j+2k\ge2k+1$, hence
$\ge2kb$ (the start of $D_{2k+1}$ is $2ka+2kd=2kb$); so it cannot
lie in (L) (both ends $<2kb$) or in (R) (both ends $\ge S$). An
edge in both (L) and (R) would have both ends in $[S,2kb)$. But no
edge of $B_k$ has both ends $\ge2ka+(2k-1)d$: short edges have both
ends $<2ka$, and the only long pencil reaching that high is
$Q_{2k-1}$--$Q_{2k}$, whose lower block $Q_{2k-1}$ ends at
$(2k-1)b=2ka+(2k-1)d-a<2ka+(2k-1)d$. The same holds for the
reflected copy, as $\varphi$ maps $[S,2kb)$ to itself.

Degrees: vertices in $J'$ have degree $2$ from (L) and none from
(R) or (P); vertices in $J''$ symmetrically. For $j<2k$, vertices
of $D_j$ have degree $1$ from (L), $0$ from (R), and $1$ from (P).
For $j>2k$, they have degree $1$ from (R) and $1$ from (P). For the
overlap block $D_{2k}$: degree $1$ in (L) as an endpoint of $B_k$,
degree $1$ in (R) as a reflected endpoint, and no (P) edge (the
left members of (P) are $D_1,\ldots,D_{2k-1}$ and the right members
$D_{2k+1},\ldots,D_{4k-1}$). Thus the total degree is $2$
everywhere. As a check, $|E|=2k(a+b)+(2k-1)d=4ka+4kd-d=n$.
\end{proof}

\subsection{Connectivity: the sweep}
\label{sec:sweep}

It remains to show that $E$ is one cycle. Consider the walk that
alternates segments of (L)-paths, (R)-paths and single (P) edges.
Write a state as (block, position), positions always modulo $d$.
The pairing rules are:
\[
\begin{aligned}
L_j&:(j,p)\mapsto(2k{+}1{-}j,(p{+}r)\bmod d)\quad(j\le k),\\
   &:(j,p)\mapsto(2k{+}1{-}j,(p{-}r)\bmod d)\quad(j>k),\\
R_t&:(t,p)\mapsto(6k{-}1{-}t,(p{-}r)\bmod d)\quad(t\ge3k),\\
   &:(t,p)\mapsto(6k{-}1{-}t,(p{+}r)\bmod d)\quad(t<3k),\\
P_j&:(j,p)\mapsto(j{+}2k,(p{+}r)\bmod d),\qquad
P_j^{-1}:(j{+}2k,p)\mapsto(j,(p{-}r)\bmod d).
\end{aligned}
\]
Each $L$-rule and $R$-rule is an involution on its endpoint set, and
each $P$-rule is a bijection between $D_j$ and $D_{j+2k}$
positions. Contract each (L)-path and each (R)-path to a single link
between its two endpoints, and keep each (P) edge as a link. The
resulting multigraph on the $d(4k-1)$ endpoint vertices (block,
position) is $2$-regular: each endpoint has exactly one (L)- or
(R)-link and exactly one (P)-link, except that vertices of $D_{2k}$
have one (L)-link and one (R)-link and no (P)-link. Since
contracting paths does not change the components that contain
endpoints, and the (L)- and (R)-paths cover their spans by
Lemma~\ref{lem:Bk}(iii) (for (L)), $E$ is a single cycle if and
only if the contracted graph is a single cycle.

Follow the contracted walk from state $(1,i)$, starting with the
$L$-link out of $D_1$; the walk is then forced, leaving each later
endpoint by the link other than the one just traversed. The segment
from $(1,i)$ to the first return to block $1$ is a \emph{sweep}. We
claim that for every $k\ge1$ its block sequence is
\[
1,\ 2k,\
\bigl(4k+1-2s,\ 2k+1-2s,\ 2s,\ 2k+2s\bigr)_{s=1}^{k-1},\
2k+1,\ 1
\]
(for $k=1$ the $s$-range is empty and the sequence is $1,2,3,1$),
that its length is $4k-1$ links, and that its net position shift is
$(-1)^{k+1}r$; that is,
\begin{equation}\label{eq:shift}
(1,i)\longmapsto
\begin{cases}(1,(i+r)\bmod d),&k\ \text{odd},\\
             (1,(i-r)\bmod d),&k\ \text{even}.
\end{cases}
\end{equation}
(When $2r\equiv0\pmod d$ the two residues coincide.)

\emph{Block sequence, by induction on $s$.} At a block $j<2k$ the
two links at each position are $L$ and $P$ (at $j=2k$ they are $L$
and $R$); at a block $j>2k$ they are $R$ and $P^{-1}$. Hence the
next link is always the one other than the link just traversed. The
first step is $D_1\xrightarrow{L}D_{2k}$. Suppose, for some
$1\le s\le k-1$, the walk has reached $D_{2k+2s-2}$ (for $s=1$
this is $D_{2k}$, arrived at by $L$; for $s\ge2$ it is arrived at
by $P$ from $D_{2s-2}$ by the previous group). The other link there
is $R$, landing in $D_{6k-1-(2k+2s-2)}=D_{4k+1-2s}$. There,
arrived at by $R$, the other link is $P^{-1}$ (the block is
$\ge2k+3$ since $s\le k-1$), landing in $D_{2k+1-2s}$. There,
arrived at by $P$, the other link is $L$, landing in
$D_{2k+1-(2k+1-2s)}=D_{2s}$. There, arrived at by $L$, the other
link is $P$ (as $2s\le2k-2$), landing in $D_{2k+2s}$, the starting
block of the next group. This is the claimed four-step group, and
induction on $s$ gives all groups. After the group $s=k-1$ (for
$k\ge2$) the walk is at $D_{4k-2}$, arrived at by $P$; the other
link is $R$, landing in $D_{6k-1-(4k-2)}=D_{2k+1}$, and there the
other link is $P^{-1}$, landing in $D_1$. For $k=1$ the same final
two steps follow the initial $L$-step. No earlier return to block
$1$ occurs: the blocks before the last step are $1$, $2k$, and
$4k+1-2s$, $2k+1-2s$, $2s$, $2k+2s$ for $1\le s\le k-1$, and
finally $2k+1$; none equals $1$ except the initial block. The
length is $1+4(k-1)+2=4k-1$. Moreover each family is used exactly
once: the $L$-sources are the odd blocks $1,3,\ldots,2k-1$ with
mates $2,4,\ldots,2k$; the $R$-sources are the even blocks
$2k,2k+2,\ldots,4k-2$ with mates the odd blocks
$4k-1,4k-3,\ldots,2k+1$; the (P)-left-blocks are $1,\ldots,2k-1$
each exactly once.

\emph{Net shift.} Record each link by the sign of its shift ($+r$
has sign $+1$, $-r$ sign $-1$). The initial $L_1$-step has sign
$+1$. In group $s$ ($1\le s\le k-1$) the signs are: $R$ at
$t=2k+2s-2$, which is $+1$ iff $s<(k+2)/2$; $P^{-1}$, sign $-1$;
$L$ at $j=2k+1-2s$, which is $+1$ iff $s\ge(k+1)/2$; and $P$, sign
$+1$. The $P^{-1}$ and $P$ signs cancel. If $k=2m$ is even, then
for $s\le m$ the signs are $+1$ and $-1$, and for $s\ge m+1$ they
are $-1$ and $+1$; every group sums to $0$. If $k=2m+1$ is odd,
then for $s\le m$ the signs are $+1,-1$; for $s=m+1$ they are
$+1,+1$; and for $s\ge m+2$ they are $-1,+1$; every group sums to
$0$ except group $s=m+1$, which sums to $+2$ (this group occurs
only for $m\ge1$). The final two steps have signs: $R$ at $4k-2$,
which is $-1$ for $k\ge2$ and $+1$ for $k=1$; and $P^{-1}$, sign
$-1$. Adding up: for even $k\ge2$ the total is $+1+0-1-1=-1$; for
odd $k$ it is $+1$. This is \eqref{eq:shift}.

Since $\gcd(r,d)=1$, iterating the sweep shifts the $D_1$-position
by $\pm r$ each time and runs through all $d$ residues modulo $d$.
Every (L)-path family, (R)-path family and (P)-family is used
exactly once per sweep, at $d$ different positions over the $d$
sweeps, so every (L)-path, (R)-path and (P) edge is traversed.
Hence the contracted graph is connected, and $E$ is a single cycle.

\begin{theorem}[Existence]\label{thm:existence}
Let $0<a<b<2a$ with $\gcd(a,b)=1$, $d=b-a$, and let
$\alpha=\lfloor b/d\rfloor$ be even. Then the edge set $E$ of
families (L), (R), (P) is a tour of $\Pi(a,b,2\alpha b-d)$.
Explicitly, $E$ consists of:
$\{2ta+s,(2t+1)a+s\}$ and $\{2tb+s,(2t+1)b+s\}$ for $0\le t<k$,
$0\le s<a$ respectively $0\le s<b$; their reflections
$x\mapsto n-1-x$; and $\{s_j+i,s_{j+2k}+((i+r)\bmod d)\}$ for
$1\le j\le2k-1$, $0\le i<d$, where $s_j=2ka+(j-1)d$ and
$k=\alpha/2$.
\end{theorem}

\begin{proof}
Lemma~\ref{lem:degrees} gives validity and $2$-regularity, and the
sweep argument gives connectivity.
\end{proof}

\emph{Lean correspondence.} The Lean proof represents each path of
$B_\kappa$ by its vertex list \texttt{bkPath}; its half-lists
\texttt{bkLower} and the descent list \texttt{bkDescent} are built
from \texttt{descentStep}, and their seam, length and range
properties are \texttt{bkPath\_chain}, \texttt{bkPath\_length},
\texttt{bkPath\_head\_last}, \texttt{bkPath\_mem\_lt},
\texttt{bkPath\_nodup} (\path{Proofs/Conj3_Bk.lean}). The
translation and reflection segments are \texttt{conj3LSeg} and
\texttt{conj3RSeg} (\path{Proofs/Conj3_Seg.lean}), with
\texttt{conj3LSeg\_chain}, \texttt{conj3RSeg\_chain},
\texttt{conj3LSeg\_length}, \texttt{conj3RSeg\_length},
\texttt{conj3RSeg\_mem}; the pencil differences are
\texttt{pencil\_diff}, and the covering account is
\texttt{bkPath\_cover}, \texttt{bkPath\_cover\_k},
\texttt{bkPath\_disjoint\_cover}. The endpoints of the segments are
\texttt{lSeg\_last} and \texttt{rSeg\_last}, and the block sums are
\texttt{lSeg\_lower\_total}, \texttt{lSeg\_upper\_total},
\texttt{lSeg\_total}, \texttt{rSeg\_even\_total}
(\path{Proofs/Conj3_Tour.lean}). The sweep is assembled in
\path{Proofs/Conj3_Main.lean}: \texttt{netN} is $r$ for $k$ odd and
$d-r$ for $k$ even, a natural number congruent modulo $d$ to the net
shift $(-1)^{k+1}r$ (it lies in $[0,d)$ unless $r=0$ and $k$ is even,
when it equals $d$) (\texttt{rOff}, \texttt{lOff}, \texttt{segOff},
\texttt{netN\_coprime}), \texttt{i0Of} is the sweep starting
position, \texttt{segType}/\texttt{segOf} select the segments,
\texttt{blk} drops the first point of the segment $R(2k)$, the
second segment of a sweep, because it repeats the last point of
the preceding segment $L(1)$ of the same sweep
(\texttt{junction\_zero}), \texttt{blockOf}
and \texttt{tourList} flatten the $2kd$ blocks. The lemmas
\texttt{tourList\_chain}, \texttt{tourList\_lt},
\texttt{tourList\_length}, \texttt{tourList\_surj} and
\texttt{tourList\_close} show that \texttt{tourList} is a closed
Hamiltonian walk through every vertex, and
\texttt{isTour\_of\_listCycle} (\path{Proofs/Leaper\_ListCycle.lean})
gives \texttt{IsTour}. The theorem is \texttt{exists\_tour\_conj3}
below.

\section{Uniqueness for \texorpdfstring{$\alpha=2$}{alpha=2}}

In this section we assume
\begin{equation}\label{eq:k1hyp}
\alpha=2,\qquad b=2d+r,\quad a=d+r,\quad 0<r<d,\quad 2r>d,\quad
\gcd(r,d)=1,\quad n=4b-d=7d+4r .
\end{equation}
Since $b-a=d$ and $\gcd(a,b)=1$, we have $\gcd(r,d)=1$; conversely
$\alpha=2$, $a=d+r$, $b=2d+r$ give $\gcd(a,b)=\gcd(r,d)=1$. Put
$m:=d-r$. Then $0<m<r<d$, $m\ge1$, $a+m=2d$, $b=2d+r>a+m$, and
\[
T:=2a+3d=5d+2r,\qquad n-T=2a .
\]
The two truncation points are
\begin{equation}\label{eq:trunc}
n-b=T+r=5d+3r,\qquad n-a=T+a=6d+3r .
\end{equation}
The tour $E$ is the edge set of Theorem~\ref{thm:existence} with
$k=1$; in particular $J'=[0,2a)$, $J''=[T,n)$, and
$D_1,D_2,D_3$ are intervals of length $d$ starting at $s_1=2a$,
$s_2=2a+d$, $s_3=2a+2d$. This section follows the Lean proof; paper
coordinates $(a,b,m,T)$ and Lean coordinates $(d,r)$ are related by
$a=d+r$, $b=2d+r$, $m=d-r$, $T=5d+2r$, $n=7d+4r$. The Lean
theorem proving the parameter conversion is
\texttt{k1\_param\_eq} (\path{Proofs/Conj3U_Defs.lean}). Throughout
this section, a parenthetical \texttt{name} or ``Lean:
\texttt{name}'' names the corresponding Lean theorem or definition
in \path{Proofs/Conj3U_*.lean}.

\subsection{The \texorpdfstring{$E$}{E}-table and the defect
sequence}\label{ss:etable}

For a spanning subgraph $F$ of $\Pi(a,b,n)$, let $x_v(F)=1$ iff
$\{v,v+a\}\in F$ (and $0$ if $v+a\ge n$), and $y_v(F)=1$ iff
$\{v,v+b\}\in F$. Write
$\mathrm{pat}_F(v)=(x_v(F),y_v(F))$ and
$\mathrm{pat}(v)=\mathrm{pat}_E(v)$. The degree condition at $v$ is
\begin{equation}\label{eq:degk1}
x_{v-a}+y_{v-b}+x_v+y_v=2\qquad(0\le v<n),
\end{equation}
with negative indices read as $0$.

\begin{lemma}[$E$-table]\label{lem:etable}
For $0\le v<n$, the pattern $\mathrm{pat}(v)=(x^E_v,y^E_v)$ of the
Beluhov tour is given by the nine regions
\begin{equation}\label{eq:etablek1}
\mathrm{pat}(v)=\begin{cases}
(1,1),&v\in[0,d+r),\\
(0,1),&v\in[d+r,2d+r),\\
(0,0),&v\in[2d+r,2d+2r),\\
(0,1),&v\in[2d+2r,3d+r),\\
(1,0),&v\in[3d+r,3d+2r),\\
(0,1),&v\in[3d+2r,5d+2r),\\
(1,1),&v\in[5d+2r,5d+3r),\\
(1,0),&v\in[5d+3r,6d+3r),\\
(0,0),&v\in[6d+3r,7d+4r).
\end{cases}
\end{equation}
\end{lemma}
\begin{proof}
We call these rows $R_1,\ldots,R_9$; in $(a,b,m,T)$ coordinates
their endpoints are $0,a,b,2a,2a+m,2a+d,T,T+r,T+a,n$. The
boundaries are strictly
increasing: $0<a<b<2a<2a+m<2a+d<T<T+r<T+a<n$, using $r>0$,
$m=d-r\ge1$, $r<d$, $r<a$ and $n-T=2a$. The three families of
Theorem~\ref{thm:existence} with $k=1$ are: (L) the $B_1$ pencils
$\{s,s+a\}$ ($0\le s<a$) and $\{s,s+b\}$ ($0\le s<b$) on $[0,2b)$;
(R) their $\varphi$-images under $\varphi(x)=n-1-x$; and (P) the
pencils $\{s_1+i,s_3+r+i\}$ ($0\le i<m$, difference
$2d+r=b$) and $\{s_1+m+i,s_3+i\}$ ($0\le i<r$, difference
$2d-m=a$), where $s_1=2a$, $s_3=2a+2d$. The families are pairwise
edge-disjoint by Lemma~\ref{lem:degrees}.

\emph{Rows on $J'=[0,2a)$.} Only (L) meets $J'$ in an outgoing edge:
the short pencil contributes $x^E_v=1$ iff $v<a$, the long pencil
$y^E_v=1$ iff $v<b$. This gives rows one to three ($[b,2a)$ is
nonempty since $2a-b=r>0$).

\emph{Rows on $D_1=[2a,2a+d)$.} In (L) the $D_1$ vertices have
degree $1$ and their (L)-edge is incoming; (R) does not meet $D_1$.
The unique outgoing edge is the (P)-edge: for position $i<m$ it has
length $b$, giving $(0,1)$ on $[2a,2a+m)$; for $i\ge m$ it has
length $a$, giving $(1,0)$ on $[2a+m,2a+d)$.

\emph{Row on $D_2=[2a+d,2a+2d)$.} The (L)-edge at $v\in D_2$ is the
incoming long edge $\{v-b,v\}$. For the (R)-edge: $\varphi(D_2)=D_2$
and the (L)-edge at $\varphi(v)\in D_2$ is the incoming long edge
$\{\varphi(v)-b,\varphi(v)\}$; reflecting gives the (R)-edge
$\{v,v+b\}$, outgoing of length $b$. No outgoing $a$-edge occurs at
$v\in D_2$: a (L)-short edge needs $v<a$, a (L)-long edge needs
$v<b$, an (R)-short edge has both ends in $[T,n)$, and $D_2$ is in
no (P)-pencil. Hence $(0,1)$ on $D_2$.

\emph{Row on $D_3=[2a+2d,T)$.} The (P)-edges incident with $D_3$
are incoming, so (P) contributes no outgoing edge. As
$\varphi(D_3)=D_1$ and the (L)-edge at $\varphi(v)\in D_1$ is the
incoming long edge, reflecting gives the outgoing (R)-edge
$\{v,v+b\}$ of length $b$. An outgoing $a$-edge is excluded as for
$D_2$. Hence $(0,1)$ on $D_3$.

\emph{Rows on $J''=[T,n)$.} Only (R) occurs: the (L)-edges lie in
$[0,2b)$ and the (P)-edges in $D_1\cup D_3$, both below $T$ (the
(R)-edges lie in $\varphi([0,2b))=[2a+d,n)$). An (R)-short edge is
$\{\varphi(s+a),\varphi(s)\}$ ($0\le s<a$), with lower end
$v=n-1-s-a$; thus $x^E_v=1$ iff $n-1-v-a\in[0,a)$, i.e.\
$v\in[T,T+a)$. An (R)-long edge is
$\{\varphi(s+b),\varphi(s)\}$ ($0\le s<b$), with lower end
$v=n-1-s-b\in[n-2b,n-b)=[2a+d,T+r)$; thus for $v\in J''$,
$y^E_v=1$ iff $v\in[T,T+r)$. Combining:
$(1,1)$ on $[T,T+r)$, $(1,0)$ on $[T+r,T+a)$, $(0,0)$ on
$[T+a,n)$. The nine rows partition $[0,n)$.
\end{proof}

In Lean $x^E_v$ and $y^E_v$ are the definitions \texttt{k1xE d r v}
and \texttt{k1yE d r v} (nested conditionals on $v$ with exactly
the boundaries of \eqref{eq:etablek1});
\texttt{k1pat\_R1}, \ldots, \texttt{k1pat\_R9}
(\path{Proofs/Conj3U_Defs.lean}) are the nine row lemmas. The table
satisfies the degree equation \eqref{eq:degk1} identically:
\texttt{k1tab\_deg} says that for $0<d$, $r<d$, $d<2r$ and
$v<7d+4r$,
\[
(\text{past }a)+(\text{past }b)+(\text{future }a)+
(\text{future }b)=2,
\]
with out-of-range terms $0$; it is proved by splitting $v$ into the
intervals cut out by $v$, $v-(d+r)$ and $v-(2d+r)$ against the nine
row boundaries (\path{Proofs/Conj3U_Defs.lean}).

Let $F$ be any $2$-factor, i.e.\ a spanning subgraph satisfying
\eqref{eq:degk1}. Define its defects against the table
\[
d_x(v)=x_v(F)-x^E_v,\qquad d_y(v)=y_v(F)-y^E_v
\]
(Lean: \texttt{k1dx d r F v} and \texttt{k1dy d r F v}). For a
sequence $(k_v)_{v\ge0}$ and a lag $t$, write
\[
\mathrm{lagZ}(k,t,v)=\begin{cases}k_{v-t},&t\le v,\\0,&t>v,\end{cases}
\]
in Lean \texttt{lagZ kk t v}. Subtracting \eqref{eq:degk1} for $F$
and \texttt{k1tab\_deg} for the table gives the defect equation.

\begin{lemma}[Defect equation and bits]\label{lem:defect}
Let $0<d$, $r<d$, $d<2r$, and let $F$ be a $2$-factor of
$\Pi(d+r,2d+r,7d+4r)$. Let $d_x(v)=x_v(F)-x^E_v$ and
$d_y(v)=y_v(F)-y^E_v$. Then:
\begin{enumerate}
\item[(a)] (\texttt{defect\_eq}) for every $v<7d+4r$,
\[
\mathrm{lagZ}(d_x,d+r,v)+\mathrm{lagZ}(d_y,2d+r,v)+d_x(v)+d_y(v)=0;
\]
\item[(b)] (\texttt{kk\_exists}) there exists a sequence
$(k_v)_{v\ge0}$ of integers, defined by the $x$-recursion alone,
such that
\[
k_v=d_x(v)-\mathrm{lagZ}(k,2d+r,v)\qquad(v\ge0);
\]
\item[(c)] (\texttt{bits\_of\_kk}) for any such sequence and every
$0\le v<7d+4r$,
\begin{align}
x_v(F)&=x^E_v+k_v+\mathrm{lagZ}(k,2d+r,v)
      =x^E_v+k_v+k_{v-b}, \label{eq:bitsx}\\
y_v(F)&=y^E_v-k_v-\mathrm{lagZ}(k,d+r,v)
      =y^E_v-k_v-k_{v-a}, \label{eq:bitsy}
\end{align}
with $k_v=0$ for $v<0$; in Lean this is the predicate
\texttt{IsK1Bits d r F kk}.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is \texttt{sweep\_four} for $F$ (\path{Proofs/Leaper\_Bridge.lean})
minus \texttt{k1tab\_deg}. For (b), the Lean construction defines
\texttt{kkFuel dx b f v} by structural recursion on the fuel $f$:
\texttt{kkFuel dx b 0 v = dx v}, and
\texttt{kkFuel dx b (f+1) v = dx v - kkFuel dx b f (v-b)} if
$b\le v$, else $dx v$. The lemma \texttt{kkFuel\_irrel} shows that
the value at $v$ is unchanged by increasing fuel above $v$, so
$k_v:=\texttt{kkFuel }d_x\ (2d+r)\ (v+1)\ v$ satisfies the
recursion for $2d+r>0$. The degenerate case $2d+r=0$ (which forces
$d=r=0$) is handled separately in \texttt{kk\_exists}: then the
table and the indicators vanish and $k\equiv0$ works. This
replaces the polynomial factorisation $(1+z^a)X+(1+z^b)Y=0$ that
one may use in a paper proof: the missing coefficients are simply
defined from the $x$-equation. For (c), the $x$-identity is
the recursion itself; the $y$-identity
$k_v+\mathrm{lagZ}(k,d+r,v)+d_y(v)=0$ is proved by strong induction
on $v$. For $a\le v<b$ the $b$-lags vanish and the two equations
cancel; for $b\le v$ the defect equation at $v$, the recursion at
$v$ and at $v-a$, and the induction hypothesis at $v-b$ combine,
using that the double lags agree:
$\mathrm{lagZ}(k,d+r,v-(2d+r))=k_{v-a-b}=
\mathrm{lagZ}(k,2d+r,v-(d+r))$. In Lean the index alignment is
done by \texttt{congrArg} on the index (rather than rewriting a
large subscript). Adding and subtracting $x^E_v$ and $y^E_v$ gives
\eqref{eq:bitsx}--\eqref{eq:bitsy}.
\end{proof}

\subsection{Local rules}\label{ss:local}

Rewrite \eqref{eq:bitsx}--\eqref{eq:bitsy} as membership conditions
$x_v(F)\in\{0,1\}$ and $y_v(F)\in\{0,1\}$. Put
$k_a:=\mathrm{lagZ}(k,d+r,v)$ and
$k_b:=\mathrm{lagZ}(k,2d+r,v)$. Then the $x$-bit gives
\begin{equation}\label{eq:xset}
k_v\in\{-k_b-x^E_v,\ 1-k_b-x^E_v\},
\end{equation}
and the $y$-bit gives
\begin{equation}\label{eq:yset}
k_v\in\{y^E_v-k_a,\ y^E_v-k_a-1\}.
\end{equation}
When both future bits are present ($v+a<n$ and $v+b<n$) and the
table pattern is known, the allowed set
$A_v(k_a,k_b)$ is the intersection.

\begin{lemma}[Local rules]\label{lem:local}
Let $F$ be a $2$-factor with defect sequence $k$.
\begin{enumerate}
\item[(i)] (\texttt{local\_interior}) If $v+a<n$ and $v+b<n$, then
\[
k_v\in\{-k_b-x^E_v,\ 1-k_b-x^E_v\}\cap
     \{y^E_v-k_a,\ y^E_v-k_a-1\},
\]
so the allowed sets $A_v(k_a,k_b)$ for the four patterns are:
\[
\begin{array}{c|c}
\mathrm{pat}(v)&A_v(k_a,k_b)\\ \hline
(0,1)&\{-k_b,1-k_b\}\cap\{-k_a,1-k_a\}\\
(1,0)&\{-1-k_b,-k_b\}\cap\{-1-k_a,-k_a\}\\
(1,1)&\{-1-k_b,-k_b\}\cap\{-k_a,1-k_a\}\\
(0,0)&\{-k_b,1-k_b\}\cap\{-1-k_a,-k_a\}.
\end{array}
\]
At $(k_a,k_b)=(0,0)$ this gives $(0,1)\mapsto\{0,1\}$,
$(1,0)\mapsto\{-1,0\}$, $(1,1)\mapsto\{0\}$,
$(0,0)\mapsto\{0\}$.
\item[(ii)] (\texttt{local\_truncB}) If $n-b\le v<n$, then the
$y$-bit is truncated to $0$ and
\[
k_v=y^E_v-\mathrm{lagZ}(k,d+r,v).
\]
\item[(iii)] (\texttt{local\_R9}) If $n-a\le v<n$, then both bits are
truncated to $0$, so
\[
\mathrm{lagZ}(k,d+r,v)=\mathrm{lagZ}(k,2d+r,v),\qquad
k_v=-\mathrm{lagZ}(k,d+r,v).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) is \eqref{eq:xset}--\eqref{eq:yset} intersected, using
$x_v(F),y_v(F)\in\{0,1\}$ (in Lean \texttt{indA\_le\_one} and
\texttt{indB\_le\_one}); substituting the four patterns gives the
displayed table. (ii) For $n-b\le v<n$ we have $y_v(F)=0$, so
$y^E_v-k_a-k_v=0$. (iii) For $n-a\le v<n$ also $x_v(F)=0$; on
$R_9$ the table has $(x^E_v,y^E_v)=(0,0)$, so \eqref{eq:xset}
gives $k_v=-k_b$ and \eqref{eq:yset} gives $k_v=-k_a$. The
equivalences for combinations of the truncated bits are the
statements \texttt{local\_interior}, \texttt{local\_truncB},
\texttt{local\_R9} of \path{Proofs/Conj3U_Bits.lean}.
\end{proof}

\subsection{The least nonzero index and the six families}\label{ss:least}

Let $F$ be a $2$-factor and $k$ its defect sequence. Suppose that
$k$ is not identically zero on $[0,n)$. Let $s<n$ be the least
index with $k_s\ne0$; in Lean $s$ is the value of
\texttt{Nat.find} on the set of such indices, and
$k_u=0$ for $u<s$. At $v=s$ both lags vanish:
$\mathrm{lagZ}(k,d+r,s)=\mathrm{lagZ}(k,2d+r,s)=0$, because either
$s<t$ (so the lag is $0$) or $s-t<s$ (so the value is $0$ by
minimality).

\begin{lemma}[Sign at the least index]\label{lem:leastsign}
(\texttt{least\_sign}). With no parameter hypotheses on $d,r$: if
$k_u=0$ for $u<s$, $k_s\ne0$ and $s<n$, then either
\[
k_s=1,\quad x^E_s=0,\quad y^E_s=1,
\qquad\text{or}\qquad
k_s=-1,\quad x^E_s=1,\quad y^E_s=0.
\]
\end{lemma}
\begin{proof}
At $v=s$ both lags vanish, so \eqref{eq:bitsx}--\eqref{eq:bitsy}
give $x_s(F)=x^E_s+k_s$ and $y_s(F)=y^E_s-k_s$; here
$x_s(F),y_s(F),x^E_s,y^E_s\in\{0,1\}$. Checking the four patterns
shows that $(1,1)$ and $(0,0)$ force $k_s=0$, while $(0,1)$ gives
$k_s=1$ and $(1,0)$ gives $k_s=-1$. Lean does not use
\texttt{local\_interior} here because the truncation hypotheses at
$s$ need not hold; it works with the raw bits equations.
\end{proof}

Splitting $s$ against the nine rows of \eqref{eq:etablek1} (with
the two residue positions distinguished by $r\le d$ or not) gives
the six families below. The Lean statement is
\texttt{least\_cases}; its conclusion is the following disjunction
of six cases, in this order, and it carries no parameter hypotheses
on $d,r$.

\begin{lemma}[Six families]\label{lem:six}
(\texttt{least\_cases}). Let $k_u=0$ for $u<s$, $k_s\ne0$,
$s<7d+4r$. Then exactly one of the following holds:
\[
\begin{array}{c|c|c|c}
\text{family}&\text{interval in }(a,b,m,T)&\text{interval in }(d,r)&k_s\\ \hline
P_1\text{ (good)}&[a,a+m)&[d+r,2d)&1\\
P_2\text{ (good)}&[2a,2a+m)&[2d+2r,3d+r)&1\\
C_1\text{ (bad)}&[a+m,b)&[2d,2d+r)&1\\
R_6\text{ (bad)}&[2a+d,T)&[3d+2r,5d+2r)&1\\
\mathrm{NEG}\text{-}R_5\text{ (bad)}&[2a+m,2a+d)&[3d+r,3d+2r)&-1\\
\mathrm{NEG}\text{-}R_8\text{ (bad)}&[T+r,T+a)&[5d+3r,6d+3r)&-1.
\end{array}
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:leastsign}, $s$ has pattern $(0,1)$ with
$k_s=1$, or pattern $(1,0)$ with $k_s=-1$. Reading the pattern
from \eqref{eq:etablek1} leaves, for $k_s=1$, the rows $R_2$,
$R_4$, $R_6$ (only $R_2$ needs an internal cut, at $a+m=2d$, into
$P_1$ and $C_1$; the endpoint $2a+d$ is simply the boundary between
rows $R_5$ and $R_6$); for $k_s=-1$, the rows $R_5$ and
$R_8$. Since Lemma~\ref{lem:six} (\texttt{least\_cases}) carries no
$r<d$ or $r\le d$ hypothesis, the Lean proof splits on $r\le d$;
when $r\le d$ it uses \texttt{k1pat\_R1}, \ldots,
\texttt{k1pat\_R9} row by row, and when $r>d$ the row $R_4$ is empty
and $R_5$ overlaps $R_3$ (the row lemmas \texttt{k1pat\_R5}--\texttt{k1pat\_R8}
require $r\le d$), so it unfolds the conditionals
\texttt{k1xE}, \texttt{k1yE} on the pattern equations and closes
each piece by \texttt{omega}. In the middle two rows $R_4$ and $R_5$
the pieces
$[2a,2a+m)$ and $[2a+m,2a+d)$ are the good family $P_2$ and the
bad family $\mathrm{NEG}$-$R_5$; row $R_2$ splits at $a+m$ into
$P_1$ and $C_1$.
\end{proof}

\subsection{Good families: closed \texorpdfstring{$4$}{4}-cycles}\label{ss:good}

For a family $S$ of vertices, call $S$ \emph{closed} in $F$ if
every $F$-edge incident with a vertex of $S$ has its other endpoint
in $S$. A tour has no nonempty proper closed set: in Lean this is
\texttt{not\_closed\_of\_tour} (\path{Proofs/Leaper\_Bridge.lean}),
proved by rotating the Hamiltonian cycle to start in $S$ and taking
the first edge that leaves $S$.

\begin{lemma}[Good families close a $4$-cycle]\label{lem:good}
Let $F$ be a $2$-factor with defect sequence $k$, $k_u=0$ for
$u<s$, and $k_s=1$.
\begin{enumerate}
\item[(i)] (\texttt{good\_P2\_closed}; hypotheses $0<d$, $r<d$,
$2d+2r\le s<3d+r$.) The set
\[
S_2=\{s-b,\ s-b+a,\ s,\ s+a\}=\{s-(2d+r),\ s-d,\ s,\ s+d+r\}
\]
is nonempty, proper, and closed in $F$.
\item[(ii)] (\texttt{good\_P1\_closed}; hypotheses $0<d$, $r<d$,
$d<2r$, $d+r\le s<2d$.) The set
\[
S_1=\{s+b,\ s+a+b,\ s+2b,\ s+a+2b\}
\]
is nonempty, proper, and closed in $F$.
\end{enumerate}
In both cases the closed set is a $4$-cycle of $F$; as $n\ge4$ it
is a proper nonempty closed set, so $F$ cannot be a tour.
\end{lemma}

\begin{proof}
(i) Write $w_0=s-b=s-(2d+r)$, $w_1=s-d$, $w_2=s$, $w_3=s+a$.
The four vertices lie in rows $R_1,R_2,R_4,R_6$ respectively with
patterns $(1,1),(0,1),(0,1),(0,1)$; by minimality
$k_{w_0}=k_{w_1}=0$, $k_{w_2}=k_s=1$, and $k_{w_3}=0$ by
Lemma~\ref{lem:local}(i) at $w_3=s+a$ (whose $a$-lag is $k_s=1$ and
whose $b$-lag is $k_{s-d}=0$; pattern $(0,1)$); the Lean helper is
\texttt{kk\_sa\_of\_good}. Using \eqref{eq:bitsx}--\eqref{eq:bitsy}
and the lags, the indicators at the four vertices are:
\[
\begin{array}{c|cccc}
u&w_0&w_1&w_2&w_3\\ \hline
x_u(F)&1&0&1&0\\
y_u(F)&1&1&0&0 .
\end{array}
\]
Thus the $F$-edges at $w_0,w_1,w_2,w_3$ are respectively
$\{w_0,w_1\}$ and $\{w_0,w_2\}$; $\{w_1,w_3\}$; $\{w_2,w_3\}$;
and none; the cycle is
$w_0-w_1-w_3-w_2-w_0$. (The indicator calculation is packaged in
\texttt{closed\_at} and the helpers \texttt{indA\_one\_of\_fut},
\texttt{indB\_one\_of\_fut}, \texttt{indA\_one\_of\_past},
\texttt{indB\_one\_of\_past}, which read an $F$-edge of difference
$a$ or $b$ from its indicator.) The set is proper since $s+b\notin
S_2$ (the witness vertex in Lean is $s+b$; using $0$ would fail
when $r=0$).

(ii) Write $z_0=s+b$, $z_1=s+a+b$, $z_2=s+2b$, $z_3=s+a+2b$.
Their rows are $R_6,R_6,R_8,R_9$ respectively, with patterns
$(0,1),(0,1),(1,0),(0,0)$. Here $s+a\in R_4$ gives
$k_{s+a}=0$ by \texttt{kk\_sa\_of\_good}. The chain of forced
values in Lean is:
\begin{itemize}
\item \texttt{kk\_sd\_sb\_P1}: $k_{s+d}=0$ and $k_{s+b}=0$. The
point $s+d$ lies in $R_3$ (this uses $s<2d$ and $d<2r$: $s<d+2r$),
with lags $k_{s-r}=k_{s-d-r}=0$, so pattern $(0,0)$ forces
$k_{s+d}=0$; at $v=s+b\in R_6$ the lags are
$(k_{s+d},k_s)=(0,1)$ and pattern $(0,1)$ forces $k_{s+b}=0$.
\item \texttt{kk\_sdmr\_P1}: $k_{s+d-r}\in\{0,1\}$. The point
$s+d-r$ lies in $R_2$ (again $s<d+2r$), and both lags
$k_{s-2r},k_{s-d-2r}$ are $<s$, hence vanish.
\item \texttt{kk\_s2d\_P1}: $k_{s+2d}\in\{-1,0\}$. The point
$s+2d$ lies in $R_5$ (using $s<d+2r$), with lags $(k_{s+d-r},0)$.
\item \texttt{kk\_s3dr\_P1}: $k_{s+2d}=0$ and $k_{s+3d+r}=0$. At
$s+3d+r\in R_6$ the lag pair is $(k_{s+2d},k_{s+d})=(k_{s+2d},0)$,
so $k_{s+3d+r}\in\{0,1\}$. The value $k_{s+3d+r}=1$ is excluded
outright: the truncated $y$-bit at $z_2=s+2b\in R_8$ gives
$k_{z_2}=-k_{s+3d+r}=-1$, the $R_9$ lag equality at $z_3$ gives
$k_{z_1}=k_{z_2}=-1$, and this contradicts the $x$-bit bound at
$z_1\in R_6$ (whose $b$-lag is $k_{s+a}=0$). Hence
$k_{s+3d+r}=0$; and $k_{s+2d}=-1$ would force
$k_{s+3d+r}\in\{1,2\}$ by the $y$-bit at $s+3d+r$, so
$k_{s+2d}=0$ as well.
\end{itemize}
Now $k_{z_2}=0$ by Lemma~\ref{lem:local}(ii) at $z_2$, since its
$a$-lag is $k_{s+3d+r}=0$; then $k_{z_3}=0$ and the lag equality
$k_{z_1}=k_{z_2}=0$ by Lemma~\ref{lem:local}(iii) at $z_3$. Also
$k_{z_0}=k_{s+b}=0$. The indicators at the four vertices are
\[
\begin{array}{c|cccc}
u&z_0&z_1&z_2&z_3\\ \hline
x_u(F)&1&0&1&0\\
y_u(F)&1&1&0&0 .
\end{array}
\]
The $F$-edges at $z_0,z_1,z_2,z_3$ are respectively
$\{z_0,z_1\}$ and $\{z_0,z_2\}$; $\{z_1,z_3\}$; $\{z_2,z_3\}$;
and none; the cycle is $z_0-z_1-z_3-z_2-z_0$. The set is proper
since $s\notin S_1$. This proves closure in both cases, via
\texttt{closed\_at}.
\end{proof}

\begin{corollary}\label{cor:good}
If $F$ is a tour and $s$ is a least nonzero index of its defect
sequence, then $s$ is not in $P_1$ and not in $P_2$.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:good}, $F$ would have a nonempty proper closed
set, contradicting \texttt{not\_closed\_of\_tour}. In
\texttt{kk\_eq\_zero\_of\_tour} this is the call
\texttt{not\_closed\_of\_tour hFtour hne hp hcl} in the two good
branches.
\end{proof}

\subsection{The bad family \texorpdfstring{$\mathrm{NEG}$-$R_8$}{NEG-R8}}\label{ss:negr8}

\begin{lemma}[Exclusion of $\mathrm{NEG}$-$R_8$]\label{lem:negr8}
(\texttt{neg\_R8\_excl}; hypotheses $r<d$ and $k_s=-1$,
$5d+3r\le s<6d+3r$.) There is no $2$-factor with defect sequence
$k$ satisfying $k_u=0$ for $u<s$ and $k_s=-1$ with
$s\in[T+r,T+a)$.
\end{lemma}
\begin{proof}
Let $v=s+a$. Since $s\ge T+r=5d+3r$ and $s<T+a=6d+3r$, we have
$v\ge T+a+r\ge T+a$ and $v\le T+a+a-1<n$, so $v\in R_9$. By
Lemma~\ref{lem:local}(iii) at $v$,
$\mathrm{lagZ}(k,a,v)=\mathrm{lagZ}(k,b,v)$ (in $(d,r)$:
$\mathrm{lagZ}(k,d+r,v)=\mathrm{lagZ}(k,2d+r,v)$). The $a$-lag is
$k_{v-a}=k_s=-1$. The $b$-lag is $k_{v-b}=k_{s+a-b}=k_{s-d}=0$,
because $s-d<s$ (and $s-d\ge0$ as $s\ge5d+3r\ge d$). This
contradicts the lag equality. (The lag index is $s+a-b=s-d$, not
$s+d$.)
\end{proof}

\subsection{The bad family \texorpdfstring{$\mathrm{NEG}$-$R_5$}{NEG-R5}}\label{ss:negr5}

\begin{lemma}[Exclusion of $\mathrm{NEG}$-$R_5$]\label{lem:negr5}
(\texttt{neg\_R5\_excl}; hypotheses $0<d$, $r<d$, $k_s=-1$,
$3d+r\le s<3d+2r$.) There is no $2$-factor with defect sequence
$k$, $k_u=0$ for $u<s$ and $k_s=-1$ with $s\in[2a+m,2a+d)$.
\end{lemma}
\begin{proof}
The Lean proof forces a chain of values:
\begin{enumerate}
\item[(a)] $k_{s+a}=1$. Here $s+a\in[4d+2r,4d+3r)\subset R_6$
(the upper bound uses $r<d$), pattern $(0,1)$, with lags
$(k_s,k_{s-d})=(-1,0)$; Lemma~\ref{lem:local}(i) forces $k_{s+a}=1$.
\item[(b)] $k_{s+b}=1$. At $v=s+a+b\in R_9$ the $R_9$ lag equality
(Lemma~\ref{lem:local}(iii)) reads $k_{s+b}=k_{s+a}=1$.
\item[(c)] $k_{s+2d}\in\{0,1\}$. The point $s+2d$ lies in $R_6$:
$s+2d\ge3d+r+2d=5d+r\ge3d+2r$ since $r\le d$, and
$s+2d<3d+2r+2d=5d+2r=T$; its $b$-lag is $k_{s-r}=0$, so the
$x$-set gives $k_{s+2d}\in\{0,1\}$.
\item[(d)] $k_{s+b+d}\in\{0,-1\}$. Here
$w_1:=s+b+d=s+3d+r\in R_8$ (since $6d+2r\ge5d+3r$ by $r\le d$);
its $y$-bit is truncated, so by Lemma~\ref{lem:local}(ii)
$k_{w_1}=0-\mathrm{lagZ}(k,a,w_1)=-k_{s+2d}\in\{0,-1\}$.
\item[(e)] Contradiction at $v_d:=s+a+b+d=s+4d+2r$. We have
$v_d\in R_9$: the lower bound is $v_d\ge7d+3r>6d+3r$ and the
upper bound is $v_d<7d+4r=n$ since $s<3d+2r$. At $v_d$ the $R_9$
lag equality reads $k_{v_d-a}=k_{v_d-b}$, i.e.\
$k_{s+b+d}=k_{s+b}$ (using $v_d-a=s+b+d$ and $v_d-b=s+b$). The
right side is $1$ by (b), but the left side lies in $\{0,-1\}$ by
(d), a contradiction.
\end{enumerate}
\end{proof}

\subsection{The bad family \texorpdfstring{$R_6$}{R6}}\label{ss:r6}

\begin{lemma}[Exclusion of $R_6$]\label{lem:r6}
(\texttt{r6\_excl}; hypotheses $0<d$, $r<d$, $d<2r$, $k_s=1$,
$3d+2r\le s<5d+2r$.) There is no $2$-factor with defect sequence
$k$, $k_u=0$ for $u<s$ and $k_s=1$ with $s\in[2a+d,T)$.
\end{lemma}
\begin{proof}
Let $s\in[3d+2r,5d+2r)$. The proof first establishes
$k_{s+d}\in\{0,1\}$ from the lags $(k_{s-r},k_{s-a})=(0,0)$ at
$s+d$ (both indices are $<s$): if $s+d<T$ then $s+d\in R_6$ with
pattern $(0,1)$, so the $x$-set gives $\{0,1\}$; if
$T\le s+d<T+r$ then $s+d\in R_7$ and the local rule gives $0$;
if $s+d\ge T+r$ then $s+d\in R_8$ and the truncated $y$-bit gives
$k_{s+d}=-k_{s-r}=0$. (Under $r<d$ alone the step
$\mathrm{lagZ}(k,d+r,s+d)=0$ fails when $r=0$, e.g.\ at
$(d,r,s)=(1,0,4)$; the hypothesis $d<2r$ supplies $0<r$, which
makes the lag $k_{s-r}$ vanish at $s+d$ (and later at $s+2d$), while the
bounds needed at $s+d$ follow from $0<d$, $r<d$ and the branch
conditions.)

Next one proves:
\begin{equation}\label{eq:R6a}
k_{s+d}=1.
\end{equation}
At $v=s+b$ we have $k_b=k_s=1$ and $k_a=k_{s+d}$. If
$s+b<6d+3r$ then $v\in R_8$: the truncated $y$-bit gives
$k_{s+b}=-k_{s+d}$, while the $x$-bit at $v$ (pattern $(1,0)$)
gives $k_{s+b}\in\{-2,-1\}$. Since $k_{s+d}\in\{0,1\}$, this
forces $k_{s+d}=1$ and $k_{s+b}=-1$. If $s+b\ge6d+3r$ then
$v\in R_9$, and the $R_9$ lag equality reads
$\mathrm{lagZ}(k,a,v)=\mathrm{lagZ}(k,b,v)$, i.e.\
$k_{s+d}=k_s=1$, so again $k_{s+d}=1$.

Now split $s$ by the boundary $T+r-d=4d+3r$:
\begin{enumerate}
\item If $s\ge4d+3r$, then $s+d\in[T+r,6d+2r)\subset R_8$, and
the truncated $y$-bit at $s+d$ gives
$k_{s+d}=-k_{s-r}=0$ (as $s-r<s$), contradicting
\eqref{eq:R6a}.
\item If $T-d\le s<T+r-d$ (i.e.\ $5d+2r\le s+d<5d+3r$), then
$s+d\in R_7$ and the local rule at $s+d$ with lags $(0,0)$ gives
$k_{s+d}=0$, again contradicting \eqref{eq:R6a}.
\item If $s<T-d$, then $v:=s+b+d=s+3d+r$ satisfies
$v\in[T+a,n)=R_9$ (since $s\ge3d+2r$ gives $v\ge6d+3r$ and
$s<4d+2r$ gives $v<7d+3r<n$). At $v$, the $R_9$ lag equality
reads $k_{v-a}=k_{v-b}$, i.e.\ $k_{s+2d}=k_{s+d}=1$, because
$v-a=s+2d$ and $v-b=s+d$. On the other hand $k_{s+2d}\in\{-1,0\}$:
in the range $s\in[3d+2r,4d+2r)$ the point $s+2d$ lies in
$[T,6d+2r)$, so either $s+2d\in R_7$ (the $x$-set gives
$\{-1,0\}$ with $b$-lag $k_{s-r}=0$), or $s+2d\in R_8$ (the
truncated $y$-bit gives $k_{s+2d}=-k_{s+d-r}$ with
$s+d-r\in R_6$, lags $(0,0)$, hence $k_{s+d-r}\in\{0,1\}$ and
$k_{s+2d}\in\{0,-1\}$). This contradicts $k_{s+2d}=1$.
\end{enumerate}
Thus all cases are excluded.
\end{proof}

\subsection{The bad family \texorpdfstring{$C_1$}{C1}: common
values, low branch, and the tail}\label{ss:c1}

Here $s\in[a+m,b)=[2d,2d+r)$ and $k_s=1$. Put $t:=s+a=s+d+r$.
The common forced values are the following; they are proved in
\texttt{c1\_common} (\path{Proofs/Conj3U_Bad.lean}), for
$0<d$, $r<d$.

\begin{lemma}[$C_1$, common values]\label{lem:c1common}
(\texttt{c1\_common}). If $0<d$, $r<d$, $k_u=0$ for $u<s$,
$k_s=1$, $2d\le s<2d+r$, then
\[
k_{s+a}=-1,\qquad k_{s+r}=0,\qquad k_{s+2a}=1,\qquad
k_{s+a+b}=1.
\]
\end{lemma}
\begin{proof}
The point $s+a\in[3d+r,3d+2r)=R_5$ has pattern $(1,0)$ and lags
$(k_s,k_{s-d})=(1,0)$, so Lemma~\ref{lem:local}(i) gives
$k_{s+a}=-1$. The point $s+r\in[2d+r,2d+2r)=R_3$ has pattern
$(0,0)$ and lags $(k_{s-d},k_{s-2d})=(0,0)$, so $k_{s+r}=0$. At
$s+2a=t+a\in[4d+2r,4d+3r)\subset R_6$ the pattern is $(0,1)$
and the lags are $(k_{s+a},k_{s+r})=(-1,0)$, so $k_{s+2a}=1$.
Finally, at $v=s+2a+b\in R_9$ the $R_9$ lag equality reads
$k_{s+a+b}=k_{s+2a}=1$ (its $a$-lag is $k_{s+a+b}$, its $b$-lag
is $k_{s+2a}$).
\end{proof}

Two further values are needed. With $m=d-r$:
\begin{enumerate}
\item[(i)] (\texttt{c1\_km\_mem}) $k_{s+m}\in\{0,1\}$. Indeed
$s+m\in[3d-r,3d)\subset[a,2a+m)=R_2\cup R_3\cup R_4$, where
$x^E=0$ in all three rows; the lags at $s+m$ are $k_{s-2r}$ and
$k_{s-d-2r}$, both $<s$ (note that $s+m$ itself need not be
$<s$), so the $x$-set gives $\{0,1\}$. The Lean proof is
\texttt{c1\_km\_mem}.
\item[(ii)] (\texttt{c1\_sd\_mem}) $k_{s+d}\in\{0,1\}$, and
$k_{s+d}=0$ when $s<d+2r$. At $s+d$ the lags are
$(k_{s-r},k_{s-a})=(0,0)$. If $s<d+2r$, then
$s+d\in[2d+r,2d+2r)=R_3$ with pattern $(0,0)$, so $k_{s+d}=0$.
If $s\ge d+2r$, then $s+d\in[2d+2r,3d+r)=R_4$ with pattern
$(0,1)$, so the $x$-set gives $\{0,1\}$. The Lean theorem is
\texttt{c1\_sd\_mem}.
\end{enumerate}

\begin{lemma}[$C_1$, low branch]\label{lem:c1low}
(\texttt{c1\_low\_excl}; hypotheses $0<d$, $r<d$, $k_s=1$,
$2d\le s<2d+r$ and $k_{s+d}=0$.) There is no such $2$-factor.
\end{lemma}
\begin{proof}
At $v:=t+2d=s+3d+r\in R_6$ the $b$-lag is $k_{s+d}=0$ and the
pattern is $(0,1)$, so the $x$-set gives $k_{t+2d}\in\{0,1\}$.
Put $w_1:=t+b+d=s+4d+2r\in R_8$: the truncated $y$-bit gives
$k_{w_1}=-k_{t+2d}\in\{0,-1\}$ (as in Lemma~\ref{lem:negr5}(d)).
Let $v_d:=t+a+b+d=s+2a+b+d=s+5d+3r$. Then $v_d\in R_9$:
$v_d\ge2d+5d+3r>6d+3r$ and $v_d<7d+4r=n$ since $s<2d+r$. At
$v_d$ the $R_9$ lag equality reads $k_{v_d-a}=k_{v_d-b}$, i.e.\
$k_{w_1}=k_{t+b}=k_{s+a+b}=1$ by Lemma~\ref{lem:c1common}. This
contradicts $k_{w_1}\in\{0,-1\}$. Lean proves the same
contradiction in \texttt{c1\_low\_excl} (the common part is
\texttt{c1\_vd\_excl} in \path{Proofs/Conj3U_Tail.lean}).
\end{proof}

Now suppose the remaining case of $C_1$: $s\ge d+2r$ and (by
Lemma~\ref{lem:c1low} and \texttt{c1\_sd\_mem}) $k_{s+d}=1$. This
is the tail branch, handled in \path{Proofs/Conj3U_Tail.lean}.
First, at $v=t+2d\in R_6$ the $b$-lag is $k_{s+d}=1$ and the
pattern is $(0,1)$, so the $x$-set gives
\[
k_{t+2d}\in\{-1,0\}.
\]
(In row $R_6$ the pattern is $(0,1)$, so the $x$-set is
$\{-k_b,1-k_b\}=\{-1,0\}$ for $k_b=1$; the set $\{-2,-1\}$ would
belong to pattern $(1,0)$ and is not the $x$-set here.)
If $k_{t+2d}=0$, the same $v_d$-contradiction as in
Lemma~\ref{lem:c1low} applies; in Lean this is
\texttt{c1\_vd\_excl}. It remains to exclude
$k_{t+2d}=-1$.

\emph{Step 1: from $k_{t+2d}=-1$ to $k_w=1$.} Put
$w:=t+2d-r=s+3d$ and $u:=t+3d$. Then $u-a=w$ and $u-b=t+m$.
Since $s\ge d+2r$ and $s<2d+r$, we have
$u\in[T+r,T+a)=R_8$ and $u+a\in[T+a,n)=R_9$. At $u$ the truncated
$y$-bit gives $k_u=-\mathrm{lagZ}(k,a,u)=-k_w$; at $u+a$ the
$R_9$ lag equality reads $k_u=k_{(u+a)-b}=k_{t+2d}=-1$. Hence
$k_w=1$. This is \texttt{c1\_step1\_kw}.

\emph{Extended tail relations.} The definitions of the bits
equations are valid on $[0,n)$; however, the recursion
$k_v=d_x(v)-\mathrm{lagZ}(k,b,v)$ holds for all $v\ge0$ by
construction, and $d_x(v)=d_y(v)=0$ for $v\ge n$ because
$x^E_v=y^E_v=0$ there (Lean: \texttt{k1xE\_of\_ge},
\texttt{k1yE\_of\_ge}, \texttt{indA\_zero\_of\_ge},
\texttt{indB\_zero\_of\_ge}). Lean extends the $y$-relation to
all $v$ by strong induction on $v$: \texttt{kk\_tail\_rels} proves
\begin{align}
k_v&=-\mathrm{lagZ}(k,b,v) &&(v\ge n-a=6d+3r),\label{eq:tailx}\\
k_v&=-\mathrm{lagZ}(k,a,v) &&(v\ge n-b=5d+3r).\label{eq:taily}
\end{align}
From these one obtains, for all $x$ above the stated thresholds:
\begin{itemize}
\item \texttt{kk\_tail\_anti} ($x\ge6d+3r$):
$k_x=-k_{x-b}$ and $k_x=-k_{x-a}$;
\item \texttt{kk\_tail\_period} ($x\ge6d+2r$): $k_x=k_{x-d}$;
\item \texttt{kk\_tail\_anti\_r} ($x\ge6d+3r$):
$k_x=-k_{x-r}$;
\item \texttt{kk\_tail\_anti\_r\_iter} ($j$ steps:
$x\ge6d+3r+jr$): $k_{x-jr}=k_x$ if $j$ is even and
$k_{x-jr}=-k_x$ if $j$ is odd;
\item \texttt{kk\_tail\_period\_iter} ($j$ steps of period $d$:
$x\ge6d+2r+jd$): $k_{x-jd}=k_x$;
\item \texttt{kk\_tail\_b\_iter} ($x\ge4d+3r$):
$k_{x+jb}=(-1)^j k_x$ ($j\ge0$);
\item \texttt{kk\_zero\_tail}: if $k_x=0$ for all $x\ge N$ for some
$N$, then $k_x=0$ for all $x\ge4d+3r$.
\end{itemize}
For example, \texttt{kk\_tail\_period} applies
\texttt{kk\_tail\_anti} at $x+b$ and at $x+a$ to get
$k_{x+d}=k_x$;
\texttt{kk\_tail\_anti\_r} combines
$k_x=-k_{x-a}$ with period $d$ at $x-r$; the last item follows
from \texttt{kk\_tail\_b\_iter} by choosing $j$ with $x+jb\ge N$.
The threshold $x\ge4d+3r$ of \texttt{kk\_tail\_b\_iter} is where
$x+b\ge6d+4r\ge6d+3r=n-a$, so \eqref{eq:tailx} applies at $x+b$ and
gives the one-step relation $k_{x+b}=-k_x$; induction on $j$ then
gives the item.

\emph{The parity dichotomy.} Since $\gcd(a,b)=1$ and $b-a=d$:
either $d$ is odd (then $a$ and $b$ have opposite parity), or $d$
is even and $a,b$ are both odd; in the latter case
$\gcd(r,d)=1$ forces $r$ odd.

\paragraph{Case $d$ odd.} \texttt{kk\_zero\_of\_odd} shows that
$k_x=0$ for all $x\ge6d+3r+dr$: iterating \texttt{kk\_tail\_anti\_r}
$d$ times gives $k_{x-dr}=-k_x$ (because $d$ is odd), while
iterating \texttt{kk\_tail\_period} $r$ times gives $k_{x-dr}=k_x$
(using $x-dr\ge6d+2r$); hence $2k_x=0$ over $\mathbb Z$ and
$k_x=0$. Then \texttt{kk\_zero\_tail} gives $k_x=0$ for all
$x\ge4d+3r$. But $t+2d=s+3d+r\ge4d+3r$ (as $s\ge d+2r$), so
$k_{t+2d}=0$, contradicting $k_{t+2d}=-1$. This is
\texttt{c1\_tail\_odd\_excl}.

\paragraph{Case $d$ even.} Then $d$ even and $\gcd(r,d)=1$ force
$r$ odd; since $2r>d$, one has $r\ge2$ (in fact $d\ge4$, $r\ge3$).
By \texttt{exists\_i\_of\_even}, applied to $0<d$, $d$ even,
$\gcd(r,d)=1$, $r$ odd, there is an odd integer $i$ with
$r\,i\equiv d-1\pmod d$: writing $r\,A+d\,B=1$ by B\'ezout and
taking $i=(-A)\bmod d$, the congruence $r\,i+1\equiv0\pmod d$
forces $i$ odd because $r$ is odd and $d$ is even. With
$r\,i=d\,c+(d-1)$, one has $1+i\,r=d(c+1)$. Then
\texttt{kk\_step1\_tail\_even} proves
\[
k_{x+1}=-k_x\qquad(x\ge6d+3r):
\]
going $i$ steps of antiperiod $r$ from $x+1+i\,r$ changes the
value by $(-1)^i=-1$, and going $c+1$ periods of $d$ back to $x$
leaves it unchanged. \texttt{kk\_step1\_down\_even} extends this
downwards to
\[
k_{v+1}=-k_v\qquad(v\ge4d+2r):
\]
using \texttt{kk\_tail\_anti} at $v+b$ and $v+b+1$ together with
the step at $v+b$. Consequently \texttt{kk\_step\_iter\_even}
gives $k_{v+2j}=k_v$ for $v\ge4d+2r$ and $j\ge0$.

Recall $k_w=1$ for $w=s+3d$ (Step 1) and $a=d+r$ is odd, so
$a+1$ is even; put $v_1:=w+(a+1)=s+4d+r+1$ and
$q:=v_1-b=s+2d+1$. Since $s\ge d+2r$ and $s<2d+r$, we have
$v_1\in[T+r,T+a)=R_8$ and $v_1<n-a$, and
$q\in[2a+d,T)=R_6$. Iterating $k_{v+1}=-k_v$ over the even
number $a+1$ of steps from $w\ge4d+2r$ gives $k_{v_1}=k_w=1$.
At $v_1\in R_8$ the $x$-bit gives
\[
x_{v_1}(F)=x^E_{v_1}+k_{v_1}+k_{v_1-b}=1+1+k_q=2+k_q\in\{0,1\},
\]
so $k_q\in\{-2,-1\}$. On the other hand $q\in R_6$ has pattern
$(0,1)$ and $x^E_q=0$; its $b$-lag is $k_{q-b}=k_{s-r+1}=0$
because $q-b=s-r+1<s$ (this is where $r\ge2$ is used, together
with minimality), so the $x$-set gives $k_q\in\{0,1\}$. This is a
contradiction. Lean proves it in \texttt{c1\_tail\_even\_excl}.

Combining the two parities with Step 1 closes the tail branch:
\texttt{c1\_tail\_excl} (hypotheses $0<d$, $r<d$, $d<2r$,
$\gcd(r,d)=1$, the $x$-recursion for all $v$, and the bits
predicate) shows that there is no $2$-factor with $k_u=0$ for
$u<s$, $k_s=1$, $2d\le s<2d+r$, $d+2r\le s$ and $k_{s+d}=1$.
Finally \texttt{c1\_excl} splits on $s<d+2r$: if $s<d+2r$ then
$k_{s+d}=0$ by \texttt{c1\_sd\_mem} and Lemma~\ref{lem:c1low}
applies; if $s\ge d+2r$ then either $k_{s+d}=0$ (again
Lemma~\ref{lem:c1low}) or $k_{s+d}=1$ (the tail branch). Thus
$C_1$ is excluded.

\subsection{Assembly: uniqueness for \texorpdfstring{$\alpha=2$}{alpha=2}}\label{ss:assembly}

\begin{lemma}[Defect sequence of a tour vanishes]\label{lem:kkzero}
(\texttt{kk\_eq\_zero\_of\_tour}; hypotheses $0<d$, $r<d$,
$d<2r$, $\gcd(d+r,2d+r)=1$, the $x$-recursion for all $v$ and
the bits predicate.) If $F$ is a tour of
$\Pi(d+r,2d+r,7d+4r)$, then $k_v=0$ for every $v<7d+4r$.
\end{lemma}
\begin{proof}
Suppose not, and let $s<n$ be the least index with $k_s\ne0$.
By Lemma~\ref{lem:six} the index $s$ lies in one of the six
families. If $s\in P_1$ or $s\in P_2$, then Lemma~\ref{lem:good}
gives a nonempty proper closed set in $F$, contradicting
\texttt{not\_closed\_of\_tour} (Corollary~\ref{cor:good}). If
$s\in C_1$, the contradiction is \texttt{c1\_excl}; if
$s\in R_6$, it is \texttt{r6\_excl}; if
$s\in\mathrm{NEG}$-$R_5$, it is \texttt{neg\_R5\_excl}; if
$s\in\mathrm{NEG}$-$R_8$, it is \texttt{neg\_R8\_excl}. All six
cases are excluded.
\end{proof}

\begin{lemma}[Indicator table of a tour]\label{lem:indtable}
(\texttt{ind\_table\_of\_tour}; same hypotheses.) If $F$ is a tour
of $\Pi(d+r,2d+r,7d+4r)$, then for every $v$,
\[
\mathrm{indA}\,F\,(d+r)\,v=x^E_v,\qquad
\mathrm{indB}\,F\,(2d+r)\,v=y^E_v.
\]
\end{lemma}
\begin{proof}
For $v<n$ this is Lemma~\ref{lem:kkzero} substituted into
\eqref{eq:bitsx}--\eqref{eq:bitsy}; for $v\ge n$ both sides are
$0$ by \texttt{indA\_zero\_of\_ge}, \texttt{indB\_zero\_of\_ge}
(\path{Proofs/Conj3U_Defs.lean}) and \texttt{k1xE\_of\_ge},
\texttt{k1yE\_of\_ge} (\path{Proofs/Conj3U_Main.lean}).
\end{proof}

\begin{lemma}[Two tours agree]\label{lem:eqtours}
(\texttt{eq\_tours\_k1}; hypotheses $0<d$, $r<d$, $d<2r$,
$\gcd(d+r,2d+r)=1$.) If $F_1,F_2$ are two tours of
$\Pi(d+r,2d+r,7d+4r)$, then $F_1=F_2$.
\end{lemma}
\begin{proof}
For each tour, \texttt{kk\_exists} produces a defect sequence
satisfying the recursion; \texttt{defect\_eq} and
\texttt{bits\_of\_kk} then give the hypotheses of
Lemma~\ref{lem:indtable}. Thus both tours have the same indicators
$\mathrm{indA}=\texttt{k1xE}$, $\mathrm{indB}=\texttt{k1yE}$ at
every position. The theorem \texttt{eq\_of\_kk\_zero}
(\path{Proofs/Conj3U_Good.lean}) shows that two subgraphs of
$\Pi(d+r,2d+r,7d+4r)$ with the same $a$- and $b$-indicators are
equal: every edge of $F_1$ has difference $\pm a$ or $\pm b$ by
\texttt{piGraph\_diff\_of\_mem}; its lower endpoint has indicator
$1$ in $F_1$, hence in $F_2$ by the equality of indicators, and
\texttt{indA\_eq\_one\_iff}, \texttt{indB\_eq\_one\_iff} put the
edge in $F_2$; symmetrically $F_2\subseteq F_1$.
\end{proof}

\begin{theorem}[Uniqueness for $\alpha=2$]\label{thm:uniqk1}
(\texttt{unique\_tour\_k1}). Let $a<b<2a$ with $\gcd(a,b)=1$,
let $\alpha=\lfloor b/(b-a)\rfloor=2$ and
$r=a\bmod(b-a)> (b-a)/2$. Then $\Pi(a,b,2\alpha b-(b-a))$ has
exactly one tour.
\end{theorem}
\begin{proof}
Existence is Theorem~\ref{thm:existence} (or
\texttt{exists\_tour\_conj3}). For uniqueness, put $d=b-a$ and
$r=a\bmod d$. The Lean proof \texttt{unique\_tour\_k1}
(\path{Proofs/Conj3U_Main.lean}) starts from
$a<b$, $b<2a$, $\gcd(a,b)=1$, even $\alpha$, $d<2r$ and
$\alpha=2$. The parameter lemma \texttt{k1\_param\_eq} gives
$a=d+r$, $b=2d+r$ and $n=2\alpha b-d=7d+4r$; coprimality of
$(a,b)$ transfers to $\gcd(r,d)=1$ (\texttt{coprime\_rd\_of\_dr}),
and $d<2r$ is the hypothesis $2r>d$. For any tour $F$,
\texttt{kk\_exists} gives its defect sequence, and
Lemmas~\ref{lem:kkzero} and~\ref{lem:indtable} apply; by
Lemma~\ref{lem:eqtours} any two tours coincide. The existence
witness from \texttt{exists\_tour\_conj3} and this uniqueness give
the existential uniqueness statement; the private renaming lemmas
\texttt{exists\_rename} and \texttt{existsUnique\_rename} transport
the statement between the $(a,b)$ and $(d,r)$ parametrizations.
\end{proof}

\subsection{Where \texorpdfstring{$r>d/2$}{r > d/2} is used, and
the neighbours}\label{ss:where}

\emph{Switch sets.} Put
$\mathcal P=\mathcal P_1\cup\mathcal P_2$ with
$\mathcal P_1=\{a,\ldots,a+m-1\}$ and
$\mathcal P_2=\{2a,\ldots,2a+m-1\}$; $\mathcal P$ is the set of
positions $p$ with $\mathrm{pat}(p)=\mathrm{pat}(p+a)=(0,1)$ and
$x^E_{p+b}=0$. For such $p$ the $4$-cycle $p,p+a,p+a+b,p+b$
has its two $b$-edges in $E$ and its two $a$-edges outside $E$;
\emph{switching} at $p$ exchanges them.

The hypothesis $2r>d$ enters the Lean statements as
\texttt{hmr : d < 2 * r}. It appears in the signatures of
\texttt{k1tab\_deg}, \texttt{defect\_eq}, \texttt{kk\_eq\_zero\_of\_tour},
\texttt{ind\_table\_of\_tour}, \texttt{eq\_tours\_k1},
\texttt{good\_P1\_closed} and its helpers \texttt{kk\_sd\_sb\_P1},
\texttt{kk\_sdmr\_P1}, \texttt{kk\_s2d\_P1}, \texttt{kk\_s3dr\_P1}
(\path{Proofs/Conj3U_Good.lean}), \texttt{r6\_excl}
(\path{Proofs/Conj3U_Bad.lean}), \texttt{c1\_tail\_even\_excl},
\texttt{c1\_tail\_excl}, \texttt{c1\_excl}
(\path{Proofs/Conj3U_Tail.lean}); \texttt{unique\_tour\_k1} takes
it in the original coordinates as
\texttt{hr : b - a < 2 * (a \% (b - a))} and derives \texttt{hmr}.
(The proofs of \texttt{k1tab\_deg} and \texttt{defect\_eq} take the
hypothesis but use only the row lemmas, which need $r\le d$.) The
places where it is consumed are the following.
\begin{enumerate}
\item[(i)] \emph{The good family $P_1$.} Here $s=a+i$ with
$0\le i<m=d-r$. The step $k_{s+d}=0$ needs $s+d\in R_3$, i.e.\
$s<d+2r$; since $s<2d$, this follows from $d<2r$. Equivalently
$i<r$, which holds because $i<m$ and $m<r$ (i.e.\ $d<2r$). The
same inequality $s<d+2r$ puts $s+d-r$ in $R_2$ and $s+2d$ in
$R_5$, used in \texttt{kk\_sdmr\_P1} and \texttt{kk\_s2d\_P1}.
\item[(ii)] \emph{The $C_1$ tail.} The point $d+2r$ lies strictly
inside the $C_1$ interval $[2d,2d+r)$ exactly when $2r>d$
(equivalently $2r-d=r-m>0$). The low branch is $s<d+2r$, where
$s+d\in R_3$ and $k_{s+d}=0$ (\texttt{c1\_sd\_mem}, then
Lemma~\ref{lem:c1low}); the tail branch is $s\ge d+2r$, where
$s+d\in R_4$. The Lean split is in \texttt{c1\_excl} and
\texttt{c1\_sd\_mem}, but in $C_1$ the hypothesis is consumed only in
the even-$d$ tail, where $2r>d$ together with $d$ even and $r$ odd
forces $r\ge2$, which is needed for $q-b=s-r+1<s$
(\texttt{c1\_tail\_even\_excl}); in the $R_6$ exclusion \texttt{hmr}
supplies $0<r$ (equivalently $r\ne0$), which makes the lag
$k_{s-r}$ vanish at $s+d$, giving $k_{s+d}\in\{0,1\}$, and later
at $s+2d$ (under $r<d$ alone this step fails when $r=0$).
\item[(iii)] \emph{Comparison with a switch-set proof.} A proof
that writes a $2$-factor as $E$ switched at a set of positions of
$\mathcal P$ (as defined above) uses $m<r$ also to exclude
pairs $p=a+i\in\mathcal P_1$, $q=2a+j\in\mathcal P_2$ with
$j=i\pm r$ in its closed-$4$-cycle step. The Lean proof does not
use this decomposition: closure of the $4$-cycle in
Lemma~\ref{lem:good} replaces it. In the Lean proof $m<r$ is
therefore used exactly at the places listed in (i) and (ii). The
$P_2$ closure
and the exclusions $\mathrm{NEG}$-$R_8$, $\mathrm{NEG}$-$R_5$,
and the low $C_1$ branch use only $r<d$; the tail recurrence
lemmas \texttt{kk\_tail\_*} use only $r<d$.
\end{enumerate}

The hypothesis $\gcd(r,d)=1$ is used in two places: it makes $E$ a
single tour in the existence proof (the sweeps shift through all
$d$ residues), and in the even-$d$ tail of $C_1$, where $d$ even
forces $r$ odd and the B\'ezout congruence
$r\,i\equiv d-1\pmod d$ is used; it also enters the parameter
conversion through \texttt{coprime\_rd\_of\_dr} and ensures that
$r\ne0$ when $d>1$.

\emph{The five neighbours.} When $\alpha=2$ and $r\le d/2$ the
hypothesis $2r>d$ fails. The pairs with $0<a<b<2a$, $d\le5$,
$\alpha=2$, $\gcd(a,b)=1$ and $r\le d/2$ are exactly $(3,5)$, $(4,7)$,
$(5,9)$, $(6,11)$, $(7,12)$; in each case uniqueness indeed
fails. The following numbers were recomputed by exhaustive
enumeration with the script \texttt{verify\_conj3\_note.py}
(attached to the Zenodo record of this note; Section~\ref{sec:comp});
for each pair $E$ is a tour, and the supports (sets of nonzero
indices) of the defect sequences $k$ of the other tours are as
listed. For the four pairs other than $(3,5)$ the nonzero entries
are all $1$ and lie in the switch set $\mathcal P$ defined at the
start of this subsection. Each listed tour of the four pairs other than
$(3,5)$, with support $S$, is obtained from
$E$ by switching at every $p\in S$. We write $p=a+i\in\mathcal P_1$
and $q=2a+j\in\mathcal P_2$ with $0\le i,j<m$.
\begin{itemize}
\item $(4,7)$: $d=3$, $r=1$, $m=2$, $n=25$. There are
$9=3^2$ two-factors and $2$ tours: $E$ and the tour with nonzero
support $S=\{5,8\}$ (switching at $5$ and at $8$). Here
$p=5$ ($i=1$) and $q=8$ ($j=0$) satisfy $j=i-r$; such pairs
cannot occur when $m<r$, since then $0\le i,j<m<r$ ($m=2>r=1$
here).
\item $(6,11)$: $d=5$, $r=1$, $m=4$, $n=39$. There are
$81=3^4$ two-factors and $5$ tours: $E$ and the tours with
supports $\{7,12\}$, $\{8,13\}$, $\{9,14\}$ and
$\{7,9,12,14\}$. The three pairs have $j=i-r$ with
$(i,j)=(1,0),(2,1),(3,2)$.
\item $(7,12)$: $d=5$, $r=2$, $m=3$, $n=43$. There are
$27=3^3$ two-factors and $2$ tours: $E$ and the tour with support
$\{9,14\}$ ($i=2$, $j=0$, $j=i-r$).
\item $(3,5)$: $d=2$, $r=1$, $m=1$, $n=18$. Here $r=d/2$
exactly, and $a,b$ are both odd. There are $4\ne3=3^m$
two-factors and $2$ tours: $E$ and the tour with least nonzero
index $4=a+m$, i.e.\ in the family $C_1$ at the exact boundary
$s=d+2r=4$, and with $k_4=k_6=1$ and $k_v=(-1)^v$ for
$6\le v<18$. The count $3^m$ fails because the split at
$d+2r$ degenerates: $s+2d=8\in R_6$ and the alternating tail
survives to the truncated end.
\item $(5,9)$: $d=4$, $r=1$, $m=3$, $n=32$. There are
$28\ne27=3^m$ two-factors and $3$ tours: $E$ and the tours with
supports $\{6,10\}$ and $\{7,11\}$ ($j=i-r$ with $i=1,2$). The
remaining disconnected two-factors include one whose defect
sequence has $k_6=k_8=k_{10}=k_{12}=1$ and $k_v=(-1)^v$ for
$v\ge13$; its least nonzero index is $6\in P_1$ and the next
nonzero index is $8=a+m\in C_1$, followed by a nonzero
alternating tail. (In $(5,9)$ both phenomena occur: the count
exceeds $3^m$ and switch sets can be tours.)
\end{itemize}
In all five cases uniqueness fails. In the opposite-parity cases
$(4,7)$, $(6,11)$, $(7,12)$ the number of two-factors is still
$3^m$ while some switch sets give tours (the closed-$4$-cycle step
fails); in the both-odd cases $(3,5)$, $(5,9)$ the count itself
exceeds $3^m$. At $(3,5)$ the second tour has least nonzero index
in $C_1$, with a tail; at $(5,9)$ the two extra tours are switch
sets $\{6,10\}$ and $\{7,11\}$ (least nonzero index $6$ or $7$, in
$\mathcal P_1$), and the
two-factor with an index in $C_1$ and a tail is disconnected. The
explicit tour supports at $(5,9)$ and $(6,11)$ are recorded here
from the enumeration.

\section{Uniqueness for every even \texorpdfstring{$\alpha\ge4$}{alpha >= 4}}
\label{setup:sec}

This section proves the remaining half of Conjecture~3, uniqueness
for even $\alpha=2k\ge4$ (Theorem~\ref{setup:thm:K} below). Together
with Theorem~\ref{thm-main}(i) (existence for every even $\alpha$,
Section~\ref{sec:exist}) and Theorem~\ref{thm:uniqk1} ($\alpha=2$,
Section~\ref{ss:assembly}) it settles the conjecture. We write
$\Pi=\Pi(a,b,n)$ and keep the notation of
Sections~\ref{sec:exist} and~\ref{ss:etable}: $x_v(F)$, $y_v(F)$ for
the indicators of a spanning subgraph $F$ at $v$, and $x^E_v$, $y^E_v$
for those of the reference tour $E$; throughout, \texttt{name} names
the Lean declaration \texttt{Leaper.name}, and the general-$k$ modules
are the files \path{Proofs/Conj3UK_*.lean}.

\subsection{The theorem and its parametrisation}\label{setup:ss:state}

\begin{theorem}[Uniqueness for even $\alpha\ge4$]\label{setup:thm:K}
Let $0<a<b<2a$ with $\gcd(a,b)=1$. Let
$\alpha=\lfloor b/(b-a)\rfloor$ be even with $\alpha\ge4$, let
$d=b-a$, $r=a\bmod d=b\bmod d$, and suppose $r>d/2$. Then
$\Pi(a,b,2\alpha b-d)$ has exactly one tour.
\end{theorem}
\begin{proof}
Lean: \texttt{unique\_tour\_K} (\path{Proofs/Conj3UK_TightAll.lean});
the frozen statement of the note, including also $\alpha=2$ and the
case $\alpha\ge4$, is \texttt{unique\_tour\_conj3}
(\path{Proofs/Conj3_Unique.lean}), which splits exactly into
\texttt{unique\_tour\_k1} ($\alpha=2$, Section~\ref{ss:assembly})
and Theorem~\ref{setup:thm:K}. Existence is not part of the
statement here: a tour exists by Theorem~\ref{thm-main}(i), and the
work below shows that every tour equals it. The parametrisation is
Section~\ref{setup:ss:param}; the reference tour, its defect
sequence and the cells are Sections~\ref{setup:ss:E}--\ref{setup:ss:cells};
the proof is Sections~\ref{flow:sec}--\ref{close:sec}; the kernel
check (axioms \LeaperAxioms, no \texttt{sorry}) is
Section~\ref{sec:lean}.
\end{proof}

Together, Theorem~\ref{thm-main}(i), Theorem~\ref{thm:uniqk1} and
Theorem~\ref{setup:thm:K} give the full statement of Conjecture~3:
for $0<a<b<2a$ with $\gcd(a,b)=1$ such that
$\alpha=\lfloor b/(b-a)\rfloor$ is even and $r>d/2$, the graph
$\Pi(a,b,2\alpha b-d)$ has a tour, and it is the only one. The
hypotheses of the two uniqueness theorems are disjoint
($\alpha=2$ against $\alpha\ge4$), and every even $\alpha$ is one
of the two cases; existence needs neither $r>d/2$ nor $\alpha\ge4$.

\subsection{Parameters and notation}\label{setup:ss:param}

\begin{lemma}[Parametrisation]\label{setup:lem:param}
Let $0<a<b<2a$ and $b/(b-a)=2k$ with $k\ge1$. Put $d=b-a$ and
$r=a\bmod d$. Then $0\le r<d$,
\[
a=(2k-1)\,d+r,\qquad b=2k\,d+r,\qquad
n:=2\alpha b-d=4k\,b-d=4k\,a+(4k-1)\,d ,
\]
and if $\gcd(a,b)=1$ then $\gcd(r,d)=1$. (Lean:
\texttt{k\_param\_eq}, \path{Proofs/Conj3UK_Defs.lean}; the
coprimality is \texttt{kcop\_rd}, \path{Proofs/Conj3UK_Uniq.lean}.)
\end{lemma}
\begin{proof}
$b=2kd+r$ with $0\le r<d$ by definition of $k$ and $r$; then
$a=b-d=(2k-1)d+r$ and $b\bmod d=a\bmod d$. Since $b=a+d$,
$4kb-d=4ka+4kd-d=4ka+(4k-1)d$. Finally
$\gcd(r,d)=\gcd(a-(2k-1)d,d)=\gcd(a,d)=\gcd(a,b-a)=\gcd(a,b)=1$.
\end{proof}

In the rest of this section $\alpha=2k$ with $k\ge2$, and we
assume
\begin{equation}\label{setup:eq:hyp}
2\le k,\qquad 0<d,\qquad r<d,\qquad d<2r,\qquad \gcd(r,d)=1 ,
\end{equation}
writing $a=(2k-1)d+r$, $b=2kd+r$, $n=4kb-d$, $m=d-r$,
$Z=2k$. Then $0<m<d$, $a+m=2kd=Zd$, and $\gcd(a,b)=1$ because
$b=a+d$ and any common divisor of $a$ and $d$ divides $r$.
Section~\ref{setup:ss:E} keeps $k=1$ available; from
Section~\ref{flow:sec} on, $k\ge2$ is used (the Lean theorems of
that section assume $k\ge2$).

The analysis of this section is carried out in a finite window.
Put $Q_b:=(4k-2)b$. Then, by Lemma~\ref{setup:lem:param},
$n=Q_b+2b-d=Q_b+a+b$, so $Q_b<n<Q_b+2b$. The vertices $w<Q_b$
are called {\em states}; every cell, $A$-type or $B$-type, is a
state (Lemma~\ref{setup:lem:cells}), and the window $[Q_b,n)$ has
length $a+b=2b-d$. In Section~\ref{flow:sec} a state is written in
block coordinates $w=q\,a+u$, $u=s\,d+c$, $0\le c<d$; the window
$[Q_b,n)$ is where the defect sequence vanishes outright
(Section~\ref{flow:sec}).

\subsection{The reference tour \texorpdfstring{$E$}{E}}\label{setup:ss:E}

Let $E$ be the tour of Theorem~\ref{thm:existence}
(Section~\ref{sec:exist}) with $\kappa=k$: the union of the
pencils of $B_k$ on $[0,2kb)$ (part L): $\{2ta+s,(2t+1)a+s\}$
for $0\le t<k$, $0\le s<a$, and $\{2tb+s,(2t+1)b+s\}$ for
$0\le t<k$, $0\le s<b$; their images under $\varphi(x)=n-1-x$
(part R); and the pencils $\mathrm{First}(m,D_j)$--$\mathrm{Last}(m,D_{j+2k})$
and $\mathrm{Last}(r,D_j)$--$\mathrm{First}(r,D_{j+2k})$ for
$1\le j\le2k-1$ (part P). Here $J'=[0,2ka)$, $D_j=[2ka+(j-1)d,\,2ka+jd)$
for $1\le j\le4k-1$, $J''=[2ka+(4k-1)d,\,n)$, and the middle block
$D_{2k}$ is the junction of the two $B_k$ copies. Write
$x^E_v=1$ iff $\{v,v+a\}\in E$, $y^E_v=1$ iff $\{v,v+b\}\in E$,
and $x^E_v=y^E_v=0$ if the edge leaves the board. (In Lean these
are the functions \texttt{kxE}, \texttt{kyE}; the object $E$ itself
is produced by \texttt{exists\_tour\_conj3}.)

\begin{lemma}[Indicator table of $E$]\label{setup:lem:Etable}
Let $0\le v<n$, put $J=2ka$ and $E_0=J+(4k-1)d=n-2ka$. Then:
\begin{enumerate}
\item[(J)] if $v<J$: $x^E_v=1$ iff $\lfloor v/a\rfloor$ is even,
and $y^E_v=1$ iff $\lfloor v/b\rfloor$ is even;
\item[(D)] if $J\le v<E_0$: write $v=J+(j-1)d+i$ with $1\le j\le4k-1$,
$0\le i<d$. Then
\[
x^E_v=1\iff (j\le2k-1 \text{ and } i\ge m),\qquad
y^E_v=1\iff (j\le2k-1 \text{ and } i<m)\text{ or }j\ge2k ;
\]
\item[(R)] if $E_0\le v<n$: $x^E_v=1$ iff
$\lfloor(n-1-v)/a\rfloor$ is odd, and $y^E_v=1$ iff
$\lfloor(n-1-v)/b\rfloor$ is odd.
\end{enumerate}
(Lean: \texttt{kxE\_of\_lt\_J}, \texttt{kyE\_of\_lt\_J},
\texttt{kxE\_of\_D}, \texttt{kyE\_of\_D}, \texttt{kxE\_of\_R},
\texttt{kyE\_of\_R}, all from the definitions \texttt{kxE},
\texttt{kyE} in \path{Proofs/Conj3UK_Defs.lean}.)
\end{lemma}
\begin{proof}
Row (J): on the $2t$-th short block $P_{2t}=[2ta,2ta+a)$ with
$0\le2t<2k$ the L-pencil $\{s,s+a\}$ gives the outgoing $a$-edge,
so $x^E_v=1$ exactly when $\lfloor v/a\rfloor=2t$ is even; the
long pencils similarly with $v/b$. Row (D): on $D_j$ with
$j\le2k-1$ the P-edge at offset $i$ runs from $D_j$ to $D_{j+2k}$,
has length $b$ for $i<m$ and length $a$ for $i\ge m$; for
$j=2k$ the L-edge is incoming and the R-edge outgoing, both of
length $b$; for $j\ge2k+1$ the outgoing edge is the R-edge of
length $b$ throughout, and the P-edges from $D_{j-2k}$ are
incoming, of length $b$ at offsets $i\ge r$ and length $a$ at
offsets $i<r$. Row (R): apply $\varphi$ to row (J); a reflected short
block has lower end $n-1-(2t+1)a-s$, giving an odd quotient
$(2t+1)$.
\end{proof}

Two consequences of the table are used repeatedly. The first is
that $E$ is a tour, so every vertex has degree $2$
(Lemma~\ref{lem:degrees}); in indicator form this is the next
lemma.

\begin{lemma}[Degree equation of the table]\label{setup:lem:deg}
Let \eqref{setup:eq:hyp} and $0\le v<n$, with out-of-range terms
$0$. Then $x^E_{v-a}+y^E_{v-b}+x^E_v+y^E_v=2$. (Lean:
\texttt{kEtab\_deg}, \path{Proofs/Conj3UK_Defs.lean}.)
\end{lemma}
\begin{proof}
The four terms count the edges of $E$ at $v$: $x^E_{v-a}$ and
$y^E_{v-b}$ count the $a$- and $b$-edges below $v$, $x^E_v$ and
$y^E_v$ those above $v$, so each edge of $E$ at $v$ is counted
exactly once (edges leaving the board contribute $0$ by convention).
Since $E$ is a tour, the degree of $v$ in $E$ is $2$
(Lemma~\ref{lem:degrees}), so the sum is $2$. For a formal check the
identity is verified from
the three rows of Lemma~\ref{setup:lem:Etable} by splitting $v$
along the finitely many boundaries of the rows and of their
translates by $a$ and $b$ (all comparisons are linear in $k$, $d$,
$r$).
\end{proof}

\begin{lemma}[Mirror symmetry]\label{setup:lem:mirror}
Let \eqref{setup:eq:hyp} and $M(v)=n-1-v$. If $v+a<n$ then
$x^E_v=x^E_{M(v)-a}$; if $v+b<n$ then $y^E_v=y^E_{M(v)-b}$. (Lean:
\texttt{kxE\_mirror}, \texttt{kyE\_mirror},
\path{Proofs/Conj3UK_Mirror.lean}.)
\end{lemma}
\begin{proof}
$M$ is an involution of $\Pi$ with $|M(u)-M(v)|=|u-v|$, and by
construction $E$ is invariant under $M$: the reflection of the
L-pencils is part R and the P-pencils are exchanged with each
other (the reflection exchanges the pencils of indices $j$ and
$2k-j$, preserving type: a $b$-pencil on $D_j$--$D_{j+2k}$
reflects to the $b$-pencil on $D_{2k-j}$--$D_{4k-j}$, and an
$a$-pencil to the $a$-pencil). Hence the
$a$-edge at $v$ is the image of the $a$-edge at $M(v)-a$, and the
claim follows.
\end{proof}

\subsection{The defect sequence}\label{setup:ss:bits}

Let $F$ be a spanning subgraph of $\Pi$ satisfying the degree
relation $x_{v-a}+y_{v-b}+x_v+y_v=2$ at every $v$; every $2$-factor
and every tour does (Lean: \texttt{degEqTwo\_of\_tour},
\texttt{tour\_subset\_edgeFinset}, \path{Proofs/Leaper_Bridge.lean}).
The {\em defect} of $F$ against $E$ is $d_x(v)=x_v(F)-x^E_v$,
$d_y(v)=y_v(F)-y^E_v$; for $t\le v$ put
$\mathrm{lagZ}(\kappa,t,v)=\kappa_{v-t}$ and $0$ for $t>v$.

\begin{lemma}[Defect equation]\label{setup:lem:defect}
Let \eqref{setup:eq:hyp}, $F$ a $2$-factor and $0\le v<n$. Then
$\mathrm{lagZ}(d_x,a,v)+\mathrm{lagZ}(d_y,b,v)+d_x(v)+d_y(v)=0$.
(Lean: \texttt{kdefect\_eq}, \path{Proofs/Conj3UK_Bits.lean}.)
\end{lemma}
\begin{proof}
Subtract Lemma~\ref{setup:lem:deg} from the degree relation of $F$
at $v$. The terms with negative indices are $0$ on both sides,
which is exactly the convention of $\mathrm{lagZ}$.
\end{proof}

\begin{lemma}[Defect sequence and bits]\label{setup:lem:bits}
Let \eqref{setup:eq:hyp} and let $F$ have the degree relation.
\begin{enumerate}
\item[(a)] There is an integer sequence $(\kappa_v)_{v\ge0}$ with
$\kappa_v=d_x(v)-\mathrm{lagZ}(\kappa,b,v)$ for all $v\ge0$.
\item[(b)] For every such sequence and every $0\le v<n$,
\begin{align}
x_v(F)&=x^E_v+\kappa_v+\mathrm{lagZ}(\kappa,b,v), \label{setup:eq:bitsx}\\
y_v(F)&=y^E_v-\kappa_v-\mathrm{lagZ}(\kappa,a,v). \label{setup:eq:bitsy}
\end{align}
\end{enumerate}
The second line is the predicate \texttt{IsKBits} in Lean; (a) is
\texttt{kk\_existsK}, (b) is \texttt{bits\_of\_kkK}.
\end{lemma}
\begin{proof}
(a): the recursion determines $\kappa_0,\kappa_1,\ldots$ uniquely,
since the term $\mathrm{lagZ}(\kappa,b,v)$ involves only
$\kappa_{v-b}$ with $v-b<v$ (Lean defines $\kappa_v$ by a
fuel recursion and shows the value is stable). The first identity
of (b) is the recursion itself. For the second, prove
$\kappa_v+\mathrm{lagZ}(\kappa,a,v)+d_y(v)=0$ for $v<n$ by strong
induction on $v$. For $v<a$ all lags vanish and the identity is
the definition of $d_y$; for $a\le v<b$ the $b$-lag vanishes, so
$\kappa_v=d_x(v)$, and the degree relation at $v$ together with
Lemma~\ref{setup:lem:deg} give the identity. For $v\ge b$ combine
the defect equation at $v$, the recursion at $v$ and at $v-a$, and
the induction hypothesis at $v-b$, using
$\mathrm{lagZ}(\kappa,a,v-b)=\kappa_{v-a-b}=\mathrm{lagZ}(\kappa,b,v-a)$.
\end{proof}

\begin{lemma}[Vanishing at the tour]\label{setup:lem:eqE}
Let \eqref{setup:eq:hyp} and let $F$ be a $2$-factor with defect
sequence $\kappa$. Then $F=E$ if and only if $\kappa_v=0$ for all
$0\le v<n$. (Lean: at $\kappa=0$ the bits equations
(\texttt{bits\_of\_kkK}, \path{Proofs/Conj3UK\_Bits.lean}) give
$x(F)=x^E$, $y(F)=y^E$, and the converse is the recursion of
Lemma~\ref{setup:lem:bits}(a). The general-$k$ Lean development has
no edge set $E$; it uses \texttt{ksub\_of\_ind} (two subgraphs of
$\Pi$ with equal indicators coincide) and \texttt{kind\_table\_of\_tour}
(a tour has the indicator table, assuming (G5) and \texttt{IsTour}
$F$) to obtain \texttt{keq\_tours}, equality of two tours
(\path{Proofs/Conj3UK\_G12.lean}).)
\end{lemma}
\begin{proof}
If $\kappa_v=0$ below $n$ then, since every lag term is $0$ or a
value at an index $<n$, Lemma~\ref{setup:lem:bits}(b) gives
$x_v(F)=x^E_v$ and $y_v(F)=y^E_v$ for $v<n$; for $v\ge n$ all four
quantities are $0$. Two spanning subgraphs of $\Pi$ with equal $x$-
and $y$-indicators agree: an edge of one has difference $\pm a$
or $\pm b$, so its lower endpoint $u$ has the corresponding
indicator $1$ in both. Conversely, for $F=E$ the recursion of
Lemma~\ref{setup:lem:bits}(a) gives $\kappa\equiv0$ by induction on
$v$, the base being $d_x=d_y=0$ for $E$.
\end{proof}

Thus it suffices to show that a tour has $\kappa_v=0$ for all
$v<n$. This is the content of G11 in the roadmap
(Section~\ref{setup:ss:roadmap}) and of Sections~\ref{flow:sec}--\ref{close:sec}.

\subsection{Cells and sign}\label{setup:ss:cells}

For integers $t,j,l$ put $A(t,j,l)=t\,a+j\,d+l$ and
$B(t,j,l)=C_0-A(t,j,l)$, where
$C_0:=Q_b-1=(4k-2)\,b-1$; for $v<n$ we write
$\mathrm{indA}\,F\,a\,v:=x_v(F)$ and $\mathrm{indB}\,F\,b\,v:=y_v(F)$
(and $0$ for $v+a\ge n$, respectively $v+b\ge n$).
The {\em cell domain} is $1\le t\le2k-1$, $0\le j<t$, $0\le l<m$;
a vertex of the form $A(t,j,l)$ (resp.\ $B(t,j,l)$) with domain
parameters is an {\em A-cell} (resp.\ {\em B-cell}); its {\em row}
is $t$, its {\em column index} is $j$ and its {\em layer} is $l$.
The row count is $2k-1=Z-1$, so the bottom row is $t=2k-1$, which
is odd and has sign $+1$. The {\em sign} of a cell of row $t$ is
\begin{equation}\label{setup:eq:eps}
\varepsilon(t)=\begin{cases}+1,&t\text{ odd},\\-1,&t\text{ even.}\end{cases}
\end{equation}
(Lean: \texttt{kcellA}, \texttt{kcellB}, \texttt{kQb},
\texttt{keps}; \texttt{KIsCellA}, \texttt{KIsCellB} are the cell
predicates, \path{Proofs/Conj3UK_Cells.lean},
\path{Proofs/Conj3UK_Flow.lean}.)

\begin{lemma}[Cells]\label{setup:lem:cells}
Let \eqref{setup:eq:hyp}. Then:
\begin{enumerate}
\item[(a)] $1\le A(t,j,l)<2ka$ and
$C_0-(2ka-1)\le B(t,j,l)<C_0=Q_b-1$, so every cell is a state
$<Q_b$; the parameters are recovered from the vertex
($t=\lfloor A/a\rfloor$, $j=\lfloor(A\bmod a)/d\rfloor$,
$l=(A\bmod a)\bmod d$), so distinct triples give distinct cells; also
$C_0=n-1-a-b$;
\item[(b)] at a bottom A-cell $w=A(2k-1,j,l)$ (row $2k-1$, sign
$+1$): $x^E_w=0$, $y^E_w=1$, $x^E_{w+b}=0$, $y^E_{w+a}=1$; at a
bottom B-cell $w=B(2k-1,j,l)$ the same four values
$x^E_w=x^E_{w+b}=0$, $y^E_w=y^E_{w+a}=1$ hold (Lean:
\texttt{kP1\_A\_x}, \texttt{kP1\_A\_y}, \texttt{kP1\_A\_xb},
\texttt{kP1\_A\_ya} and \texttt{kP1\_B\_x}, \texttt{kP1\_B\_y},
\texttt{kP1\_B\_xb}, \texttt{kP1\_B\_ya});
\item[(c)] mirror: $B(t,j,l)=C_0-A(t,j,l)$ is the reflection
$v\mapsto C_0-v$ of $A(t,j,l)$, and reflection by $C_0$ maps
A-cells to B-cells and back.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $A\le(2k-1)a+(2k-2)d+(m-1)=(2k-1)b-r-1<2ka$; the division
formula holds because $jd+l<(2k-1)d+r=a$. Since $2Z=4k$, $b=a+d$
and $4ka+(4k-1)d=n$ (Lemma~\ref{setup:lem:param}),
$n=4kb-d=2Zb-d=2Z(a+d)-d=2Za+(2Z-1)d$, and
$n-1-a-b=C_0$ because $b=a+d$ and $Q_b=(4k-2)b$. Finally
$C_0-(2ka-1)=(4k-2)b-2ka=(2k-2)b+2kd>0$. (b) is a substitution into
Lemma~\ref{setup:lem:Etable}, as in the proof of
Lemma~\ref{lem:etable}: the bottom A-cell $w$ lies in row (J):
$w=(2k-1)a+jd+l$ with $0\le jd+l<(2k-1)d+r=a$ has
$\lfloor w/a\rfloor=2k-1$ odd, so $x^E=0$; and
$w=(2k-2)b+d+r+jd+l$ with $d+r+jd+l<b$ has
$\lfloor w/b\rfloor=2k-2$ even, so $y^E=1$.
Then $w+a=J+jd+l$ lies in case (D) of Lemma~\ref{setup:lem:Etable} in block $D_{j+1}$ with offset $l$,
and $w+b=J+(j+1)d+l$ lies in block $D_{j+2}$ with offset $l$.
Here $j+1\le2k-1$ and $l<m$, so $y^E_{w+a}=1$, $x^E_{w+a}=0$;
and for $w+b$ either $j+2\le2k-1$ with offset $l<m$, or
$j+2=2k$, so again $y^E_{w+b}=1$, $x^E_{w+b}=0$.
The B-versions are the
same computation in the row-(D) coordinates $q=\lfloor(v-J)/d\rfloor$,
$i=(v-J)\bmod d$ (the table row is $q+1$): $q=(2k-1)-j-1$,
$i=m-1-l$ for $w=B(2k-1,j,l)$; $q=2(2k-1)-j-1$, $i=d-1-l$ for
$w+a$; and $q=2(2k-1)-j$, $i=d-1-l$ for $w+b$. At $w$ we have
$q+1\le2k-1$ and $i<m$, so $y^E_w=1$, $x^E_w=0$; at $w+a$ and
$w+b$ we have $q+1\ge2k$, so $y^E=1$, $x^E=0$ by row (D) of
Lemma~\ref{setup:lem:Etable}. In Lean they are proved this way
(\texttt{kcellB\_bot\_eq}, \texttt{kcellB\_bot\_add\_a},
\texttt{kcellB\_bot\_add\_b}).
\end{proof}

\subsection{What is proved, and where}\label{setup:ss:roadmap}

Let $F$ be a tour and $\kappa$ its defect sequence. The proof
shows $\kappa_v=0$ for all $v<n$, in six steps; Sections in
brackets refer to the parts of this section.

\begin{enumerate}
\item[(G5)] {\em Support and sign} [Sections~\ref{flow:sec},
\ref{close:sec}]: $\kappa_v=0$ for every $v<n$ that is not a cell,
and for a cell of row $t$, $\kappa_v\in\{0,\varepsilon(t)\}$. This
is the main statement; its proof is a descending-weight argument on
the states of Section~\ref{setup:ss:param}, driven by a certificate
table of $38$ rows. Lean: \texttt{kG5\_of\_tab}
(\path{Proofs/Conj3UK_FlowTab.lean}), producing the predicate
\texttt{kG5Prop} (\path{Proofs/Conj3UK_Close.lean}).
\item[(G6)] {\em Up-closure} [Sections~\ref{arcs:sec}, \ref{close:sec}]: if an
A-cell $A(t,j,l)$ with $t<2k-1$ has $\kappa=\varepsilon(t)$, then
$\kappa(A(t+1,j,l))=\kappa(A(t+1,j+1,l))=\varepsilon(t+1)$; same
for B-cells. It is a local computation with the bits equations
\eqref{setup:eq:bitsx}--\eqref{setup:eq:bitsy} at the two children. Lean:
\texttt{kG6\_A} (\path{Proofs/Conj3UK_Cells.lean}),
\texttt{kG6\_B} (\path{Proofs/Conj3UK_Tail.lean}).
\item[(G7)] {\em Conflict}: a $2$-factor cannot have $\kappa=1$ at
two bottom cells $A(2k-1,j_0,l_0)$, $B(2k-1,j_1,l_1)$ with
$l_0+l_1=m-1$ and $j_0+j_1\in\{2k-3,2k-2\}$; the two bits
equations then force $2\le1$. Lean: \texttt{kG7}
(\path{Proofs/Conj3UK_Cells.lean}).
\item[(G9)/(G10)] {\em Arcs} [Section~\ref{arcs:sec}]: for a bottom
cell $c$ the two $b$-edges of $E$ at $c$ and $c+a$ cut the tour $E$
into two arcs $Z_A(j,l)$, $Z_B(j,l)$; a slot that crosses an arc
with both ends below $n$ carries no $E$-edge, except the two $b$-slots
of $c$ itself where the $E$-value is $1$ (G9); and every cell
crossing an arc with $\kappa$-support is either $c$, or on the same
side with a strictly larger column index (G10(i)), or a $B$-cell in
the conflict configuration of (G7) (G10(ii)). Lean: \texttt{kZA},
\texttt{kZB}, \texttt{karc\_G9x}, \texttt{karc\_G9y},
\texttt{karc\_G10A}, \texttt{karc\_G10B}.
\item[(G11)] {\em Closure} [Section~\ref{close:sec}]: if
$\kappa\not\equiv0$ below $n$, G5 and G6 give a bottom cell with
$\kappa=1$; take one with maximal column index $j$ and let $Z$ be
the corresponding arc. A crossing cell $c'$ other than $c$ is
excluded by G10 with the maximality of $j$ (same-side cells have
larger $j$; G7 kills the conflict pair), so $\kappa_{c'}=0$ there,
and the bits equations put the corresponding indicator at $0$ on
both slot ends; at $c$ itself the two $b$-slots are the
$E$-edges of the arc. Hence no $F$-edge crosses $Z$, and the vertex
set of $Z$ is nonempty, proper and closed under $F$-edges, so $F$
is not a tour (\texttt{not\_closed\_of\_tour}). Equivalently
$\kappa\equiv0$ below $n$ for a tour. Lean: \texttt{kup\_A},
\texttt{kup\_B}, \texttt{kclosed\_of\_slots}, \texttt{kG11\_A},
\texttt{kG11\_B}, \texttt{kk\_zero\_of\_tourK}.
\item[(G12)] {\em Assembly}: by (G11) a tour $F$ has the indicator
table of $E$ (\texttt{kind\_table\_of\_tour}), so $F=E$ by
Lemma~\ref{setup:lem:eqE}; and $E$ exists by
Theorem~\ref{thm-main}(i). Lean: \texttt{keq\_tours},
\texttt{unique\_tour\_K\_of\_tight}, \texttt{unique\_tour\_K}.
\end{enumerate}

The steps are independent of the parity of $k$ and of the size of
$m$; the only input from number theory is $\gcd(r,d)=1$, used in
the tail vanishing of Section~\ref{flow:sec} (and carried as a
hypothesis in its certificate table) and in the existence
theorem. For
$\alpha=2$ the same scheme would need $k=1$, where the cell
domain has $t=1$ only; Section~\ref{ss:assembly} proves that case
directly by its own local rules, and the general proof below is
not applied there. Nothing in Sections~\ref{flow:sec}---\ref{close:sec}
depends on $r>d/2$ beyond the standing hypothesis
\eqref{setup:eq:hyp}.

\subsection{G5: support and sign of the defect}\label{flow:sec}

Throughout this section we assume \eqref{setup:eq:hyp}, i.e.\ $k\ge2$,
$0<d$, $r<d<2r$ and $\gcd(r,d)=1$, and we let $F$ be a $2$-factor of
$\Pi(a,b,n)$ with defect sequence $\kappa$; by Lemma~\ref{setup:lem:bits}
the sequence $\kappa$ satisfies the bits equations
\eqref{setup:eq:bitsx}--\eqref{setup:eq:bitsy} for all $v<n$, which in
Lean is the predicate \texttt{IsKBits} $k\,d\,r\,F\,\kappa$
(\path{Proofs/Conj3UK_Bits.lean}). Recall from
Section~\ref{setup:ss:cells} the cells $A(t,j,l)=ta+jd+l$ and
$B(t,j,l)=C_0-A(t,j,l)$ with $1\le t\le 2k-1$, $0\le j<t$, $0\le l<m$,
their sign $\varepsilon(t)=+1$ for $t$ odd and $-1$ for $t$ even, and
from Section~\ref{setup:ss:param} the states $w<Q_b$, where
$Q_b=(4k-2)b$.

The goal here and in the parts that follow is the cell sign rule (G5),
i.e.\ the predicate \texttt{kG5Prop} of \path{Proofs/Conj3UK_Close.lean}:
\begin{itemize}
\item[(G5a)] $\kappa_w=0$ for every $w<n$ that is neither an $A$-cell nor a
$B$-cell;
\item[(G5b)] $\kappa_{A(t,j,l)}\in\{0,\varepsilon(t)\}$ and
$\kappa_{B(t,j,l)}\in\{0,\varepsilon(t)\}$ for $1\le t\le2k-1$, $j<t$,
$l<m$.
\end{itemize}
This subsection proves the part of (G5) that does not use the certificate
table, and sets up the flow bound from which the rest follows. It has two
steps. First (Subsection~\ref{flowA:ss:tail}) we show that the defect
vanishes outright on the window $[Q_b,n)$ (Theorem~\ref{flowA:lem:tail};
Lean \texttt{kk\_tail\_zero}); this uses only the bits equations and the
coprimality $\gcd(r,d)=1$, not the table. Second
(Subsection~\ref{flowA:ss:flow}) we introduce the flow bookkeeping: a
state $(w,c)$ with a sign $c\in\{+1,-1\}$, four moves $w\pm a$, $w\pm b$,
the row weights read off from the indicator table of $E$, and the per-row
inequalities that the bits equations imply. Chaining these inequalities
along a rank function, with the window $[Q_b,n)$ serving as an exit,
gives a bound $c\,\kappa_w\le B(w,c)$ for every state
(Theorem~\ref{flowA:thm:flowtail}); if $B$ is $\le1$ at a cell with
sign $c=\varepsilon(t)$ and $\le0$ at a cell with sign
$c=-\varepsilon(t)$ and off the cells, the bound is exactly (G5)
(Corollary~\ref{flowA:cor:G5}).

The remaining ingredients are supplied in the parts that follow.
The next part puts forward the certificate: a move rule
$\mathrm{mv}=\texttt{kmvT}$, a rank $\rho=\texttt{krhoT}$ on the states
$w<Q_b$ and a bound $B=\texttt{kwantT}$, written in the block
coordinates $w=qa+u$, $u=sd+c'$, by a table of $38$ rows (nine $S$-rows
and the complementary $P$-rows). The legality of the chosen move, the
rank decrease (or the exit into $[Q_b,n)$), and the required values of
\texttt{kwantT} off cells and at cells are verified for that table in the
same place. What remains is the per-row \emph{tightness} inequality
\texttt{kTabTight} (the weight of the chosen move plus the value of
\texttt{kwantT} at its landing state is at most the value at the starting
state), which is checked row by row in the last part. With these
inputs, the theorem \texttt{kG5\_of\_tab}
(\path{Proofs/Conj3UK_FlowTab.lean}) gives (G5) for every $2$-factor:
it applies Theorem~\ref{flowA:thm:flowtail} to $\texttt{kmvT}$,
$\texttt{krhoT}$, $\texttt{kwantT}$ and the corollary
Corollary~\ref{flowA:cor:G5}.


\subsubsection{Tail vanishing on $[Q_b,n)$}\label{flowA:ss:tail}

We keep the standing hypotheses \eqref{setup:eq:hyp} and put
\[
\Lambda:=a+b=2b-d=n-Q_b .
\]
Let $\kappa$ satisfy the bits equations \eqref{setup:eq:bitsx}--%
\eqref{setup:eq:bitsy}; no assumption other than \eqref{setup:eq:hyp} is
used in this subsubsection.

\begin{lemma}[Geometry of the window]\label{flowA:lem:tailgeom}
$n=Q_b+a+b$, $Q_b+a=n-b$, $Q_b+b=n-a$, and $Q_b<n<Q_b+2b$; in
particular $[Q_b,n)$ has length $\Lambda=a+b$. (Lean: \texttt{k\_n\_eq\_Qb\_add},
\texttt{ktail\_na\_eq}, \texttt{ktail\_nb\_eq}, \texttt{kQb\_lt\_n},
\path{Proofs/Conj3UK_Cells.lean}, \path{Proofs/Conj3UK_Tail.lean},
\path{Proofs/Conj3UK_FlowTail.lean}.)
\end{lemma}
\begin{proof}
By definition $Q_b=(4k-2)b$, so
$n-Q_b=4kb-d-(4k-2)b=2b-d$. Since $b=a+d$ we have
$2b-d=b+(b-d)=b+a$. Adding $a$, resp.\ $b$, to $Q_b$ gives
$Q_b+a=n-b$ and $Q_b+b=n-a$. As $a,b>0$ we get $Q_b<n$, and
$n-Q_b=a+b<2b$ gives $n<Q_b+2b$.
\end{proof}

\begin{lemma}[Values of $E$ on the tail]\label{flowA:lem:tailE}
Let $n-b\le v<n$. Then $y^E_v=0$. If moreover $v\ge n-a$, then
$x^E_v=0$; if $n-b\le v<n-a$, then $x^E_v=1$. (Lean:
\texttt{ktail\_kyE\_zero}, \texttt{ktail\_kxE\_zero},
\texttt{ktail\_kxE\_one}, \path{Proofs/Conj3UK\_Tail.lean}.)
\end{lemma}
\begin{proof}
The vertices $v\ge n-b$ satisfy $v\ge E_0=J+(4k-1)d$, i.e.\ they lie in
row (R) of Lemma~\ref{setup:lem:Etable} (\texttt{ktail\_E0\_le\_nb},
\texttt{ktail\_E0\_le\_na}). There $y^E_v=1$ iff
$\lfloor M(v)/b\rfloor$ is odd and $x^E_v=1$ iff
$\lfloor M(v)/a\rfloor$ is odd, with $M(v)=n-1-v$. If $v\ge n-b$, then
$0\le M(v)<b$, so $\lfloor M(v)/b\rfloor=0$ is even and $y^E_v=0$. If
$v\ge n-a$, then $M(v)<a$ and $x^E_v=0$. If $n-b\le v<n-a$, then
$a\le M(v)<b<2a$ (since $b=a+d<2a$), so
$\lfloor M(v)/a\rfloor=1$ is odd and $x^E_v=1$.
\end{proof}

Since a $b$-edge issuing from $v\ge n-b$ leaves the board, and an
$a$-edge issuing from $v\ge n-a$ leaves the board, we have $y_v(F)=0$
for $v\ge n-b$ and $x_v(F)=0$ for $v\ge n-a$. Subtracting these from the
bits equations gives two relations on the tail.

\begin{lemma}[Tail relations]\label{flowA:lem:tailrel}
For $n-b\le v<n$ one has $\kappa_v=-\mathrm{lagZ}(\kappa,a,v)$, and for
$n-a\le v<n$ one has $\kappa_v=-\mathrm{lagZ}(\kappa,b,v)$. (Lean:
\texttt{ktail\_rel\_y}, \texttt{ktail\_rel\_x\_zero},
\path{Proofs/Conj3UK\_Tail.lean}.)
\end{lemma}
\begin{proof}
For $v\ge n-b$, $y_v(F)=0$ by the remark above, and
$y^E_v=0$ by Lemma~\ref{flowA:lem:tailE}; the $y$-equation
\eqref{setup:eq:bitsy} becomes $0=0-\kappa_v-\mathrm{lagZ}(\kappa,a,v)$.
For $v\ge n-a$, $x_v(F)=0$ and $x^E_v=0$ by Lemma~\ref{flowA:lem:tailE},
and \eqref{setup:eq:bitsx} becomes $0=0+\kappa_v+\mathrm{lagZ}(\kappa,b,v)$.
\end{proof}

Write $z_w:=\kappa_{Q_b+w}$ for $0\le w<\Lambda$. The two relations say that
step $a$ backwards or step $b$ backwards changes the sign of $z$, as
long as one stays inside the window.

\begin{lemma}[Flip relation]\label{flowA:lem:flip}
For $0\le w<\Lambda$,
\[
z_{(w+b)\bmod \Lambda}=-z_w .
\]
Iterating, $z_{(w+ib)\bmod \Lambda}=(-1)^i z_w$ for all $i\ge0$. (Lean:
\texttt{ktail\_flip}, \texttt{ktail\_flip\_iter},
\path{Proofs/Conj3UK\_Tail.lean}.)
\end{lemma}
\begin{proof}
If $w+b<\Lambda$, then $(w+b)\bmod \Lambda=w+b$ and
$v=Q_b+w+b$ satisfies $Q_b+b=n-a\le v<Q_b+\Lambda=n$, so by
Lemma~\ref{flowA:lem:tailrel}, $\kappa_v=-\mathrm{lagZ}(\kappa,b,v)=-\kappa_{v-b}=-z_w$.
If $w+b\ge \Lambda$, then $w\ge \Lambda-b=a$, so $(w+b)\bmod \Lambda=w-a$, the vertex
$v=Q_b+w$ satisfies $Q_b+a=n-b\le v<n$, and
$\kappa_v=-\mathrm{lagZ}(\kappa,a,v)=-\kappa_{v-a}=-z_{w-a}$. (In both
cases the lag is nonzero because $v$ exceeds the lag: $v\ge Q_b+b>b$ in
the first case and $v\ge Q_b+a>a$ in the second.) The iteration follows
by induction on $i$, using $(w+(i+1)b)\bmod \Lambda=((w+ib)\bmod \Lambda+b)\bmod \Lambda$.
\end{proof}

\begin{lemma}[Odd $d$]\label{flowA:lem:tailodd}
Let $d$ be odd. Then $\Lambda$ is odd and $z_w=0$ for all $0\le w<\Lambda$. (Lean:
\texttt{ktail\_L\_odd}, \texttt{ktail\_zero\_odd},
\texttt{kk\_tail\_zero\_odd}, \path{Proofs/Conj3UK\_Tail.lean}.)
\end{lemma}
\begin{proof}
$\Lambda=(4k-1)d+2r$ is odd because $d$ is. Apply the iteration of
Lemma~\ref{flowA:lem:flip} with $i=\Lambda$: since $\Lambda b\equiv0\pmod \Lambda$, the left
side is $z_w$, so $z_w=(-1)^\Lambda z_w=-z_w$, whence $2z_w=0$.
\end{proof}

\begin{lemma}[Even $d$: alternating pattern]\label{flowA:lem:tailalt}
Let $d$ be even. Then $r$, $a$, $b$ are odd, $\Lambda$ is even, and
$\gcd(b,\Lambda)=1$. Consequently, for $0\le w<\Lambda$,
\[
z_w=(-1)^w z_0 .
\]
(Lean: \texttt{ktail\_r\_odd}, \texttt{ktail\_a\_odd},
\texttt{ktail\_b\_odd}, \texttt{ktail\_gcd\_b\_L},
\texttt{ktail\_z\_alt}, \path{Proofs/Conj3UK\_Tail.lean}.)
\end{lemma}
\begin{proof}
If $r$ were even, $2$ would divide $\gcd(r,d)=1$, a contradiction; so $r$
is odd and $a=(2k-1)d+r$, $b=2kd+r$ are odd, while $\Lambda=a+b$ is even.
Next $\gcd(b,\Lambda)=\gcd(b,b+a)=\gcd(b,a)=\gcd(a+d,a)=\gcd(d,a)=
\gcd(d,(2k-1)d+r)=\gcd(d,r)=1$. Choose $i\ge0$ with
$ib\equiv w\pmod \Lambda$. By Lemma~\ref{flowA:lem:flip},
$z_w=z_{ib\bmod \Lambda}=(-1)^i z_0$. Since $\Lambda$ is even and $b$ is odd,
reducing $ib\equiv w\pmod \Lambda$ modulo $2$ gives $i\equiv w\pmod2$, so
$(-1)^i=(-1)^w$.
\end{proof}

It remains to show $z_0=0$ in the even case. For this we use a chain of
$4k$ rows that starts near $0$ and ends at $Q_b+a+\delta$ for
$\delta\in\{0,1\}$; at each row the bits equation relates
$\kappa_{R_i}$ to the value at the previous row, and the indicators of
$E$ along the chain give the signs so that all signed terms have the same
sign.

\begin{lemma}[Chain of rows]\label{flowA:lem:chain}
Assume \eqref{setup:eq:hyp} and let $\kappa$ satisfy the bits equations.
Fix $\delta\in\{0,1\}$ and put $p_0:=(2k-1)d+\delta$. Define
$R_i\in\mathbb N$ ($0\le i\le4k-1$) and lags $\lambda_i$ by
\[
R_0=p_0,\qquad
R_i=R_{i-1}+\lambda_i\quad(1\le i\le4k-1),
\]
where $\lambda_i=b$ if $1\le i\le2k-2$ or $i=4k-1$, and
$\lambda_i=a$ if $2k-1\le i\le4k-2$. Then:
\begin{enumerate}
\item[(a)] $R_i=p_0+ib$ for $0\le i\le2k-2$;
$R_{2k-2+j}=p_0+(2k-2)b+ja$ for $0\le j\le2k$;
$R_{4k-1}=Q_b+a+\delta$. Moreover $R_i<n-a$ for all $i\le4k-1$,
$R_i<n-b$ for all $i\le4k-2$, and $R_i-\lambda_i=R_{i-1}$ for
$1\le i\le4k-1$.
\item[(b)] $\displaystyle\sum_{i=0}^{4k-1}(-1)^i\bigl(\kappa_{R_i}+\kappa_{R_i-\lambda_i}\bigr)
=-\kappa_{Q_b+a+\delta}$, where for $i=0$ the second term is absent
(indeed $R_0=p_0=(2k-1)d+\delta<a$, since $\delta\le1<r$; in Lean the
lag is $a$ at row $0$ and $\mathrm{lagZ}(\kappa,a,R_0)=0$).
\item[(c)] Every summand $(-1)^i\bigl(\kappa_{R_i}+\kappa_{R_i-\lambda_i}\bigr)$
is $0$ or $1$, and in particular is $\ge0$.
\end{enumerate}
Hence $\kappa_{Q_b+a+\delta}\le0$. (Lean: \texttt{kchainR\_b\_range},
\texttt{kchainR\_a\_range}, \texttt{kchainR\_end},
\texttt{kchainR\_lt\_na}, \texttt{kchainR\_lt\_nb},
\texttt{kchainR\_lag\_step}, \texttt{kchain\_telescope},
\texttt{kchain\_row\_Y0}, \texttt{kchain\_row\_X},
\texttt{kchain\_row\_Y1}, \texttt{kchain\_row\_Y2},
\texttt{kchain\_row\_Yj}, \texttt{kchain\_term\_nonneg},
\texttt{kchain\_final\_nonpos}, \path{Proofs/Conj3UK\_Tail.lean}.)
\end{lemma}
\begin{proof}
(a) is the definition of $R_i$ together with the arithmetic identities
$\sum_{i=1}^{2k-2}b+(2k)\,a+b=(4k-2)b+a-(2k-1)d$ and the bounds on
the running sums (\texttt{kchainR\_le\_lin} and the comparison with
$n-a$, $n-b$); the last row is $p_0+(2k-2)b+2ka+b=Q_b+a+\delta$
because $b=a+d$ and $Q_b=(4k-2)b$.

(b) Here $r\ge2$: if $r=0$ then $d<2r=0$ contradicts $d>0$; if $r=1$
then $r<d$ gives $d\ge2$, so $2r=2\le d$, against $d<2r$. Equivalently
$r\ge2$ is \texttt{ktail\_r\_ge\_two} in Lean. Hence $R_0=(2k-1)d+\delta<a$
since $\delta\le1<r$. Therefore $\mathrm{lagZ}(\kappa,a,R_0)=0$, and for $i\ge1$ the
lag term at $R_i$ is $\kappa_{R_i-\lambda_i}=\kappa_{R_{i-1}}$. The sum
telescopes: for $1\le j\le4k-2$ the value $\kappa_{R_j}$ occurs in the
terms $i=j$ and $i=j+1$ with opposite signs, $\kappa_{R_0}$ occurs with
$+1$ in $i=0$ and $-1$ in $i=1$, and only $i=4k-1$ remains, with sign
$(-1)^{4k-1}=-1$.

(c) If $i$ is a $Y$-row, i.e.\ $i=0$ or $2k-1\le i\le4k-2$, the
$y$-equation \eqref{setup:eq:bitsy} at $v=R_i$ reads
\[
\kappa_{R_i}+\kappa_{R_{i-1}}=y^E_{R_i}-y_{R_i}(F)\in\{y^E_{R_i}-1,\;y^E_{R_i}\},
\]
because $y_{R_i}(F)\in\{0,1\}$. If $i\in\{1,\dots,2k-2\}\cup\{4k-1\}$
is an $X$-row, the $x$-equation \eqref{setup:eq:bitsx} at $v=R_i$ reads
\[
\kappa_{R_i}+\kappa_{R_{i-1}}=x_{R_i}(F)-x^E_{R_i}\in\{-x^E_{R_i},\;1-x^E_{R_i}\}.
\]
The row values of $E$ along the chain, read off from
Lemma~\ref{setup:lem:Etable} at the rows listed in (a), are:
$y^E_{R_0}=1$; $x^E_{R_i}=1$ iff $i$ is odd for $1\le i\le2k-2$;
$y^E_{R_{2k-1}}=0$, $y^E_{R_{2k}}=1$, and for $j\ge3$,
$y^E_{R_{2k-2+j}}=1$ iff $j$ is even; and $x^E_{R_{4k-1}}=1$
(Lean: \texttt{kchain\_row\_Y0}, \texttt{kchain\_row\_X},
\texttt{kchain\_row\_Y1}, \texttt{kchain\_row\_Y2},
\texttt{kchain\_row\_Yj}). Since $2k-2$ is even, each of these is the
assertion
\[
\begin{array}{ll}
X\text{-row:} & x^E_{R_i}=1 \iff i\text{ odd},\\
Y\text{-row:} & y^E_{R_i}=1 \iff i\text{ even}.
\end{array}
\]
In an $X$-row with $i$ even, $x^E=0$ and the summand is $x_{R_i}(F)\in\{0,1\}$;
with $i$ odd, $x^E=1$ and the summand is
$(x_{R_i}(F)-1)\cdot(-1)=1-x_{R_i}(F)\in\{0,1\}$. In a $Y$-row with $i$
even, $y^E=1$ and the summand is $1-y_{R_i}(F)\in\{0,1\}$; with $i$ odd,
$y^E=0$ and the summand is $(-y_{R_i}(F))\cdot(-1)=y_{R_i}(F)\in\{0,1\}$.
This proves (c), and (b) and (c) together give
$-\kappa_{Q_b+a+\delta}\ge0$.
\end{proof}

\begin{theorem}[Tail vanishing]\label{flowA:lem:tail}
Assume \eqref{setup:eq:hyp} and let $\kappa$ satisfy the bits
equations. Then $\kappa_v=0$ for all $v$ with $Q_b\le v<n$. (Lean:
\texttt{kk\_tail\_zero}, \path{Proofs/Conj3UK\_Tail.lean}.)
\end{theorem}
\begin{proof}
Write $v=Q_b+w$ with $0\le w<\Lambda$. If $d$ is odd, $z_w=0$ by
Lemma~\ref{flowA:lem:tailodd}. Let $d$ be even and put $c=z_0$, so
$z_w=(-1)^w c$ by Lemma~\ref{flowA:lem:tailalt}. In particular $a$ is
odd, so $z_a=-c$ and $z_{a+1}=c$; both correspond to vertices of the
tail because $a+1<\Lambda=a+b$. Lemma~\ref{flowA:lem:chain} with $\delta=0$
gives $\kappa_{Q_b+a}=z_a=-c\le0$, and with $\delta=1$ gives
$\kappa_{Q_b+a+1}=z_{a+1}=c\le0$. Hence $c=0$ and $z_w=0$ for every $w$.
\end{proof}

Theorem~\ref{flowA:lem:tail} will be used only to declare a move that
lands in $[Q_b,n)$ an exit of the flow: at such a vertex the defect
vanishes for every sequence satisfying the bits equations.


\subsubsection{The flow bound}\label{flowA:ss:flow}

We keep the standing hypotheses \eqref{setup:eq:hyp}, and we let $\kappa$
satisfy the bits equations for all $v<n$. A \emph{state} is a pair
$(w,c)$ with $w$ a natural number and $c\in\{+1,-1\}$ a sign; the
successor row of a state depends on the \emph{move} taken there.

\begin{definition}[Moves, rows and weights]\label{flowA:def:data}
Let $u\ge0$ be a row and $c\in\{+1,-1\}$. The four move tags are
$\mathrm{Am}$, $\mathrm{Ap}$, $\mathrm{Bm}$, $\mathrm{Bp}$; their
\emph{successor rows} are the integers
\[
\begin{array}{c|cccc}
m&\mathrm{Am}&\mathrm{Ap}&\mathrm{Bm}&\mathrm{Bp}\\ \hline
\nu(\tau,w)&w-b&w+b&w-a&w+a .
\end{array}
\]
A move $\tau$ at row $w$ is \emph{legal} if $w+b<n$ when $\tau=\mathrm{Ap}$,
$w+a<n$ when $\tau=\mathrm{Bp}$, and always for $\tau=\mathrm{Am},\mathrm{Bm}$
(Lean: legality is the predicate \texttt{KLegal} of
\path{Proofs/Conj3UK\_Flow.lean}; the tags are \texttt{KMove},
and $\nu$ is \texttt{knext}). For a function $f:\mathbb N\to\mathbb Z$ and an
integer $s$ put $\mathrm{kstepVal}(f,s):=f_s$ if $s\ge0$ and
$\mathrm{kstepVal}(f,s):=0$ if $s<0$ (\texttt{kstepVal}). The \emph{row weights} at row $u$ and sign $c$ are
\[
\mathrm{wt}_X(u,c)=\begin{cases}0,&u\ge n-a,\\ 1-x^E_u,&u<n-a,\ c=+1,\\
x^E_u,&u<n-a,\ c=-1,\end{cases}
\qquad
\mathrm{wt}_Y(u,c)=\begin{cases}0,&u\ge n-b,\\ y^E_u,&u<n-b,\ c=+1,\\
1-y^E_u,&u<n-b,\ c=-1,\end{cases}
\]
and the \emph{weight of a move} $\tau$ at row $w$ with sign $c$ is
\begin{align*}
\mathrm{wt}(\mathrm{Am},w,c)&=\mathrm{wt}_X(w,c), &
\mathrm{wt}(\mathrm{Ap},w,c)&=\mathrm{wt}_X(w+b,c),\\
\mathrm{wt}(\mathrm{Bm},w,c)&=\mathrm{wt}_Y(w,c), &
\mathrm{wt}(\mathrm{Bp},w,c)&=\mathrm{wt}_Y(w+a,c).
\end{align*}
(Lean: \texttt{kwtX}, \texttt{kwtY}, \texttt{kwt},
\path{Proofs/Conj3UK\_Flow.lean}.)
\end{definition}

Note that $\mathrm{wt}\in\{0,1\}$ always: the weights are $0$ or $1$
minus an indicator value. The following step inequality is the only
place where the bits equations are used; it holds for both signs.

\begin{lemma}[Row inequalities]\label{flowA:lem:row}
Let $u<n$ and $c\in\{+1,-1\}$. Then
\[
c\,\kappa_u\le \mathrm{wt}_X(u,c)+(-c)\,\mathrm{lagZ}(\kappa,b,u),
\qquad
c\,\kappa_u\le \mathrm{wt}_Y(u,c)+(-c)\,\mathrm{lagZ}(\kappa,a,u).
\]
(Lean: \texttt{krow\_x}, \texttt{krow\_y},
\path{Proofs/Conj3UK\_Flow.lean}.)
\end{lemma}
\begin{proof}
Suppose first $u<n-a$. By \eqref{setup:eq:bitsx},
$\kappa_u+\mathrm{lagZ}(\kappa,b,u)=x_u(F)-x^E_u$. Since
$x_u(F)\in\{0,1\}$, this quantity lies in
$\{-x^E_u,\,1-x^E_u\}$. For $c=+1$ this says
$\kappa_u\le 1-x^E_u-\mathrm{lagZ}(\kappa,b,u)=\mathrm{wt}_X(u,1)-\mathrm{lagZ}(\kappa,b,u)$;
for $c=-1$ it says
$-\kappa_u\le x^E_u+\mathrm{lagZ}(\kappa,b,u)=\mathrm{wt}_X(u,-1)+\mathrm{lagZ}(\kappa,b,u)$.
If $u\ge n-a$, then $u>n-b$, and neither an $a$-edge nor a $b$-edge
issues from $u$; by Lemma~\ref{flowA:lem:tailE} also $x^E_u=0$, so
\eqref{setup:eq:bitsx} gives $\kappa_u=-\mathrm{lagZ}(\kappa,b,u)$ and
the first inequality holds with $\mathrm{wt}_X=0$. The second inequality
is the same argument with \eqref{setup:eq:bitsy}: if $u<n-b$, then
$\kappa_u+\mathrm{lagZ}(\kappa,a,u)=y^E_u-y_u(F)\in\{y^E_u-1,\,y^E_u\}$,
which for $c=+1$ gives $\kappa_u\le y^E_u-\mathrm{lagZ}$ and for $c=-1$
gives $-\kappa_u\le 1-y^E_u+\mathrm{lagZ}$; if $u\ge n-b$ then
$y_u(F)=y^E_u=0$ and $\kappa_u=-\mathrm{lagZ}(\kappa,a,u)$.
\end{proof}

\begin{lemma}[Move step]\label{flowA:lem:step}
Let $w<n$, let $\tau$ be legal at $w$ and let $c\in\{+1,-1\}$. Then
\[
c\,\kappa_w\le \mathrm{wt}(\tau,w,c)+(-c)\,\mathrm{kstepVal}(\kappa,\nu(\tau,w)).
\]
(Lean: \texttt{kstep\_Am}, \texttt{kstep\_Ap}, \texttt{kstep\_Bm},
\texttt{kstep\_Bp}, \texttt{kstep\_move},
\path{Proofs/Conj3UK\_Flow.lean}.)
\end{lemma}
\begin{proof}
We treat the four cases. For $\tau=\mathrm{Am}$, apply the first inequality
of Lemma~\ref{flowA:lem:row} at $u=w$ and use
$\mathrm{kstepVal}(\kappa,w-b)=\mathrm{lagZ}(\kappa,b,w)$
(\texttt{kstepVal\_sub}). For $\tau=\mathrm{Bm}$, apply the second
inequality at $u=w$ and use
$\mathrm{kstepVal}(\kappa,w-a)=\mathrm{lagZ}(\kappa,a,w)$. For
$\tau=\mathrm{Ap}$, the move is legal, so $u=w+b<n$; the first inequality
at $u$ reads
$c\,\kappa_{w+b}\le \mathrm{wt}_X(w+b,c)+(-c)\,\kappa_w$ because
$\mathrm{lagZ}(\kappa,b,w+b)=\kappa_w$. Rearranging this inequality
gives the claim: for $c=1$ it reads
$\kappa_{w+b}\le \mathrm{wt}_X(w+b,1)-\kappa_w$, so
$\kappa_w\le\mathrm{wt}_X(w+b,1)-\kappa_{w+b}$; for $c=-1$ it reads
$-\kappa_{w+b}\le \mathrm{wt}_X(w+b,-1)+\kappa_w$, so
$-\kappa_w\le\mathrm{wt}_X(w+b,-1)+\kappa_{w+b}$. In both cases
\[
c\,\kappa_w\le \mathrm{wt}_X(w+b,c)+(-c)\,\kappa_{w+b}
=\mathrm{wt}(\mathrm{Ap},w,c)+(-c)\,\mathrm{kstepVal}(\kappa,w+b).
\]
For $\tau=\mathrm{Bp}$, the second inequality at $u=w+a<n$ reads
$c\,\kappa_{w+a}\le \mathrm{wt}_Y(w+a,c)+(-c)\,\kappa_w$, and the same
rearrangement (separately for the two signs) gives the claim.
\end{proof}

The next theorem chains the move inequalities along a rank. The rank is
a function of the state $(w,c)$; the successor state is
$(\nu(\tau,w),-c)$, with the sign reversed (the coefficient $-c$ in front
of the successor value in Lemma~\ref{flowA:lem:step}). A move whose
successor row lies in the tail $[Q_b,n)$ is an exit: by
Theorem~\ref{flowA:lem:tail} the defect vanishes there, so the chain
stops without needing a rank.

\begin{theorem}[Flow bound with tail exits]\label{flowA:thm:flowtail}
Assume \eqref{setup:eq:hyp}, let $\kappa$ satisfy the bits equations,
and let
\[
\mathrm{mv}:\mathbb N\times\{+1,-1\}\to\{\mathrm{Am},\mathrm{Ap},\mathrm{Bm},\mathrm{Bp}\},
\quad
\rho:\mathbb N\times\{+1,-1\}\to\mathbb N,
\quad
B:\mathbb N\times\{+1,-1\}\to\mathbb Z
\]
be functions. Suppose that for every $w<Q_b$ and every $c\in\{+1,-1\}$:
\begin{enumerate}
\item[(i)] the move $\mathrm{mv}(w,c)$ is legal at $w$;
\item[(ii)] for $r:=\nu(\mathrm{mv}(w,c),w)$ one has
\[
r<0,\qquad\text{or}\qquad Q_b\le r<n,\qquad\text{or}\qquad
r<Q_b\ \text{ and }\ \rho(r,-c)<\rho(w,c)
\]
(where $r<Q_b$ and $Q_b\le r$ compare the integer $r$ with the naturals);
\item[(iii)]
\[
\mathrm{wt}(\mathrm{mv}(w,c),w,c)+
\begin{cases}B(r,-c),&0\le r<Q_b,\\ 0,&r<0\ \text{or}\ Q_b\le r,\end{cases}
\ \le\ B(w,c).
\]
\end{enumerate}
Then $c\,\kappa_w\le B(w,c)$ for every $w<Q_b$ and every
$c\in\{+1,-1\}$. (Lean: \texttt{kflow\_bound\_of\_rank\_tail},
\path{Proofs/Conj3UK\_FlowTail.lean}.)
\end{theorem}
\begin{proof}
Strong induction on $\rho(w,c)$. Let $w<Q_b$, $c=\pm1$, put
$r=\nu(\mathrm{mv}(w,c),w)$ and assume $c\,\kappa_{w'}\le B(w',c')$
for all states with $\rho(w',c')<\rho(w,c)$. By (i) and
Lemma~\ref{flowA:lem:step},
\[
c\,\kappa_w\le \mathrm{wt}(\mathrm{mv}(w,c),w,c)+(-c)\,\mathrm{kstepVal}(\kappa,r).
\tag{1}
\]
By (ii) there are three cases.

\emph{$r<0$.} Both $\mathrm{kstepVal}(\kappa,r)=0$ and the second term
of (iii) vanish, so (1) and (iii) give $c\,\kappa_w\le\mathrm{wt}\le B(w,c)$.

\emph{$Q_b\le r<n$.} Here $\mathrm{kstepVal}(\kappa,r)=\kappa_{r}=0$ by
Theorem~\ref{flowA:lem:tail}, and again (1) and (iii) give
$c\,\kappa_w\le B(w,c)$.

\emph{$r<Q_b$.} Then $r\ge0$ (as $r\not<0$), so
$\mathrm{kstepVal}(\kappa,r)=\kappa_r$, and $(-c)\in\{+1,-1\}$ has
smaller rank $\rho(r,-c)<\rho(w,c)$. The induction hypothesis at
$(r,-c)$ gives $(-c)\,\kappa_r\le B(r,-c)$, so (1) yields
\[
c\,\kappa_w\le \mathrm{wt}(\mathrm{mv}(w,c),w,c)+(-c)\,\kappa_r
\le \mathrm{wt}(\mathrm{mv}(w,c),w,c)+B(r,-c)\le B(w,c)
\]
by (iii).
\end{proof}

\begin{remark}
Without the tail exit, the same chaining gives
\texttt{kflow\_bound\_of\_rank} of \path{Proofs/Conj3UK\_Flow.lean}:
if $r<0$ or ($r<n$ and $\rho(r,-c)<\rho(w,c)$) for all $w<n$, and
(iii) holds with $B(r,-c)$ read as $0$ for $r<0$, then
$c\,\kappa_w\le B(w,c)$ for all $w<n$. Theorem~\ref{flowA:thm:flowtail}
is the form used below: the rank is only needed on the states $w<Q_b$,
and the window $[Q_b,n)$ is dealt with once and for all by
Theorem~\ref{flowA:lem:tail}.
\end{remark}

We now state the corollary that turns a bound of the form of
Theorem~\ref{flowA:thm:flowtail} into (G5). For a cell of row $t$ the
two signs to test are $\varepsilon(t)$ and $-\varepsilon(t)$; recall
$\varepsilon(t)\in\{+1,-1\}$.

\begin{corollary}[(G5) from a flow bound]\label{flowA:cor:G5}
Assume \eqref{setup:eq:hyp}, let $\kappa$ satisfy the bits equations, and
suppose that (i)--(iii) of Theorem~\ref{flowA:thm:flowtail} hold for
some $\mathrm{mv}$, $\rho$, $B$, and moreover:
\begin{itemize}
\item[(iv)] $B(w,1)=B(w,-1)=0$ for every $w<Q_b$ that is neither an
$A$-cell nor a $B$-cell;
\item[(v)] $B(A(t,j,l),\varepsilon(t))\le1$ and
$B(A(t,j,l),-\varepsilon(t))\le0$, and likewise with $B(t,j,l)$ in place
of $A(t,j,l)$, for $1\le t\le2k-1$, $j<t$, $l<m$.
\end{itemize}
Then (G5) holds, i.e.: $\kappa_w=0$ for every $w<n$ off the cells;
$\kappa_{A(t,j,l)}\in\{0,\varepsilon(t)\}$ and
$\kappa_{B(t,j,l)}\in\{0,\varepsilon(t)\}$ for all admissible $t,j,l$.
(Lean: \texttt{kG5\_of\_flow} (no tail exits),
\texttt{kG5\_of\_flow\_tail}, \path{Proofs/Conj3UK\_Flow.lean},
\path{Proofs/Conj3UK\_FlowTail.lean}; the passage from the two sign
bounds to the binary value is \texttt{kcell\_mem\_of\_bound}.)
\end{corollary}
\begin{proof}
By Theorem~\ref{flowA:thm:flowtail}, $c\,\kappa_w\le B(w,c)$ for
$w<Q_b$ and $c=\pm1$. Let $w<n$ be a non-cell. If $w\ge Q_b$, then
$\kappa_w=0$ by Theorem~\ref{flowA:lem:tail}. If $w<Q_b$, apply the
bound with $c=1$ and with $c=-1$ and use (iv): $\kappa_w\le0$ and
$-\kappa_w\le0$, so $\kappa_w=0$. Let now $v$ be a cell of row $t$
and put $e=\varepsilon(t)\in\{\pm1\}$. Applying the bound with $c=e$
and $c=-e$ and using (v) gives $e\,\kappa_{v}\le1$ and
$-e\,\kappa_{v}\le0$. If $e=1$ this says $0\le\kappa_{v}\le1$; if
$e=-1$ it says $0\le-\kappa_{v}\le1$, i.e.\ $-1\le\kappa_{v}\le0$.
In both cases $\kappa_{v}\in\{0,e\}$.
\end{proof}

To prove (G5) it therefore suffices to produce $\mathrm{mv}$, $\rho$
and $B$ satisfying (i)--(v) of Theorem~\ref{flowA:thm:flowtail} and
Corollary~\ref{flowA:cor:G5}. This is done by the certificate of the next
part: there $w<Q_b$ is written in the block coordinates
$w=qa+u$, $u=sd+c'$ ($0\le c'<d$) with $q,s,c'$ natural, the state
space is partitioned into $38$ rows (nine $S$-rows and the complementary
$P$-rows), and one sets $\mathrm{mv}=\texttt{kmvT}$,
$\rho=\texttt{krhoT}$, $B=\texttt{kwantT}$ as functions of the block
coordinates and the sign $c$. The closed-form definitions of
\texttt{kmvT}, \texttt{krhoT}, \texttt{kwantT} are those of
\path{Proofs/Conj3UK\_FlowTab.lean}. For these three functions the
conditions are proved as follows:
\begin{itemize}
\item[(i)] is \texttt{kT\_leg} (every move chosen by \texttt{kmvT} at
$w<Q_b$ is legal);
\item[(ii)] is \texttt{kT\_rho} (rank decrease for \texttt{krhoT}; on
an $S$-row the chosen downward move lands either negative or in a smaller
state of $S$ (\texttt{kS\_closed}), and off $S$ the chosen upward move
strictly increases $w$; the rank there is $2Q_b-w$, and the landing state
$w'$, when it is not an exit, has rank either $w'<Q_b\le 2Q_b-w$ or
$2Q_b-w'<2Q_b-w$ since $w'>w$);
\item[(iv)] is \texttt{kT\_B\_off} (the closed form \texttt{kwantT}
vanishes off the cells) and (v) is \texttt{kT\_B\_A} and
\texttt{kT\_B\_B} (at a cell it is $1$ for $c=\varepsilon(t)$ and $0$
for $c=-\varepsilon(t)$).
\end{itemize}
Condition (iii) is the single hypothesis \texttt{kTabTight} $k\,d\,r$ of
\path{Proofs/Conj3UK\_FlowTab.lean}: for every $w<Q_b$ and
$c\in\{+1,-1\}$,
\[
\mathrm{wt}(\texttt{kmvT}(w,c),w,c)
+\mathrm{kstepVal}\bigl(\tilde B_{-c},\,\texttt{knext}(\texttt{kmvT}(w,c),w)\bigr)
\le \texttt{kwantT}(w,c),
\]
where $\tilde B_{-c}(u)=\texttt{kwantT}(u,-c)$ if $u<Q_b$ and $0$
otherwise.
It is proved row by row in the last part. Granting it, the theorem
\begin{equation}\label{flowA:eq:g5oftab}
\texttt{kG5\_of\_tab}:\quad
\texttt{IsKBits}\ k\,d\,r\,F\,\kappa\ \Longrightarrow\
\texttt{kG5Prop}\ k\,d\,r\,\kappa
\end{equation}
(\path{Proofs/Conj3UK\_FlowTab.lean}) is \texttt{kG5\_of\_flow\_tail}
applied to $\texttt{kmvT}$, $\texttt{krhoT}$ and $\texttt{kwantT}$, with
hypotheses \texttt{kT\_leg}, \texttt{kT\_rho}, the hypothesis
\texttt{kTabTight} itself, and \texttt{kT\_B\_off},
\texttt{kT\_B\_A}, \texttt{kT\_B\_B}; its conclusion is the three-part
predicate \texttt{kG5Prop} of \path{Proofs/Conj3UK\_Close.lean}, which
is (G5a)--(G5b) with the cell predicate
$\texttt{KIsCellA}\vee\texttt{KIsCellB}$ (\path{Proofs/Conj3UK\_Flow.lean}).

\subsubsection{Block coordinates of a state and the far points of the four moves}
\label{flowB:ss:blocks}

Let $w<Q_b$. Since $a=(Z-1)d+r>0$, Euclidean division gives unique natural numbers
\[
q=\Big\lfloor\frac wa\Big\rfloor,\qquad u=w\bmod a,\qquad
s=\Big\lfloor\frac ud\Big\rfloor,\qquad c'=u\bmod d,
\]
so that
\[
w=q\,a+u=q\,a+(s\,d+c'),\qquad 0\le s\le Z-1,\quad 0\le c'<d,\quad s\,d+c'<a .
\]
Indeed $s\,d+c'=u<a=(Z-1)d+r$, so $s\le Z-1$, and $s=Z-1$ forces $c'<r$. The four
natural numbers $(q,u,s,c')$ are the \emph{block coordinates} of $w$; in Lean they are
\texttt{kbq}, \texttt{kbu}, \texttt{kbs}, \texttt{kbcc}, and the two division identities
are \texttt{kblock\_repr} and \texttt{kbu\_eq\_decomp}, with $\texttt{kbcc}<d$ from
\texttt{kbcc\_lt\_d} (\path{Proofs/Conj3UK\_FlowTab.lean}; see also
the remark on reading the tables in Section~\ref{flowC:tight}). Since $n=Q_b+b+a$ (\texttt{k\_n\_eq\_Qb\_add}),
$w+b<Q_b+b=n-a$ and $w+a<Q_b+a=n-b$ for every state $w$; hence the truncated
weights of Definition~\ref{flowA:def:data} never vanish on the rows of the moves
from a state (Lean: \texttt{tsbm\_lt\_nb}, \texttt{taplo\_wb\_lt\_na},
\texttt{tpbp\_w\_add\_a\_lt\_nb}).

\begin{lemma}[Far points of the four moves]\label{flowB:lem:far}
Let $w<Q_b$ have blocks $(q,s,c')$ and put $u=s\,d+c'$. Then:
\begin{enumerate}
\item[(Bm)] If $q=0$ then $w-a<0$; if $q\ge1$ then $w-a$ has blocks $(q-1,s,c')$.
\item[(Am)] If $s\ge1$ and $q\ge1$, then $w-b$ has blocks $(q-1,s-1,c')$; if $s=0$
and $q\ge2$, then $w-b$ has blocks
\[
\Bigl(q-2,\ Z-2+\Big\lfloor\frac{c'+r}{d}\Bigr\rfloor,\ (c'+r)\bmod d\Bigr),
\]
and $(Z-2+\lfloor(c'+r)/d\rfloor)d+(c'+r)\bmod d=a-d+c'<a$; if
$s=0$ and $q\le1$, then $w-b<0$.
\item[(Bp)] $w+a=(q+1)a+u$, and its blocks are $(q+1,s,c')$.
\item[(Ap)] If $u+d<a$, then $w+b=(q+1)a+(s+1)d+c'$ has blocks
$(q+1,s+1,c')$; if $u+d\ge a$, then $w+b=(q+2)a+(u+d-a)$ has blocks
$(q+2,0,u+d-a)$, where $u+d-a=c'-r$ when $s=Z-2$, $c'\ge r$, and
$u+d-a=m+c'$ when $s=Z-1$, $c'<r$; these are the only wrap possibilities.
\end{enumerate}
(Lean: \texttt{kblocks\_Bm}, \texttt{kblocks\_Am\_ge},
\texttt{kblocks\_Am\_s0} with \texttt{ksplit\_Am\_s0} and
\texttt{kAm\_s0\_lt} (\path{Proofs/Conj3UK\_FlowTab.lean}),
\texttt{tpbp\_blocks\_Bp} (\path{Proofs/Conj3UK\_TightPBp.lean}),
\texttt{taplo\_ap\_nowrap}, \texttt{taplo\_wrap\_cases},
\texttt{taplo\_ap\_wrap\_low}, \texttt{taplo\_ap\_wrap\_top}
(\path{Proofs/Conj3UK\_TightApLo.lean});
the non-wrap and wrap block identities are \texttt{taplo\_ap\_nowrap\_eq},
\texttt{taplo\_ap\_wrap\_eq}, and in the two wrap cases the sharper statements
\texttt{taphi\_ap\_wrap2} and \texttt{taphi\_ap\_wrap1} of
\path{Proofs/Conj3UK\_TightApHi.lean} give the same block coordinates.)
\end{lemma}
\begin{proof}
The four integer far rows are $w-a,w-b,w+a,w+b$ (Definition~\ref{flowA:def:data}).
For $Bm$, $w=q a+u$ and $1\le q$ give $w-a=(q-1)a+u$, and $0\le u<a$ identifies
the blocks. If $q=0$, then $w=u<a$, so $w-a<0$. For $Am$ with $s\ge1$,
$b=a+d$ (\texttt{kbb\_eq\_kba\_add}) and $u=(s d+c')$ give
$w-b=(q-1)a+((s-1)d+c')$; with $s=0$ one has $u=c'$ and
$w-b=(q-2)a+(a-d+c')$ (\texttt{kfar\_Am\_s0}), and
$a-d+c'=(Z-2+\lfloor(c'+r)/d\rfloor)d+(c'+r)\bmod d$
by \texttt{ksplit\_Am\_s0}; this lies in $[0,a)$ by
\texttt{kAm\_s0\_lt}. If $s=0$ and $q\le1$ then $w\le a+c'<a+d=b$, so
$w-b<0$. The identity for $Bp$ is immediate from $w=(q a+u)$. For $Ap$,
$w+b=(q+1)a+(u+d)$. If $u+d<a$ this is the block representation;
otherwise $u+d-a\in[1,d)$ and the carry gives $(q+2)a+(u+d-a)$, with
blocks $(q+2,0,u+d-a)$. Wrapping forces $s=Z-2$ or $s=Z-1$ by
$u<a=(Z-1)d+r$, and a comparison of $c'$ with $r$ gives the two displayed forms
of $u+d-a$ (\texttt{taplo\_wrap\_cases}, \texttt{taplo\_ap\_wrap\_low},
\texttt{taplo\_ap\_wrap\_top}). \qedhere
\end{proof}

We also record the thresholds that occur in the row conditions. With
$Z=2k$, $m=d-r$ and $U_0=2kd-r$, the order
\begin{equation}\label{flowB:eq:order}
(Z-2)d<a-2r=(Z-2)d+m<a-d=(Z-2)d+r<a-r=(Z-1)d<U_0=(Z-1)d+m<a
\end{equation}
holds by $m=d-r$ and $a=(Z-1)d+r$; this is \texttt{k\_U0\_eq}
(\path{Proofs/Conj3UK\_ArcsG9A.lean}) together with $\texttt{kcc\_lt\_kbm\_iff}$
($c'<m$ iff $c'+r<d$). Since $u=s d+c'$ with $0\le c'<d$, an inequality
$u\ge t\,d$ is $s\ge t$ when $t\in\mathbb N$, and $u\ge a-r=(Z-1)d$ is
$s=Z-1$. We use these conversions without further comment in the tables.

\subsubsection{The 38-row certificate}
\label{flowB:ss:table}

We partition the states $(w,c)$, $w<Q_b$, $c\in\{+1,-1\}$, into nine $S$ rows,
with $S2$ split into $S2a$ and $S2b$, and $29$ numbered $P$ rows. In the tables
the conditions use the block coordinates $(q,s,c')$ of $w$ from
Section~\ref{flowB:ss:blocks}, $Z=2k$, $a=(Z-1)d+r$, $U_0=Zd-r$; the condition
$c=\pm1$ is the sign of the state. The $S$ rows are pairwise disjoint and the
$29$ $P$ rows are their complement; this is proved in Lean with the decidable
predicates \texttt{kS1T}, \texttt{kS2aT}, \texttt{kS2bT}, \texttt{kS3T},
\texttt{kS4T}, \texttt{kS5T}, \texttt{kS6T}, \texttt{kS7T}, \texttt{kS8T},
\texttt{kP1T}, \texttt{kP4T}, \texttt{kP8T}, \texttt{kP9T}, \texttt{kP12T},
\texttt{kP15T}, \texttt{kP17T}, \texttt{kP19T}, \texttt{kP20T}, \texttt{kP23T},
\texttt{kP24T}, \texttt{kP27T}, \texttt{kP29T} of
\path{Proofs/Conj3UK\_FlowTab.lean}, by splitting on the inequalities
\eqref{flowB:eq:order} and on the parity of $q$; the remaining $P$ rows are the
default branch $\neg\texttt{kSRowT}\wedge\neg\texttt{kPBpT}$ (the Ap rows not
listed in the second table). Each row is a conjunction of linear inequalities
in $q,s,c'$ and the parameters, so its decision is a finite Presburger check
(Lean: \texttt{omega}; no enumeration is used in the proof).

\paragraph{The nine $S$ rows.}
\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}p{0.7cm}p{10.4cm}p{1.0cm}@{}}
\hline
row & condition & move \\ \hline
$S1$ & $q\le Z-2$, $q$ even, $c=1$, $u<(q+1)d$ & Am \\
$S2a$ & $q\le Z-4$, $q$ even, $c=-1$, $u\ge a-d$ & Bm \\
$S2b$ & $q=Z-2$, $c=-1$, $u\ge a-r$ & Bm \\
$S3$ & $q\le Z-3$, $q$ odd, $c=-1$, $u<(q+1)d$ & Am \\
$S4$ & $q=Z-1$, $c=-1$, $u<(Z-2)d$ & Am \\
$S5$ & $q\le Z-3$, $q$ odd, $c=1$, $u\ge a-d$ & Bm \\
$S6$ & $q=Z-1$, $c=1$, $u\ge a-r$ & Bm \\
$S7$ & $q=Z$, $c=1$, $m\le u<(Z-2)d$ & Am \\
$S8$ & $Z+1\le q\le 2Z-1$, $c=1$ for $q$ even and $c=-1$ for $q$ odd, $u<(Z-2)d$,
and (($c'\ge m$ and $s\ge q-Z-1$) or $s\ge q-Z+1$) & Am \\
\hline
\end{tabular}
\end{center}
(Lean: the row predicates just listed; the moves are
\texttt{kS1\_move}, \texttt{kS2a\_move}, \texttt{kS2b\_move},
\texttt{kS3\_move}, \texttt{kS4\_move}, \texttt{kS5\_move},
\texttt{kS6\_move}, \texttt{kS7\_move}, \texttt{kS8\_move}. They select
$Bm$ on $S2a,S2b,S5,S6$ and $Am$ on the other five rows; the row partition
is \texttt{kSRowT} and \texttt{kSBmT}.)

\paragraph{The 29 listed $P$ rows: the $Bp$ rows.}
\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}p{0.7cm}p{10.4cm}p{1.0cm}@{}}
\hline
row & condition & move \\ \hline
$P1$ & $q\le Z-2$, $q$ even, $c=1$, $(q+1)d\le u<(Z-1)d$ & Bp \\
$P4$ & $q=Z-2$, $c=-1$, $a-d\le u<a-r$ & Bp \\
$P8$ & $q=Z-1$, $c=1$, $a-2r\le u<a-r$ & Bp \\
$P9$ & $q\le Z-3$, $q$ odd, $c=-1$, $(q+1)d\le u<(Z-1)d$ & Bp \\
$P12$ & $q=Z$, $c=1$, $u<m$ & Bp \\
$P15$ & $q=Z$, $c=-1$, $u\ge a-2r$ & Bp \\
$P17$ & $q=Z+1$, $u<U_0$, $c=1$, $u\ge a-2r$ & Bp \\
$P19$ & $q=Z+1$, $u<U_0$, $c=-1$, $u<(Z-2)d$, $c'<m$, $s\le1$ & Bp \\
$P20$ & $Z+2\le q\le 2Z-2$, $q$ even, $c=1$, $u<(Z-2)d$,
$s\le q-Z$, and ($c'<m$ or $s\le q-Z-2$) & Bp \\
$P23$ & $Z+2\le q\le 2Z-2$, $q$ even, $c=-1$, $u\ge a-2r$ & Bp \\
$P24$ & $Z+3\le q\le 2Z-3$, $q$ odd, $c=-1$, $u<(Z-2)d$,
$s\le q-Z$, and ($c'<m$ or $s\le q-Z-2$) & Bp \\
$P27$ & $Z+1\le q\le 2Z-3$, $q$ odd, $c=1$, $u\ge a-2r$,
and ($q\ge Z+2$ or $u\ge U_0$) & Bp \\
$P29$ & $q=2Z-1$, $c=-1$ & Bp \\
\hline
\end{tabular}
\end{center}
(Lean: \texttt{kP1T}, \texttt{kP4T}, \texttt{kP8T}, \texttt{kP9T},
\texttt{kP12T}, \texttt{kP15T}, \texttt{kP17T}, \texttt{kP19T},
\texttt{kP20T}, \texttt{kP23T}, \texttt{kP24T}, \texttt{kP27T},
\texttt{kP29T}; the disjunction is \texttt{kPBpT} and the move lemma is
\texttt{kmvT\_Bp}. For example, $u\ge a-2r$ and $u<U_0$ are the linear
inequalities $\texttt{kba}\le \texttt{kbu}+2r$ and
$\texttt{kbu}+r<\texttt{kbZ}\cdot d$; $u<m$ is $\texttt{kbu}+r<d$; and
$c'<m$ is $\texttt{kbcc}+r<d$ (\texttt{kcc\_lt\_kbm\_iff}).)

\paragraph{The 16 remaining $P$ rows: the default $Ap$ rows.}
\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}p{0.7cm}p{10.4cm}p{1.0cm}@{}}
\hline
row & condition & move \\ \hline
$P2$ & $q\le Z-2$, $q$ even, $c=1$, $u\ge(Z-1)d$ & Ap \\
$P3$ & $q\le Z-4$, $q$ even, $c=-1$, $u<a-d$ & Ap \\
$P5$ & $q=Z-2$, $c=-1$, $u<a-d$ & Ap \\
$P6$ & $q\le Z-3$, $q$ odd, $c=1$, $u<a-d$ & Ap \\
$P7$ & $q=Z-1$, $c=1$, $u<a-2r$ & Ap \\
$P10$ & $q\le Z-3$, $q$ odd, $c=-1$, $u\ge(Z-1)d$ & Ap \\
$P11$ & $q=Z-1$, $c=-1$, $u\ge(Z-2)d$ & Ap \\
$P13$ & $q=Z$, $c=1$, $u\ge(Z-2)d$ & Ap \\
$P14$ & $q=Z$, $c=-1$, $u<a-2r$ & Ap \\
$P16$ & $q=Z+1$, $u<U_0$, $c=1$, $u<a-2r$ & Ap \\
$P18$ & $q=Z+1$, $u<U_0$, $c=-1$, $u\ge(Z-2)d$ & Ap \\
$P21$ & $Z+2\le q\le 2Z-2$, $q$ even, $c=1$, $u\ge(Z-2)d$ & Ap \\
$P22$ & $Z+2\le q\le 2Z-2$, $q$ even, $c=-1$, $u<a-2r$ & Ap \\
$P25$ & $Z+1\le q\le 2Z-3$, $q$ odd, $c=-1$, $u\ge(Z-2)d$,
and ($q\ge Z+2$ or $u\ge U_0$) & Ap \\
$P26$ & $Z+3\le q\le 2Z-3$, $q$ odd, $c=1$, $u<a-2r$ & Ap \\
$P28$ & $q=2Z-1$, $c=1$ & Ap \\
\hline
\end{tabular}
\end{center}
These are the sixteen rows of the complement of \texttt{kPBpT} among the states
outside \texttt{kSRowT}; the move is \texttt{kmvT\_Ap}. Together with the first
$P$ table they give the $29$ numbered $P$ rows of the certificate. The table
rows define the $38$-row
partition of the state space used in Section~\ref{flowA:ss:flow}; a state belongs to one and only one of the
$38$ rows, as is checked by the same Presburger split (Lean: the disjointness
is proved locally in each row lemma by \texttt{omega}, and the coverage in
\texttt{kTight\_SBm}, \texttt{kTight\_SAm}, \texttt{kTight\_PBp},
\texttt{kTight\_ApLo}, \texttt{kTight\_ApHi}).

\subsubsection{Legality, rank, the bound, and G5}
\label{flowB:ss:bound}

The rank used to chain the flow is
\begin{equation}\label{flowB:eq:data}
\mathrm{mv}=\texttt{kmvT},\qquad
\rho(w,c)=
\begin{cases}
w,&(w,c)\in S\quad(\texttt{kSRowT}),\\
2Q_b-w,&\text{otherwise},
\end{cases}
\qquad
\mathrm{want}(w,c)=\texttt{kwantT}(w,c).
\end{equation}
Here $\texttt{kmvT}$ is the move rule of the two tables above: within $S$ it
takes $Bm$ on $S2a,S2b,S5,S6$ and $Am$ otherwise; outside $S$ it takes $Bp$
on the thirteen listed rows and $Ap$ otherwise (Lean: \texttt{kmvT},
\texttt{kmvT\_Bm}, \texttt{kmvT\_Am}, \texttt{kmvT\_Bp},
\texttt{kmvT\_Ap}, \path{Proofs/Conj3UK\_FlowTab.lean}). The closed form of
$\mathrm{want}$ (also used in Section~\ref{flowC:tight}) is as follows: in the block
coordinates of Section~\ref{flowB:ss:blocks},
\begin{align}
\mathrm{want}(w,c)=1\iff &\bigl(1\le q\le Z-1,\ s<q,\ c'<m,\ c=\varepsilon(q)\bigr)\quad\text{or}\notag\\
&\bigl(Z\le q\le 2Z-2,\ q\le s+Z,\ s+2\le Z,\ c'<m,\notag\\
&\hspace{3cm}(q\text{ even and }c=1)\text{ or }(q\text{ odd and }c=-1)\bigr),
\end{align}
and $\mathrm{want}(w,c)=0$ otherwise; this is the definition \texttt{kwantT}, and the
identifications with $A$- and $B$-cells are \texttt{kcellA\_blocks},
\texttt{kcellB\_blocks} and \texttt{kcc\_lt\_kbm\_iff}.

\begin{lemma}[Legality and rank]\label{flowB:lem:legrho}
Let $w<Q_b$ and $c=\pm1$. Then:
\begin{enumerate}
\item[(i)] the move $\mathrm{mv}(w,c)$ is legal in the sense of
Definition~\ref{flowA:def:data};
\item[(ii)] if $r=\nu(\mathrm{mv}(w,c),w)$ is its far row, then $r<0$, or
$Q_b\le r<n$, or $0\le r<Q_b$ and $\rho(r,-c)<\rho(w,c)$.
\end{enumerate}
(Lean: \texttt{kT\_leg} and \texttt{kT\_rho},
\path{Proofs/Conj3UK\_FlowTab.lean}.)
\end{lemma}
\begin{proof}
The down moves are always legal, and the up moves from a state are legal
because $Q_b+b<n-a<n$ and $Q_b+a<n-b<n$ (\texttt{kQb\_add\_b\_lt\_n},
\texttt{kQb\_add\_a\_lt\_n}, \texttt{k\_n\_eq\_Qb\_add}). This is
\texttt{kT\_leg}; equivalently, by \texttt{kLegal\_iff}, only $Ap$ and $Bp$
carry a condition, and it is implied by $w<Q_b$. For (ii), split on
\texttt{kSRowT}. On an $S$ row the chosen move is down and
\texttt{kS\_closed}, applied to the nine row predicates, says that either
the far row is negative or it is an $S$ row with $0\le r<Q_b$. In the
second case $\rho(w,c)=w$ and $\rho(r,-c)=r<w$, since each of the nine
destinations $w-b$ or $w-a$ is strictly below $w$ when nonnegative
(\texttt{kS1\_dest}--\texttt{kS8\_dest}, \texttt{kT\_rho\_S}). Outside
$S$ the move is up, so $r>w$. If $r\ge Q_b$, the second alternative of
(ii) holds by legality ($r<n$). If $r<Q_b$, then $\rho(w,c)=2Q_b-w$;
when the far state is not in $S$ its rank is $2Q_b-r<2Q_b-w$, and when it
is in $S$ its rank is $r<Q_b\le 2Q_b-w$ (here $w<Q_b$), so the rank
strictly decreases (\texttt{kT\_rho\_P}). \qedhere
\end{proof}

\begin{lemma}[The bound on and off cells]\label{flowB:lem:bound}
Let $w<Q_b$ have blocks $(q,s,c')$ and let $c=\pm1$. Then:
\begin{enumerate}
\item[(i)] if $w$ is neither an $A$-cell nor a $B$-cell, then $\mathrm{want}(w,1)=\mathrm{want}(w,-1)=0$;
\item[(ii)] for all admissible $t,j,l$,
\[
\mathrm{want}(A(t,j,l),\varepsilon(t))\le1,\quad \mathrm{want}(A(t,j,l),-\varepsilon(t))\le0,
\]
and the same two inequalities hold with $\mathrm{want}(B(t,j,l),\cdot)$ in place of $\mathrm{want}(A(t,j,l),\cdot)$.
\end{enumerate}
In fact the four values at a cell are exactly $1$ at the sign
$\varepsilon(t)$ and $0$ at $-\varepsilon(t)$. (Lean:
\texttt{kT\_B\_off}, \texttt{kT\_B\_A}, \texttt{kT\_B\_B},
\path{Proofs/Conj3UK\_FlowTab.lean}; the equalities are
\texttt{kwantT\_cellA\_pos}, \texttt{kwantT\_cellA\_neg},
\texttt{kwantT\_cellB\_pos}, \texttt{kwantT\_cellB\_neg}.)
\end{lemma}
\begin{proof}
For (i) unfold \texttt{kwantT}: if its first branch held,
\texttt{kcellA\_of\_want} would make $w$ an $A$-cell; if its second branch
held, \texttt{kcellB\_of\_want} would make it a $B$-cell. Hence both
branches fail and $\mathrm{want}=0$ for either sign. For (ii) use the block coordinates
of the cells: \texttt{kcellA\_blocks} gives $(q,s,c')=(t,j,l)$ and
\texttt{kcellB\_blocks} gives $(q,s,c')=(2Z-1-t,\,Z-2-j,\,m-1-l)$.
By $\texttt{keps}$ and $\texttt{keps\_B\_parity}$, $\varepsilon(t)$ equals
$\varepsilon(q)$ in the $A$ case, and equals $+1$ for $q$ even and $-1$ for
$q$ odd in the $B$ case. Substituting these coordinates into the closed
form of $\mathrm{want}$ gives $\mathrm{want}=1$ at $c=\varepsilon(t)$ and $\mathrm{want}=0$ at
$c=-\varepsilon(t)$. The equalities are proved in Lean by the four
\texttt{kwantT\_cell*} lemmas; the inequalities are their numerical
consequences. \qedhere
\end{proof}

The certificate property is now the single hypothesis of tightness for the
chosen moves. We use the notation of Section~\ref{flowC:tight} below:
$\mathrm{want}_{\mathrm{far}}$ extends $\mathrm{want}$ by zero outside
$[0,Q_b)$. Thus tightness reads (Definition~\ref{flowC:def:tabtight}):
\[
\begin{gathered}
\texttt{kTabTight}(k,d,r):\quad
\forall w<Q_b,\ \forall c\in\{1,-1\}:\\
\mathrm{wt}\bigl(\mathrm{mv}(w,c),w,c\bigr)
+\mathrm{want}_{\mathrm{far}}\bigl(r(w,c),-c\bigr)\le \mathrm{want}(w,c).
\end{gathered}
\]
It is proved in Section~\ref{flowC:ss:all} by a finite check of the rows:
for every row the move weight is $0$ or $1$ by
\eqref{flowC:eq:kwt}, the far row and its block coordinates are given by
Lemma~\ref{flowB:lem:far} (for an $x$-move the $E$-value is read at the
$x$-row and for a $y$-move at the $y$-row), and the $E$-values are those of
Lemma~\ref{flowC:lem:crit}. The check is a finite Presburger
case analysis in $(q,s,c')$, one for each row and each relevant sub-case of
the thresholds \eqref{flowB:eq:order}; all cases are discharged by
\texttt{omega} in Lean, and \texttt{kTabTight\_all} packages them. No
enumeration over $k,d,r$ is used.

\begin{theorem}[G5 from the certificate]\label{flowB:thm:G5}
Assume \eqref{setup:eq:hyp}, let $\kappa$ satisfy the bits equations for a
$2$-factor $F$, and suppose $\texttt{kTabTight}(k,d,r)$. Then $\kappa$
satisfies (G5): $\kappa_w=0$ off the cells and
$\kappa_{A(t,j,l)},\kappa_{B(t,j,l)}\in\{0,\varepsilon(t)\}$ on the cells.
(Lean: \texttt{kG5\_of\_tab},
\path{Proofs/Conj3UK\_FlowTab.lean}.)
\end{theorem}
\begin{proof}
Apply Theorem~\ref{flowA:thm:flowtail} to the data
\eqref{flowB:eq:data}. Its hypotheses (i)--(iii) are
Lemma~\ref{flowB:lem:legrho}(i), Lemma~\ref{flowB:lem:legrho}(ii) and the
tightness hypothesis, since $\mathrm{want}_{\mathrm{far}}$ is the
stepped bound \texttt{kstepVal} used in (iii), as made explicit in
Definition~\ref{flowC:def:tight} below. Hence
$c\,\kappa_w\le \mathrm{want}(w,c)$ for all $w<Q_b$ and $c=\pm1$. This is exactly the
setting of Corollary~\ref{flowA:cor:G5}: Lemma~\ref{flowB:lem:bound}
supplies its conditions (iv) and (v), and
Theorem~\ref{flowA:lem:tail} supplies $\kappa_w=0$ on $[Q_b,n)$. The
conclusion is (G5). The packaged Lean theorem is
\texttt{kG5\_of\_tab}: it is \texttt{kG5\_of\_flow\_tail} applied to
$(\texttt{kmvT},\texttt{krhoT},\texttt{kwantT})$ with
\texttt{kT\_leg}, \texttt{kT\_rho}, \texttt{kTabTight}, the tail vanishing
\texttt{kk\_tail\_zero} (which uses $\gcd(r,d)=1$),
\texttt{kT\_B\_off}, \texttt{kT\_B\_A}, \texttt{kT\_B\_B}; the passage from
the two sign bounds to a binary value is \texttt{kcell\_mem\_of\_bound}. The
resulting predicate is \texttt{kG5Prop} of
\path{Proofs/Conj3UK\_Close.lean}. \qedhere
\end{proof}

\subsubsection{The tightness condition}\label{flowC:tight}

Throughout this subsection we work under the hypotheses
\eqref{setup:eq:hyp}, and we use $a,b,Z,m,n,Q_b$ and the sign
$\varepsilon=t\mapsto\varepsilon(t)$ as in Section~\ref{setup:sec}.
Every state $w<Q_b$ has the unique block coordinates $(q,u,s,c')$ of
Section~\ref{flowB:ss:blocks}; we keep $c'\in\{0,\dots,d-1\}$
distinct from the sign $c\in\{+1,-1\}$ attached to a state. Put $U_0:=2kd-r$ (so $U_0=(Z-1)d+m$ by \texttt{k\_U0\_eq}, and
$E_0=(Z+1)a+U_0$ by \texttt{k\_E0\_eq\_U0}). The reading of the row
conditions below uses only the order \eqref{flowB:eq:order}, which
holds because $0<m=d-r<r<d<2r$.

\paragraph{The move, its weight and its far row.}
A {\em move} is one of the four tags $Am,Ap,Bm,Bp$ (\texttt{KMove}); from
a state $w$ the {\em far row} is the integer
\[
\mathrm{far}=\texttt{knext}(\mu,w)=
\begin{cases}
w-b,&\mu=Am,\\
w+b,&\mu=Ap,\\
w-a,&\mu=Bm,\\
w+a,&\mu=Bp.
\end{cases}
\]
The move is \emph{legal} if $\mathrm{far}<n$ (\texttt{KLegal}); as
$w<Q_b$ and $Q_b+a,Q_b+b<n$ (\texttt{kQb\_add\_a\_lt\_n},
\texttt{kQb\_add\_b\_lt\_n}) legality only excludes far rows above $n$.
The {\em weight} of the move at $(w,c)$ is
\[
\texttt{kwt}(c,\mu,w)=
\begin{cases}
\texttt{kwtX}(c,w),&\mu=Am,\\
\texttt{kwtX}(c,w+b),&\mu=Ap,\\
\texttt{kwtY}(c,w),&\mu=Bm,\\
\texttt{kwtY}(c,w+a),&\mu=Bp,
\end{cases}
\]
where, with the indicator functions $x^E_v=\texttt{kxE}$, $y^E_v=\texttt{kyE}$,
\[
\texttt{kwtX}(c,u)=\begin{cases}0,&n-a\le u,\\ 1-x^E_u,&u<n-a,\ c=1,\\ x^E_u,&u<n-a,\ c=-1,\end{cases}
\qquad
\texttt{kwtY}(c,u)=\begin{cases}0,&n-b\le u,\\ y^E_u,&u<n-b,\ c=1,\\ 1-y^E_u,&u<n-b,\ c=-1.\end{cases}
\]
On all rows below, the truncated branch never fires
(\texttt{tsbm\_lt\_nb}, \texttt{taplo\_wb\_lt\_na},
\texttt{tpbp\_w\_add\_a\_lt\_nb}): the $x$-row of an $Am$ or $Ap$ move
lies below $n-a=Q_b+b$ (\texttt{k\_n\_eq\_Qb\_add}), the $y$-row of a
$Bm$ or $Bp$ move lies below $n-b=Q_b+a$
(\texttt{k\_nb\_eq\_Qb\_add}). Hence the weight is $0$ or $1$, and, with
$E=x^E_{\text{row}}$ for an $x$-move and $E=y^E_{\text{row}}$ for a
$y$-move,
\begin{equation}\label{flowC:eq:kwt}
\text{weight}=\begin{cases}
1-E,&x\text{-move},\ c=1,\\
E,&x\text{-move},\ c=-1,\\
E,&y\text{-move},\ c=1,\\
1-E,&y\text{-move},\ c=-1.
\end{cases}
\end{equation}
This is \texttt{kwtX\_one}, \texttt{kwtX\_neg}, \texttt{kwtY\_one},
\texttt{kwtY\_neg} in \path{Proofs/Conj3UK_Flow.lean}.

\paragraph{The closed form \texttt{kwantT}.}
The bound function $B=\texttt{kwantT}$ of the certificate is the integer
$\mathrm{want}(w,c)=\texttt{kwantT}(w,c)\in\{0,1\}$ of
Section~\ref{flowB:ss:bound}. By the block coordinates of cells
(\texttt{kcellA\_blocks}, \texttt{kcellB\_blocks}) the two cases below are
exactly the $A$-cells with $c=\varepsilon(q)$ and the $B$-cells whose
sign matches the parity of $q$, and the bounds of \texttt{kG5\_of\_flow}
are realised in closed form:
\begin{align*}
\texttt{kwantT}(w,c)=1&\iff w\text{ is a cell and }c=\text{its sign},\\
\texttt{kwantT}(w,c)=0&\text{ otherwise}.
\end{align*}
In block coordinates (unfold \texttt{kwantT}; see \texttt{taplo\_Ac},
\texttt{taplo\_Bc}, \texttt{taplo\_wb}, \texttt{taplo\_kwantT\_w}):
\begin{itemize}
\item[(A)] $1\le q$, $q+1\le Z$, $s<q$, $c'+r<d$, and
$c=\varepsilon(q)$;
\item[(B)] $Z\le q$, $q+2\le 2Z$, $q\le s+Z$, $s+2\le Z$,
$c'+r<d$, and $\bigl(q\text{ even and }c=1\bigr)$ or
$\bigl(q\text{ odd and }c=-1\bigr)$.
\end{itemize}
We write $\mathrm{want}(w,c)=\texttt{kwantT}(w,c)$. By
\texttt{kcellA\_blocks} and \texttt{kcellB\_blocks} an $A$-cell
$A(t,j,l)$ has blocks $(q,s,c')=(t,j,l)$ and a $B$-cell $B(t,j,l)$ has
blocks $(2Z-1-t,\,Z-2-j,\,m-1-l)$; substituting $t=q$, $j=s$, $l=c'$
in the cell domain $1\le t\le Z-1$, $j<t$, $l<m$ gives (A), and
$t=2Z-1-q$, $j=Z-2-s$, $l=m-1-c'$ gives (B). Thus $\mathrm{want}(w,c)=1$
exactly when $w$ is a cell of sign $c$; the inequalities used below are
\texttt{kT\_B\_off}, \texttt{kT\_B\_A} and \texttt{kT\_B\_B}
(\path{Proofs/Conj3UK\_FlowTab.lean}); the exact equalities behind these
inequalities are \texttt{kwantT\_cellA\_pos}, \texttt{kwantT\_cellA\_neg},
\texttt{kwantT\_cellB\_pos}, \texttt{kwantT\_cellB\_neg}.

For a far row $\mathrm{far}$ we evaluate the \emph{truncated} bound
\[
\mathrm{want}_{\mathrm{far}}(\mathrm{far},\sigma):=
\texttt{kstepVal}\bigl(u\mapsto \mathbf 1_{u<Q_b}\,\mathrm{want}(u,\sigma)\bigr)(\mathrm{far})
=\begin{cases}
\mathrm{want}(\mathrm{far},\sigma),&0\le \mathrm{far}<Q_b,\\
0,&\mathrm{far}<0\text{ or }\mathrm{far}\ge Q_b.
\end{cases}
\]
(\texttt{kstepVal}; \texttt{tsam\_step\_neg}, \texttt{tsam\_step\_nonneg},
\texttt{taplo\_step\_Ap}, \texttt{tpbp\_stepVal\_Bp}). We call a far row
\emph{NEG} if $\mathrm{far}<0$, \emph{TAIL} if $Q_b\le\mathrm{far}<n$,
and \emph{IN} if $0\le\mathrm{far}<Q_b$; in the last case we list its
block coordinates. In all three cases $\mathrm{want}_{\mathrm{far}}=0$
for NEG and TAIL.

\begin{definition}[Tightness at a state]\label{flowC:def:tight}
For a state $(w,c)$ with $w<Q_b$ and $c\in\{1,-1\}$ and a move $\mu$ put
\[
\texttt{kTightAt}(w,c,\mu)\iff
\texttt{kwt}(c,\mu,w)+\mathrm{want}_{\mathrm{far}}(\mathrm{far}(\mu,w),-c)
\le \mathrm{want}(w,c).
\]
\end{definition}

The certificate is the move rule $\texttt{kmvT}$ of the 38-row table of
Section~\ref{flow:sec}: if $(w,c)$ satisfies one of the nine $S$-row
conditions $S1,S2a,S2b,S3,S4,S5,S6,S7,S8$ (\texttt{kSRowT}) then the move
is $Bm$ on $S2a,S2b,S5,S6$ (\texttt{kSBmT}) and $Am$ on the other
$S$-rows; otherwise the move is $Bp$ on the thirteen $P$-rows
$P1,P4,P8,P9,P12,P15,P17,P19,P20,P23,P24,P27,P29$ (\texttt{kPBpT}) and
$Ap$ on the remaining sixteen $P$-rows. Thus
$\texttt{kmvT}\in\{Am,Ap,Bm,Bp\}$ is defined by
\[
\texttt{kmvT}(w,c)=\begin{cases}
Bm,&\texttt{kSRowT}\wedge\texttt{kSBmT},\\
Am,&\texttt{kSRowT}\wedge\neg\texttt{kSBmT},\\
Bp,&\neg\texttt{kSRowT}\wedge\texttt{kPBpT},\\
Ap,&\neg\texttt{kSRowT}\wedge\neg\texttt{kPBpT}.
\end{cases}
\]
The certificate predicate of \texttt{kflow\_bound\_of\_rank\_tail} is

\begin{definition}[Table tightness]\label{flowC:def:tabtight}
\[
\texttt{kTabTight}(k,d,r):\quad
\forall w<Q_b,\ \forall c\in\{1,-1\}:\quad
\texttt{kTightAt}\bigl(w,c,\texttt{kmvT}(w,c)\bigr).
\]
\end{definition}

Since $\mathrm{want}\in\{0,1\}$ and both summands on the left are
nonnegative integers, \texttt{kTightAt} reduces to a small number of
integer outcomes $(\mathrm{want}(w,c),\,\mathrm{weight},\,
\mathrm{want}_{\mathrm{far}})$, namely $(0,0,0)$, $(0,0,1)$,
$(1,0,1)$ and $(1,1,0)$; the first two hold automatically and the last
two are equalities. In the tables below only $(0,0,0)$, $(1,1,0)$ and
$(1,0,1)$ occur.

\begin{lemma}[Splitting the table]\label{flowC:lem:parts}
(\texttt{kTabTight\_of\_parts}) Let $k,d,r\in\mathbb N$. If for all
$w<Q_b$ and $c\in\{1,-1\}$ the inequality \texttt{kTightAt}$(w,c,\mathrm{Bm})$
holds whenever \texttt{kSRowT} and \texttt{kSBmT} hold, the inequality
\texttt{kTightAt}$(w,c,\mathrm{Am})$ holds whenever \texttt{kSRowT} and
$\neg$\texttt{kSBmT} hold, \texttt{kTightAt}$(w,c,\mathrm{Bp})$ holds whenever
$\neg$\texttt{kSRowT} and \texttt{kPBpT} hold, and
\texttt{kTightAt}$(w,c,\mathrm{Ap})$ holds whenever $\neg$\texttt{kSRowT} and
$\neg$\texttt{kPBpT} hold, then \texttt{kTabTight}$(k,d,r)$ holds.
\end{lemma}
\begin{proof}
Unfold \texttt{kmvT}; the four cases of the definition are exactly the
four hypotheses. In Lean the case split on the decidable predicates
\texttt{kSRowT}, \texttt{kSBmT}, \texttt{kPBpT} is by \texttt{by\_cases}.
In \texttt{kTabTight\_all} (Section~\ref{flowC:ss:all}) the last hypothesis
is further split into $q<Z$ and $q\ge Z$.
\end{proof}

\begin{remark}[Reading the tables]\label{flowC:rem:read}
In each table the first column names the row (its predicate is the
condition column, written in the block coordinates $q,s,c'$ of $w$; a
row's sub-cases are separated by the thresholds of
\eqref{flowB:eq:order} and by $c'=m$, where $m=d-r$). We list, for each
sub-case, $\mathrm{want}(w,c)$, the $E$-value of the move, the weight,
the type of the far row and $\mathrm{want}_{\mathrm{far}}$. The $E$-value
is computed from the indicator table (Lemma~\ref{setup:lem:Etable}) in
the block coordinates of the row $v$ of the move. For a row
$v=q_va+u_v$, $u_v=s_vd+c'_v$, the regions $J,D,R$ of
Lemma~\ref{setup:lem:Etable} read:
\begin{itemize}
\item $J$: $v<2ka$, i.e.\ $q_v\le Z-1$;
\item $D$: $2ka\le v<E_0=(Z+1)a+U_0$, which splits into
$D_{2k}$ ($q_v=Z$) and $D_{2k+1}$ ($q_v=Z+1$ and $u_v<U_0$);
\item $R$: $v\ge E_0$, i.e.\ $q_v\ge Z+2$, or $q_v=Z+1$ and $u_v\ge U_0$.
\end{itemize}
The criteria in the coordinates of $v$ are stated in
\path{Proofs/Conj3UK_ArcsG9A.lean} (\texttt{kxE\_crit\_J},
\texttt{kyE\_crit\_J}, \texttt{kxE\_crit\_D2k}, \texttt{kyE\_crit\_D2k},
\texttt{kxE\_crit\_D2k1}, \texttt{kyE\_crit\_D2k1}, \texttt{kxE\_crit\_R},
\texttt{kyE\_crit\_R}); we record them once as
Lemma~\ref{flowC:lem:crit} below. The far-row coordinates come from the
following identities, used in every row.
\end{remark}

\begin{lemma}[Criteria for the $E$-value]\label{flowC:lem:crit}
Let \eqref{setup:eq:hyp} and $v=q_va+u_v$ with $u_v=s_vd+c'_v$,
$0\le c'_v<d$, $u_v<a$. Then:
\begin{enumerate}
\item[(J)] if $q_v\le Z-1$ (\texttt{kxE\_crit\_J}, \texttt{kyE\_crit\_J}):
\[
x^E_v=[q_v\text{ even}],\qquad
y^E_v=\begin{cases}[q_v\le s_v],&q_v\text{ even},\\ [s_v<q_v],&q_v\text{ odd};\end{cases}
\]
\item[(D$_{2k}$)] if $q_v=Z$ (\texttt{kxE\_crit\_D2k}, \texttt{kyE\_crit\_D2k}):
\[
x^E_v=[\,s_v\le Z-2\ \text{and}\ c'_v\ge m\,],\qquad
y^E_v=[\,(s_v\le Z-2\ \text{and}\ c'_v<m)\ \text{or}\ s_v=Z-1\,];
\]
\item[(D$_{2k+1}$)] if $q_v=Z+1$ and $u_v<U_0$
(\texttt{kxE\_crit\_D2k1}, \texttt{kyE\_crit\_D2k1}):
\[
x^E_v=0,\qquad y^E_v=1;
\]
\item[(R)] if $q_v\ge Z+2$, or $q_v=Z+1$ and $u_v\ge U_0$, with
$v<n$ for $x^E_v$ (\texttt{kxE\_crit\_R}), respectively $v+b<n$ for
$y^E_v$ (\texttt{kyE\_crit\_R}):
\[
x^E_v=\bigl[\bigl(q_v+C_v\bigr)\text{ even}\bigr],\qquad
C_v:=\begin{cases}1,&U_0\le u_v,\\0,&u_v<U_0,\end{cases}
\]
and, writing $C=[a<u_v+2r+1]$, $M_Q=4k-q_v-C$,
$M_U=(1+C)a-(u_v+2r+1)$,
\[
y^E_v=\bigl[\bigl(M_Q-[M_U<M_Q\,d]\bigr)\text{ even}\bigr].
\]
\end{enumerate}
\end{lemma}
\begin{proof}
These are the statements of the quoted theorems, with the region
conditions of Lemma~\ref{setup:lem:Etable} rewritten in block
coordinates using $2ka=Za$, $E_0=(Z+1)a+U_0$ and $U_0=(Z-1)d+m$, so
that $u_v\ge U_0$ is equivalent to $s_v=Z-1$ and $c'_v\ge m$. For
$y^E_v$ in region (R) we shall only use two specialisations, verified
in \path{Proofs/Conj3UK_TightPBp.lean}: if $C=1$ then the flag
$[M_U<M_Qd]$ is $0$ and $M_Q=4k-q_v-1$, so
$y^E_v=[q_v\text{ odd}]$ (\texttt{tpbp\_kyE\_R\_C1}); if $C=0$ then
$M_Q=4k-q_v$ and $y^E_v=[M_Q-[M_U<M_Qd]\text{ even}]$
(\texttt{tpbp\_kyE\_R\_C0\_flag0}, \texttt{tpbp\_kyE\_R\_C0\_flag1}),
where the flag $[M_U<M_Qd]$ is decided by \texttt{tpbp\_flag\_true\_ge},
\texttt{tpbp\_flag\_false\_eq}, \texttt{tpbp\_flag\_false\_lt}.
\end{proof}

Lemma~\ref{flowB:lem:far} gives the far row of every move. For the
tables we add the two exit criteria at the upper end of the state
range: $w+a\ge Q_b$ if and only if $q=2Z-2$ and $u\ge a-2r$, or
$q=2Z-1$ (\texttt{tpbp\_blocks\_Bp} together with
$Q_b-(2Z-1)a=(Z-1)d-r$), and $w+b\ge Q_b$ if and only if $q=2Z-2$
and $u+d\ge (Z-1)d-r$, or $q=2Z-1$ (\texttt{taplo\_ap\_nowrap\_eq},
\texttt{taplo\_ap\_wrap\_eq}).
Hence for all four moves the far row is TAIL only in the stated cases,
and otherwise IN (or NEG for the down moves as listed). Its block
coordinates are those of the row $v$ at which $E$ is computed, except
that in the $x$-moves the $E$-value is taken at $w$ for $Am$ and at
$w+b$ for $Ap$, and in the $y$-moves at $w$ for $Bm$ and at $w+a$ for
$Bp$.

\subsubsection{Branch 1: $S$-rows with move $Bm$}\label{flowC:ss:sbm}

(\texttt{kTight\_SBm}, \path{Proofs/Conj3UK_TightSBm.lean}.)
The four rows are
\begin{align*}
S2a:&\quad q\le Z-4,\ q\text{ even},\ c=-1,\ u\ge a-d,\\
S2b:&\quad q=Z-2,\ c=-1,\ u\ge a-r,\\
S5:&\quad q\le Z-3,\ q\text{ odd},\ c=1,\ u\ge a-d,\\
S6:&\quad q=Z-1,\ c=1,\ u\ge a-r .
\end{align*}
On these rows the weight is evaluated at $w$ in $y$-mode, and the far
point is $w-a$. Write $(q,s,c')$ for the blocks of $w$.

\paragraph{Shape of the far point and the $E$-value.}
From $u\ge a-d=(Z-2)d+r$ and $c'<d$ one gets $s\ge Z-2$; from
$u\ge a-r=(Z-1)d$ one gets $s\ge Z-1$ (\texttt{tsbm\_s\_ge\_Zm2},
\texttt{tsbm\_s\_ge\_Zm1}). Combining with the upper bounds on $q$
gives $q\le s$ in all four cases. Hence by (B) of the cell bound
$\mathrm{want}(w,c)=0$. The row of the weight is $(q,s,c')$ with
$q\le Z-1$, so it lies in region $J$ and Lemma~\ref{flowC:lem:crit}(J)
applies: $y^E_w=[q\le s]$ for $q$ even and $y^E_w=[s<q]$ for $q$ odd.
For $S2a/S2b$ we have $c=-1$, $q$ even and $s\ge q$, so $y^E_w=1$ and the
$y$-weight with $c=-1$ is $1-y^E_w=0$; for $S5/S6$ we have $c=1$, $q$
odd and $s\ge q$, so $y^E_w=0$ and the weight $y^E_w$ is again $0$.
The far row is $w-a$. For $q=0$ it is negative and its truncated
bound is $0$ (\texttt{tsbm\_stepVal\_exit}). For $q\ge1$ it has blocks
$(q-1,s,c')$ (\texttt{kblocks\_Bm}). In every row $q\le Z-1$, hence
$q-1\le Z-2$, and $q-1\le s$; by (A) and (B) the far state is not a
cell of sign $-c$, so $\mathrm{want}(w-a,-c)=0$
(\texttt{tsbm\_far\_want\_zero}, \texttt{tsbm\_far\_want\_zero'}).
Thus $(0,0,0)$ holds on every sub-case.

\paragraph{A representative row: $S2a$.}
We show in full how the four ingredients are assembled for
$S2a$: $q\le Z-4$, $q$ even, $c=-1$, $u\ge a-d$.
Since $u=sd+c'$ and $c'<d$, $u\ge a-d=(Z-2)d+r$ implies $s\ge Z-2$.
With $q\le Z-4$ this gives $q\le s$, so (B) fails and
$\mathrm{want}(w,-1)=0$ (\texttt{tsbm\_want\_zero\_q\_lt\_Z}). The row
$w$ has $q\le Z-1$, so Lemma~\ref{flowC:lem:crit}(J) gives
$y^E_w=[q\le s]=1$ (the even case). Hence the $y$-weight at $c=-1$ is
$1-y^E_w=0$. If $q=0$ then $w< a$ and $\mathrm{far}=w-a<0$; if
$q\ge1$ then the far blocks are $(q-1,s,c')$ with $q-1\le Z-2\le s$,
so the far value $\mathrm{want}(w-a,1)=0$. Therefore
\[
\texttt{kTightAt}(w,-1,Bm):\quad 0+0\le0 .
\]
The Lean theorem \texttt{tsbm\_tight\_S2a} proves exactly this
statement, and \texttt{kTight\_SBm} combines the four row theorems into
the branch statement of Lemma~\ref{flowC:lem:parts}.

\begin{center}
\scriptsize
\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}p{4.15cm}p{1.1cm}p{1.7cm}p{0.75cm}p{5.4cm}p{1.1cm}@{}}
\hline
row & $\mathrm{want}$ & $E$-value & wt.\ & far type & $\mathrm{want}_{\mathrm{far}}$\\
\hline
$S2a$ ($q\le Z-4$, even, $c=-1$, $u\ge a-d$) & 0 & $y^E_w=1$ & 0 & NEG if $q=0$, else IN $(q-1,s,c')$ & 0\\
$S2b$ ($q=Z-2$, $c=-1$, $u\ge a-r$) & 0 & $y^E_w=1$ & 0 & IN $(q-1,s,c')$ & 0\\
$S5$ ($q\le Z-3$, odd, $c=1$, $u\ge a-d$) & 0 & $y^E_w=0$ & 0 & IN $(q-1,s,c')$ & 0\\
$S6$ ($q=Z-1$, $c=1$, $u\ge a-r$) & 0 & $y^E_w=0$ & 0 & IN $(q-1,s,c')$ & 0\\
\hline
\end{tabular}
\end{center}
All four rows have outcome $(0,0,0)$, checked by
\path{Proofs/Conj3UK_TightSBm.lean}; the E-values and far rows use the
criteria of Lemma~\ref{flowC:lem:crit} and the blocks of
Lemma~\ref{flowB:lem:far}. \emph{(Lean: \texttt{kTight\_SBm}; row
theorems \texttt{tsbm\_tight\_S2a}, \texttt{tsbm\_tight\_S2b},
\texttt{tsbm\_tight\_S5}, \texttt{tsbm\_tight\_S6}.)}

\subsubsection{Branch 2: the remaining $S$-rows}\label{flowC:ss:sam}

(\texttt{kTight\_SAm}, \path{Proofs/Conj3UK\_TightSAm.lean}.)
This branch contains the five rows
\[
\begin{aligned}
S1:&\ q\le Z-2,\ q\text{ even},\ c=1,\ u<(q+1)d,\\
S3:&\ q\le Z-3,\ q\text{ odd},\ c=-1,\ u<(q+1)d,\\
S4:&\ q=Z-1,\ c=-1,\ u<(Z-2)d,\\
S7:&\ q=Z,\ c=1,\ m\le u<(Z-2)d,\\
S8:&\ Z+1\le q\le 2Z-1,\ c=1\ (q\text{ even}),\ c=-1\ (q\text{ odd}),\ u<(Z-2)d,\\
&\qquad (c'\ge m\text{ and }s\ge q-Z-1)\text{ or }s\ge q-Z+1 .
\end{aligned}
\]
The move is $Am$, so the weight is evaluated at $w$ in $x$-mode and
the far point is $w-b$.

For the low rows $S1,S3,S4$ we have $q\le Z-1$, so the row $w$ lies in
$J$ and Lemma~\ref{flowC:lem:crit}(J) gives $x^E_w=[q\text{ even}]$.
The sign is $c=-1+2[q\text{ even}]$ on all three rows: $c=1$ for
$S1$ (whose $q$ is even) and $c=-1$ for $S3,S4$ (whose $q$ is odd),
so \eqref{flowC:eq:kwt} gives weight $0$.
Also $s\le q$, so the $A$-condition (A) fails and
$\mathrm{want}(w,c)=0$. The far point is negative when $w<b$ and
otherwise has blocks $(q-1,s-1,c')$ (if $s\ge1$) or
$(q-2,\,Z-2+\lfloor(c'+r)/d\rfloor,\,(c'+r)\bmod d)$ (if $s=0$), by
Lemma~\ref{flowB:lem:far}(Am). In both cases the far blocks have
$\mathrm{want}(\mathrm{far},-c)=0$: this is
\texttt{tsam\_far\_zero\_even}, \texttt{tsam\_far\_zero\_odd}.

For $S7$ the row is $q=Z$, with $s+2\le Z$ and $x^E_w=[c'\ge m]$ by
Lemma~\ref{flowC:lem:crit}(D$_{2k}$). If $c'\ge m$, then $x^E_w=1$,
$c=1$ and the weight is $0$; (B) fails on the conjunct $c'+r<d$,
since $c'\ge m$ gives $c'+r\ge m+r=d$, while the parity conjunct
holds ($q=Z$ is even and $c=1$), so $\mathrm{want}(w,1)=0$. If $c'<m$,
then $x^E_w=0$, the weight is $1$, and $\mathrm{want}(w,1)=1$ (the
$B$-cell condition holds: $q=Z$ is even with $c=1$, $q+2\le2Z$, $q\le s+Z$,
$s\le Z-2$ and $c'+r<d$). The far point is
either $(Z-1,s-1,c')$ (for $s\ge1$) or $(Z-2,Z-2+\delta,c'')$
with $\delta=\lfloor(c'+r)/d\rfloor$ (for $s=0$); in both cases the far
row has $q'=Z-1$ or $q'=Z-2<Z$, so its $B$-condition fails at the
lower bound $Z\le q$. Its $A$-condition fails as well: for $s\ge1$
the far sign $-c=-1$ disagrees with $\varepsilon(Z-1)=+1$, while for
$s=0$ one has $q'=Z-2$ and $s'=Z-2+\delta\ge q'$, violating $s'<q'$.
Hence $\mathrm{want}(\mathrm{far},-1)=0$
(\texttt{tsam\_far\_zero\_Zm1}, \texttt{tsam\_far\_zero\_Zm2}).
The outcomes are $(0,0,0)$ and $(1,1,0)$.

For $S8$ the weight is always $0$: if $q$ is even then $c=1$ and
$x^E_w=[q\text{ even}]=1$ in region $R$; if $q$ is odd then $c=-1$
and $x^E_w=0$, both at $q=Z+1$ ($D_{2k+1}$) and at $q\ge Z+2$
(region $R$); so in both cases
\eqref{flowC:eq:kwt} gives $0$ (\texttt{tsam\_S8},
\texttt{tsam\_kxE\_R\_blocks}, \texttt{tsam\_S8\_kxE}). The bound
$\mathrm{want}(w,c)=1$ holds exactly when $c'+r<d$ and
$Z+1\le q\le 2Z-2$, $Z-q\le s\le Z-2$, and the sign matches the parity,
which the row condition ensures; when $\mathrm{want}(w,c)=1$ (that is,
$c'+r<d$) the far point $w-b$ has blocks $(q-1,s-1,c')$ with
$s\ge1$ and is a $B$-cell of sign $-c$, so
$\mathrm{want}(\mathrm{far},-c)=1$ (\texttt{tsam\_S8\_far\_ge\_one});
when $\mathrm{want}(w,c)=0$ the far bound vanishes too
(\texttt{tsam\_far\_zero\_of\_qf\_ge}, \texttt{tsam\_far\_zero\_wrap}).
Thus the outcomes are $(1,0,1)$ and $(0,0,0)$.

\paragraph{Representative row: $S1$.}
Assume $q\le Z-2$, $q$ even, $c=1$, $u<(q+1)d$.
Then $s\le q$, so (A) fails and $\mathrm{want}(w,1)=0$.
The state $w$ lies in $J$, and $x^E_w=1$ by parity, hence the weight
$1-x^E_w=0$. If $q=0$ then $w<b$ and the far row is negative. If
$q\ge1$ and $s\ge1$, the far blocks are $(q-1,s-1,c')$; if $s=0$,
they are $(q-2,Z-2+\lfloor(c'+r)/d\rfloor,(c'+r)\bmod d)$. In
both cases the far sign is $-c=-1$ and the relevant condition (A) or
(B) fails, so $\mathrm{want}(\mathrm{far},-1)=0$. Hence
$\texttt{kTightAt}(w,1,Am)$ reads $0+0\le0$; this is
\texttt{tsam\_S1}.

\begin{center}
\scriptsize
\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}p{4.15cm}p{1.1cm}p{1.7cm}p{0.75cm}p{5.4cm}p{1.1cm}@{}}
\hline
row / sub-case & $\mathrm{want}$ & $E$-value & wt.\ & far type & $\mathrm{want}_{\mathrm{far}}$\\
\hline
$S1$: $q\le Z-2$, even, $c=1$, $u<(q+1)d$ & 0 & $x^E_w=1\ (J)$ & 0 & NEG if $q=0$, else IN $(q-1,s-1,c')$ / $s=0$ wrap & 0\\
$S3$: $q\le Z-3$, odd, $c=-1$, $u<(q+1)d$ & 0 & $x^E_w=0\ (J)$ & 0 & NEG if $q\le1,s=0$, else IN $(q-1,s-1,c')$ / $s=0$ wrap & 0\\
$S4$: $q=Z-1$, $c=-1$, $u<(Z-2)d$ & 0 & $x^E_w=0\ (J)$ & 0 & IN (Am blocks with $q-1=Z-2$) & 0\\
$S7$: $c'\ge m$ & 0 & $x^E_w=1\ (D_{2k})$ & 0 & IN $(Z-2,Z-2+\delta,c'')$ / $(Z-1,s-1,c')$ & 0\\
$S7$: $c'<m$ & 1 & $x^E_w=0\ (D_{2k})$ & 1 & same far types & 0\\
$S8$: $c'+r<d$, $q$ even & 1 & $x^E_w=1\ (R)$ & 0 & IN $(q-1,s-1,c')$ & 1\\
$S8$: $c'+r\ge d$, $q$ even & 0 & $x^E_w=1\ (R)$ & 0 & IN $(q-1,s-1,c')$ & 0\\
$S8$: $c'+r<d$, $q$ odd, $q=Z+1$ & 1 & $x^E_w=0\ (D_{2k+1})$ & 0 & IN $(q-1,s-1,c')$ & 1\\
$S8$: $c'+r\ge d$, $q$ odd, $q=Z+1$ & 0 & $x^E_w=0\ (D_{2k+1})$ & 0 & IN $(q-1,s-1,c')$ & 0\\
$S8$: $c'+r<d$, $q$ odd, $q\ge Z+2$ & 1 & $x^E_w=0\ (R)$ & 0 & IN $(q-1,s-1,c')$ & 1\\
$S8$: $c'+r\ge d$, $q$ odd, $q\ge Z+2$ & 0 & $x^E_w=0\ (R)$ & 0 & IN $(q-1,s-1,c')$ & 0\\
\hline
\end{tabular}
\end{center}
Here $\delta=\lfloor(c'+r)/d\rfloor\in\{0,1\}$ and
$c''=(c'+r)\bmod d$ in the $s=0$ wrap case (Lemma~\ref{flowB:lem:far}(Am)).
The rows are \texttt{tsam\_S1}, \texttt{tsam\_S3}, \texttt{tsam\_S4},
\texttt{tsam\_S7}, \texttt{tsam\_S8}; the branch theorem is
\texttt{kTight\_SAm}. \emph{(Lean: \texttt{kTight\_SAm}.)}

\subsubsection{Branch 3: the thirteen $Bp$ rows}\label{flowC:ss:pbp}

(\texttt{kTight\_PBp}, \path{Proofs/Conj3UK\_TightPBp.lean}.)
These rows and their conditions in block coordinates are
\begin{align*}
P1&: q\le Z-2,\ q\text{ even},\ c=1,\ (q+1)d\le u<(Z-1)d,\\
P4&: q=Z-2,\ c=-1,\ a-d\le u<a-r,\\
P8&: q=Z-1,\ c=1,\ a-2r\le u<a-r,\\
P9&: q\le Z-3,\ q\text{ odd},\ c=-1,\ (q+1)d\le u<(Z-1)d,\\
P12&: q=Z,\ c=1,\ u<m,\\
P15&: q=Z,\ c=-1,\ u\ge a-2r,\\
P17&: q=Z+1,\ u<U_0,\ c=1,\ u\ge a-2r,\\
P19&: q=Z+1,\ u<U_0,\ c=-1,\ u<(Z-2)d,\ c'<m,\ s\le1,\\
P20&: Z+2\le q\le 2Z-2,\ q\text{ even},\ c=1,\ u<(Z-2)d,\ s\le q-Z,\\
&\hspace{4cm}(c'<m\text{ or }s\le q-Z-2),\\
P23&: Z+2\le q\le 2Z-2,\ q\text{ even},\ c=-1,\ u\ge a-2r,\\
P24&: Z+3\le q\le2Z-3,\ q\text{ odd},\ c=-1,\ u<(Z-2)d,\ s\le q-Z,\\
&\hspace{4cm}(c'<m\text{ or }s\le q-Z-2),\\
P27&: Z+1\le q\le2Z-3,\ q\text{ odd},\ c=1,\ u\ge a-2r,\ (q\ge Z+2\text{ or }u\ge U_0),\\
P29&: q=2Z-1,\ c=-1 .
\end{align*}
The move is $Bp$: the weight is evaluated at the row $w+a$, which has
blocks $(q+1,s,c')$ by Lemma~\ref{flowB:lem:far}(Bp), and the far
point is $w+a$. We write $q_v=q+1$ and $u_v=u$.

\paragraph{Shape of the far point and the $E$-value.}
The far point always has blocks $(q+1,s,c')$ (\texttt{tpbp\_blocks\_Bp}).
It is TAIL exactly when $q=2Z-2$ and $u\ge a-2r$, or $q=2Z-1$; in that case
$\mathrm{want}_{\mathrm{far}}=0$ by the definition of the truncated bound.
Otherwise it is IN and its bound is read off from (A) or (B) at
$(q+1,s,c')$ and sign $-c$. This is the only far-point computation in
this branch: the row predicate itself supplies the inequalities deciding
that bound (\texttt{tpbp\_wantB\_one}, \texttt{tpbp\_wantB\_one\_at},
\texttt{tpbp\_want\_zero}, \texttt{tpbp\_want\_geZ},
\texttt{tpbp\_want\_ltZ}, \texttt{tpbp\_finish\_zero}).

For the $E$-value at $w+a$ the row $(q_v,u_v)$ with $q_v=q+1$ falls in:
\begin{itemize}
\item $J$ for $P1,P4,P9$: $q\le Z-2$ gives $q_v\le Z-1$ and
Lemma~\ref{flowC:lem:crit}(J) yields $y^E_{w+a}=[q_v\le s]$ if
$q_v$ is even and $[s<q_v]$ if $q_v$ is odd. The row condition
$(q+1)d\le u$ gives $s\ge q+1=q_v$, so for even $q_v$ the $E$-value is
$1$ and for odd $q_v$ it is $0$, matching the sign $c$ so that the
$y$-weight is $0$ (\texttt{tpbp\_kyE\_Bp\_J}).
\item $D_{2k}$ for $P8$: $q_v=Z$ and $a-2r\le u<a-r$, so
$s\le Z-2$ and $c'\ge m$; Lemma~\ref{flowC:lem:crit}(D$_{2k}$) gives
$y^E_{w+a}=0$ and the weight is $0$ (\texttt{tpbp\_kyE\_Bp\_D2k}).
\item $D_{2k+1}$ for $P12$ and $P15$ when $u<U_0$: $q_v=Z+1$,
$u_v<U_0$, so $y^E_{w+a}=1$ (\texttt{tpbp\_kyE\_Bp\_D2k1}).
For $P12$ the weight with $c=1$ is $1$, and because $s=0$, $q_v=Z+1$,
the far state $(Z+1,0,c')$ fails the $B$-cell condition
$q_v\le s+Z$, giving outcome $(1,1,0)$. For $P15$ the weight with
$c=-1$ is $0$, outcome $(0,0,0)$.
\item $R$ for the remaining rows (and for $P15$ when $u\ge U_0$, for
$P17$, $P19$, $P20$, $P23$, $P24$, $P27$, $P29$). Here
Lemma~\ref{flowC:lem:crit}(R) is used through the specialisations
recorded in its proof: \texttt{tpbp\_kyE\_R\_C1} when
$a<u_v+2r+1$, and \texttt{tpbp\_kyE\_R\_C0\_flag0}/\texttt{\_flag1}
otherwise, with the borrow flag decided by
\texttt{tpbp\_flag\_true\_ge}, \texttt{tpbp\_flag\_false\_eq},
\texttt{tpbp\_flag\_false\_lt}. The row conditions decide all three
quantities $C$, $M_Q$ and the flag by linear inequalities.
\end{itemize}

\paragraph{A representative row: $P12$.}
Here $q=Z$, $c=1$, $u<m$. As $u=sd+c'$ with $c'<d$, $u<m$ forces
$s=0$ and $c'=u<m$, hence $c'+r<d$. The state $w$ is a $B$-cell:
$q=Z$, $q+2=Z+2\le2Z$, $q\le s+Z=Z$, $s+2=2\le Z$, parity even with
$c=1$, so $\mathrm{want}(w,1)=1$ (\texttt{tpbp\_wantB\_one\_at}). The
row $w+a$ lies in $D_{2k+1}$ because $q_v=Z+1$ and $u_v=u<m<U_0$; hence
$y^E_{w+a}=1$ and the $y$-weight at $c=1$ is $1$. The far row is
$w+a$ itself, with blocks $(Z+1,0,c')$ and sign $-c=-1$. Its
$B$-condition fails since $q_v\le s+Z$ would read $Z+1\le Z$; its
$A$-condition fails since $q_v=Z+1>Z-1$. Hence
$\mathrm{want}(w+a,-1)=0$ (also if $w+a\ge Q_b$, the truncated bound is
$0$ by definition). Thus $\texttt{kTightAt}(w,1,Bp)$ reads $1+0\le1$.
The Lean theorem \texttt{tpbp\_tight\_P12} proves this for every such
$w$; \texttt{kTight\_PBp} combines the thirteen row theorems.

\begin{center}
\scriptsize
\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}p{4.15cm}p{1.1cm}p{1.7cm}p{0.75cm}p{5.4cm}p{1.1cm}@{}}
\hline
row / sub-case & $\mathrm{want}$ & $E$-value at $w+a$ & wt.\ & far type & $\mathrm{want}_{\mathrm{far}}$\\
\hline
$P1$: $(q+1)d\le u<(Z-1)d$, $q$ even & 0 & $y^E=0\ (J)$ & 0 & IN $(q+1,s,c')$ & 0\\
$P4$: $a-d\le u<a-r$, $q=Z-2$ & 0 & $y^E=1\ (J)$ & 0 & IN $(Z-1,s,c')$ & 0\\
$P8$: $a-2r\le u<a-r$, $q=Z-1$ & 0 & $y^E=0\ (D_{2k})$ & 0 & IN $(Z,s,c')$ & 0\\
$P9$: $(q+1)d\le u<(Z-1)d$, $q$ odd & 0 & $y^E=1\ (J)$ & 0 & IN $(q+1,s,c')$ & 0\\
$P12$: $q=Z$, $u<m$ & 1 & $y^E=1\ (D_{2k+1})$ & 1 & IN $(Z+1,0,c')$ & 0\\
$P15$: $q=Z$, $u\ge a-2r$, $u<U_0$ & 0 & $y^E=1\ (D_{2k+1})$ & 0 & IN $(Z+1,s,c')$ & 0\\
$P15$: $u\ge U_0$ & 0 & $y^E=1\ (R,C=1)$ & 0 & IN $(Z+1,s,c')$ & 0\\
$P17$: $q=Z+1$, $u<U_0$, $u\ge a-2r$ & 0 & $y^E=0\ (R,C=1)$ & 0 & IN $(Z+2,s,c')$ & 0\\
$P19$: $s=0$, $c'<m$ & 0 & $y^E=1\ (R,C=0)$ & 0 & IN $(Z+2,0,c')$ & 0\\
$P19$: $s=1$, $c'<m$ & 1 & $y^E=0\ (R,C=0)$ & 1 & IN $(Z+2,1,c')$ & 0\\
$P20$: $s+Z\ge q$ & 1 & $y^E=1\ (R)$ & 1 & IN $(q+1,s,c')$ & 0\\
$P20$: $s+Z<q$ & 0 & $y^E=0\ (R)$ & 0 & IN $(q+1,s,c')$ & 0\\
$P23$: $q+2=2Z$ & 0 & $y^E=1\ (R,C=1)$ & 0 & TAIL & 0\\
$P23$: $q+2\ne2Z$ & 0 & $y^E=1\ (R,C=1)$ & 0 & IN $(q+1,s,c')$ & 0\\
$P24$: $s+Z\ge q$ & 1 & $y^E=0\ (R)$ & 1 & IN $(q+1,s,c')$ & 0\\
$P24$: $s+Z<q$ & 0 & $y^E=1\ (R)$ & 0 & IN $(q+1,s,c')$ & 0\\
$P27$: $q\le2Z-3$ & 0 & $y^E=0\ (R,C=1)$ & 0 & IN $(q+1,s,c')$ & 0\\
$P29$: $q=2Z-1$, $c=-1$ & 0 & $y^E=1\ (R)$ & 0 & TAIL & 0\\
\hline
\end{tabular}
\end{center}
Here $C$ is the carry $C=[a<u+2r+1]$ of
Lemma~\ref{flowC:lem:crit}(R); for $P15,P17,P23,P27$ one has $C=1$,
and for the other $R$-rows the borrow flag is decided as described
above. In the table the entries for $P20,P24$ refer to the staircase
split $s+Z\ge q$ against $s+Z<q$; the row condition
$(c'<m\text{ or }s\le q-Z-2)$ ensures in the first case that $w$ is a
$B$-cell (outcome $(1,1,0)$ in both cases), and in the second case
that it is not. Every entry has been
checked in Lean: the row theorems are \texttt{tpbp\_tight\_P1},
\texttt{tpbp\_tight\_P4}, \texttt{tpbp\_tight\_P8},
\texttt{tpbp\_tight\_P9}, \texttt{tpbp\_tight\_P12},
\texttt{tpbp\_tight\_P15}, \texttt{tpbp\_tight\_P17},
\texttt{tpbp\_tight\_P19}, \texttt{tpbp\_tight\_P20},
\texttt{tpbp\_tight\_P23}, \texttt{tpbp\_tight\_P24},
\texttt{tpbp\_tight\_P27}, \texttt{tpbp\_tight\_P29}, and their
disjunction is \texttt{kTight\_PBp}. \emph{(Lean: \texttt{kTight\_PBp}.)}

\subsubsection{Branch 4: $Ap$ rows below the junction}\label{flowC:ss:aplo}

(\texttt{kTight\_ApLo}, \path{Proofs/Conj3UK\_TightApLo.lean}.)
Here the move is $Ap$, $q<Z$, and the state is in neither an $S$ row nor
a $Bp$ row. The possible rows, obtained from the negations of the row
predicates, are
\[
\begin{aligned}
P2&:q\le Z-2,\ q\text{ even},\ c=1,\ u\ge(Z-1)d,\\
P3&:q\le Z-4,\ q\text{ even},\ c=-1,\ u<a-d,\\
P5&:q=Z-2,\ c=-1,\ u<a-d,\\
P6&:q\le Z-3,\ q\text{ odd},\ c=1,\ u<a-d,\\
P7:&\ q=Z-1,\ c=1,\ u<a-2r,\\
P10&:q\le Z-3,\ q\text{ odd},\ c=-1,\ u\ge(Z-1)d,\\
P11&:q=Z-1,\ c=-1,\ u\ge(Z-2)d .
\end{aligned}
\]
The seven rows are covered by six row theorems: \texttt{taplo\_P35}
covers both $P3$ and $P5$ (the two cases $q\le Z-4$ and $q=Z-2$ with
$q$ even, $c=-1$, $u<a-d$).

\paragraph{Shape of the far point and the $E$-value.}
For $P3,P5,P6$ one has $u<a-d$, hence $u+d<a$: the far point
$w+b$ does not wrap, and by Lemma~\ref{flowB:lem:far}(Ap) its blocks are
$(q+1,s+1,c')$ (\texttt{taplo\_ap\_nowrap\_eq}). Its row lies in $J$
($q+1\le Z-1$), so Lemma~\ref{flowC:lem:crit}(J) gives
$x^E_{w+b}=[q+1\text{ even}]$. For $q$ even (rows $P3,P5$),
$x^E_{w+b}=0$, and with $c=-1$ the weight is $x^E_{w+b}=0$; for $q$
odd (row $P6$), $x^E_{w+b}=1$, and with $c=1$ the weight $1-x^E_{w+b}$
is $0$. The far bound $\mathrm{want}(w+b,1)$ (resp.\
$\mathrm{want}(w+b,-1)$ for $P6$) equals $\mathrm{want}(w,c)$: the
parity flips with $q+1$, and the inequalities $s<q$ versus
$s+1<q+1$ are the same. Thus the outcomes are $(1,0,1)$ on the
sub-case $s<q$, $c'<m$ and $(0,0,0)$ otherwise
(\texttt{taplo\_P35}, \texttt{taplo\_P6};
\texttt{taplo\_want\_blocks}, \texttt{taplo\_wb}).

For $P2$ and $P10$ the condition $u\ge(Z-1)d$ together with
$u<a=(Z-1)d+r$ forces wrap: $u+d\ge a$ and $s=Z-1$ with $c'<r$. By
Lemma~\ref{flowB:lem:far}(Ap) the far blocks are $(q+2,0,u+d-a)$
with $u+d-a=m+c'$. If $q\le Z-4$, then $q+2\le Z-2$ and the far
row lies in $J$, with $x^E_{w+b}=[q+2\text{ even}]=[q\text{ even}]$;
if $q=Z-2$ (only $P2$), then $q+2=Z$ and the far row lies in
$D_{2k}$, with $x^E_{w+b}=[c'+m\ge m]=1$ by
Lemma~\ref{flowC:lem:crit}(D$_{2k}$). In both cases the weight is $0$
for the matching sign $c=1$ ($P2$) and $c=-1$ ($P10$). The far
bound vanishes because $c'+m\ge m$ (condition (A) fails), and
$\mathrm{want}(w,c)=0$ because $s=Z-1$: condition (A) fails at its conjunct $s<q$ (as $s\ge q$), and condition (B) fails at its conjunct $s+2\le Z$ (as $s+2=Z+1>Z$):
outcome $(0,0,0)$ (\texttt{taplo\_P2}, \texttt{taplo\_P10}).

For $P7$ ($q=Z-1$, $c=1$, $u<a-2r$) one has $u+2r<a$, so
$s\le Z-2$ and, if $s=Z-2$ then $c'<m$. The wrap case $u+d\ge a$ is
empty: it would force $u\ge a-d=(Z-2)d+r$, hence $s=Z-2$ and
$c'\ge r$, contradicting $c'<m$ since $m=d-r<r$ (as $d<2r$). Thus
$u+d<a$ throughout, and the far point is $(Z,s+1,c')$ in $D_{2k}$,
where $x^E_{w+b}=[s+1\le Z-2\text{ and }c'\ge m]$. The weight is $1$ when
$c'<m$ and $0$ when $c'\ge m$, while $\mathrm{want}(w,1)$ is $1$
when $c'<m$ and $0$ otherwise (the $A$-cell condition at
$q=Z-1$, $s\le Z-2$); the far bound is $0$ in both cases. The
outcomes are $(1,1,0)$ and $(0,0,0)$ (\texttt{taplo\_P7}).

For $P11$ ($q=Z-1$, $c=-1$, $u\ge(Z-2)d$) the state has
$\mathrm{want}(w,-1)=0$ because $\varepsilon(Z-1)=1$; the far point,
whether wrapped or not, is a $D_{2k}$ or $D_{2k+1}$ row with
$x^E_{w+b}=0$, hence weight $0$, and its bound at sign $1$ is $0$:
outcome $(0,0,0)$ (\texttt{taplo\_P11}).

\paragraph{Representative row: $P7$.}
Let $q=Z-1$, $c=1$ and $u<a-2r=(Z-2)d+m$. Then $s\le Z-2$, and if
$s=Z-2$ then $c'<m$. If $u+d<a$, the far row is $(Z,s+1,c')$; the
criterion (D$_{2k}$) gives $x^E_{w+b}=1$ exactly when $c'\ge m$, so
the weight is $0$ in that case, while $\mathrm{want}(w,1)=0$ (the
$A$-cell condition requires $c'<m$). If $c'<m$ the weight is $1$ and
$\mathrm{want}(w,1)=1$; in both cases the far row has
$\mathrm{want}(w+b,-1)=0$ because at $q'=Z$ the $B$-sign for even
$q'$ is $+1$, not $-1$, and the $A$-condition fails at $q'=Z$
because $q'+1\le Z$ is violated. If
$u+d\ge a$, then $u\ge a-d=(Z-2)d+r$ and $u<a-2r=(Z-2)d+d-r$, so
necessarily $s=Z-2$ and $r\le c'<d-r=m<r$ (as $d<2r$), which is
impossible; formally the far row would be
$(Z+1,0,c'-r)$, where $x^E_{w+b}=0$ by
(D$_{2k+1}$) and the far bound is $0$ (its $B$-condition needs
$q'\le s'+Z$, i.e.\ $Z+1\le Z$). Thus
$\texttt{kTightAt}(w,1,Ap)$ holds with outcome $(1,1,0)$ in the
$c'<m$ cases and $(0,0,0)$ when $c'\ge m$. This is
\texttt{taplo\_P7}, proved by the two-way far split
\texttt{taplo\_ap\_nowrap\_eq}/\texttt{taplo\_ap\_wrap\_eq} and
the criteria above.

\begin{center}
\scriptsize
\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}p{4.15cm}p{1.1cm}p{1.7cm}p{0.75cm}p{5.4cm}p{1.1cm}@{}}
\hline
row / sub-case & $\mathrm{want}$ & $E$-value at $w+b$ & wt.\ & far type & $\mathrm{want}_{\mathrm{far}}$\\
\hline
$P3/P5$: $s<q$, $c'<m$, $q$ even & 1 & $x^E=0\ (J)$ & 0 & IN $(q+1,s+1,c')$ & 1\\
$P3/P5$: otherwise & 0 & $x^E=0\ (J)$ & 0 & IN $(q+1,s+1,c')$ & 0\\
$P6$: $s<q$, $c'<m$, $q$ odd & 1 & $x^E=1\ (J)$ & 0 & IN $(q+1,s+1,c')$ & 1\\
$P6$: otherwise & 0 & $x^E=1\ (J)$ & 0 & IN $(q+1,s+1,c')$ & 0\\
$P2$: $q\le Z-4$ & 0 & $x^E=1\ (J)$ & 0 & IN $(q+2,0,m+c')$ & 0\\
$P2$: $q=Z-2$ & 0 & $x^E=1\ (D_{2k})$ & 0 & IN $(Z,0,m+c')$ & 0\\
$P10$: $q\le Z-3$, odd & 0 & $x^E=0\ (J)$ & 0 & IN $(q+2,0,m+c')$ & 0\\
$P7$: $c'<m$, non-wrap & 1 & $x^E=0\ (D_{2k})$ & 1 & IN $(Z,s+1,c')$ & 0\\
$P7$: $c'\ge m$, non-wrap & 0 & $x^E=1\ (D_{2k})$ & 0 & IN $(Z,s+1,c')$ & 0\\
$P7$: wrap & \multicolumn{5}{l}{empty: $u+d\ge a$ contradicts $u<a-2r$ (as $m=d-r<r$)}\\
$P11$: non-wrap & 0 & $x^E=0\ (D_{2k})$ & 0 & IN $(Z,s+1,c')$ & 0\\
$P11$: wrap & 0 & $x^E=0\ (D_{2k+1})$ & 0 & IN $(Z+1,0,u+d-a)$ & 0\\
\hline
\end{tabular}
\end{center}
Every line is verified by one of \texttt{taplo\_P35},
\texttt{taplo\_P6}, \texttt{taplo\_P2}, \texttt{taplo\_P10},
\texttt{taplo\_P7}, \texttt{taplo\_P11}; the branch theorem is
\texttt{kTight\_ApLo}. \emph{(Lean: \texttt{kTight\_ApLo}.)}

\subsubsection{Branch 5: $Ap$ rows at and above the junction}\label{flowC:ss:aphi}

(\texttt{kTight\_ApHi}, \path{Proofs/Conj3UK\_TightApHi.lean}.)
Here $Z\le q\le2Z-1$ and the state is on neither an $S$-row nor a
$Bp$-row. The eight relevant rows are
\begin{align*}
P13 &: q=Z,\ c=1,\ u\ge(Z-2)d, \\
P14 &: q=Z,\ c=-1,\ u<a-2r,\\
P16 &: q=Z+1,\ u<U_0,\ c=1,\ u<a-2r, \\
P18 &: q=Z+1,\ u<U_0,\ c=-1,\ u\ge(Z-2)d,\\
P21 &: Z+2\le q\le2Z-2,\ q\ \mathrm{even},\ c=1,\ u\ge(Z-2)d, \\
P22 &: Z+2\le q\le2Z-2,\ q\ \mathrm{even},\ c=-1,\ u<a-2r,
\end{align*}
together with $P25$: $Z+1\le q\le2Z-3$, $q$ odd, $c=-1$,
$u\ge(Z-2)d$, and ($q\ge Z+2$ or $u\ge U_0$);
$P26$: $Z+3\le q\le2Z-3$, $q$ odd, $c=1$, $u<a-2r$; and the
endpoint row $P28$: $q=2Z-1$, $c=1$. The remaining
rows in this range are covered by the $Bp$ branch or by $S8$. The
branch theorem first disposes of $q=2Z-1$, $c=1$ using
\texttt{taphi\_rowP28}; for $c=-1$ the same state belongs to $P29$
(\texttt{taphi\_cov\_qmax}). Otherwise $q+2\le 2Z$.

\paragraph{Shape of the far point.}
For $q\ge Z$, the wrap alternatives are simpler than for $q<Z$. If
$u+d<a$, the far row is $(q+1,s+1,c')$ (\texttt{taphi\_ap\_nonwrap},
\texttt{taplo\_ap\_nowrap\_eq}). If $u+d\ge a$, then by
\texttt{taphi\_wrap\_cases} either $s=Z-2$ and $c'\ge r$, with
$c'-r$ as new remainder, or $s=Z-1$ and $c'<r$, with $m+c'$ as new
remainder; in both cases $w+b=(q+2)a+(u+d-a)$ and the new blocks are
$(q+2,0,u+d-a)$ (\texttt{taplo\_ap\_wrap\_eq},
\texttt{taphi\_ap\_wrap2}, \texttt{taphi\_ap\_wrap1}). In the
non-wrap case the $E$-value is
\[
x^E_{w+b}=\bigl[(q+1+C)\ \mathrm{even}\bigr],\qquad
C=[\,U_0\le u+d\,]=[\,a\le u+2r\,],
\]
by \texttt{taphi\_x\_nw} and Lemma~\ref{flowC:lem:crit}(R) at
$q+1$ (for $q=Z$ the fallback when $C=0$ is the $D_{2k+1}$ criterion,
which gives $x^E_{w+b}=0$, agreeing with the displayed formula since
$Z+1$ is odd). In the wrap case
$x^E_{w+b}=[q\text{ even}]$ (\texttt{taphi\_x\_wr}); for $q=2Z-2$
the far row is TAIL and the truncated bound is $0$, as in
\texttt{taphi\_rowP28}. The far bound is evaluated with
\texttt{taphi\_wbB\_one} and \texttt{taphi\_wbB\_neg}, the upper-half
forms of (B).

\paragraph{The four families and the cancellation.}
Write $C=[a\le u+2r]$. The eight rows group into four families by
parity and sign:
\begin{align*}
R1&:\ P13,P21: \ q\text{ even},\ c=1,\ u\ge(Z-2)d,\\
R2&:\ P14,P22: \ q\text{ even},\ c=-1,\ u+2r<a,\\
R3&:\ P16,P26: \ q\text{ odd},\ c=1,\ u+2r<a,\\
R4&:\ P18,P25: \ q\text{ odd},\ c=-1,\ u\ge(Z-2)d .
\end{align*}
For $R1$ and $R4$ one has $u\ge(Z-2)d$, hence $s\in\{Z-2,Z-1\}$.
If $u+2r<a$ then $C=0$ and $s=Z-2$, $c'+r<d$
(\texttt{taphi\_scc\_of\_ge}); if $a\le u+2r$ then $C=1$ and
$s=Z-1$ or $s=Z-2$ with $c'+r\ge d$. The non-wrap far row has
$s_f=s+1\le Z-1$; its $B$-bound at sign $-c$ is
$1$ exactly when $c'+r<d$ and $q+1$ has the sign $-c$
(\texttt{taphi\_wbB\_one}, \texttt{taphi\_wbB\_neg}). The wrap far
row has $s_f=0$ and $q_f=q+2>Z+1$, so its $B$-bound is $0$. The
weight and $\mathrm{want}(w,c)$ cancel in all sub-cases:
\begin{itemize}
\item $R1$ ($c=1$, $q$ even): if $C=0$ then $x^E_{w+b}=0$, weight $1$,
and $c'+r<d$ gives $\mathrm{want}(w,1)=1$; the far row has
$q_f=q+1$ odd, so its bound at $-1$ is $0$: outcome $(1,1,0)$. If
$C=1$ then $x^E_{w+b}=1$, weight $0$, and $\mathrm{want}(w,1)=0$:
outcome $(0,0,0)$.
\item $R4$ ($c=-1$, $q$ odd): if $C=0$ then $x^E_{w+b}=1$, weight $1$,
and $\mathrm{want}(w,-1)=1$; the far row has $q_f$ even, so its
bound at $+1$ is $0$: outcome $(1,1,0)$. If $C=1$ then
$x^E_{w+b}=0$, weight $0$, and $\mathrm{want}(w,-1)=0$: outcome
$(0,0,0)$.
\item $R2$ ($q$ even, $c=-1$, $u+2r<a$): the far row does not wrap,
$C=0$ and $x^E_{w+b}=[q+1\text{ even}]=0$, so the weight is $0$;
moreover $q+1$ is odd, so the far bound at $+1$ vanishes. Also
$\mathrm{want}(w,-1)=0$ since $\varepsilon(q)=-1$ for even $q$:
outcome $(0,0,0)$.
\item $R3$ ($q$ odd, $c=1$, $u+2r<a$): $C=0$, so
$x^E_{w+b}=[q+1\text{ even}]=1$, and the weight is $0$; further
$\mathrm{want}(w,1)=0$ since $\varepsilon(q)=1$ for odd $q$, and
the far bound at $-1$ vanishes at the even row $q+1$: outcome
$(0,0,0)$.
\end{itemize}
For $P13$ ($q=Z$) the region of $w+b$ is $D_{2k+1}$ when $C=0$ and
$R$ when $C=1$, while for $P18$ ($q=Z+1$, $u<U_0$) the far row lies
in $R$ in both cases; this is why the rows for $P13$ in the table
below list both regions. For $P21$ at $q=2Z-2$ the far
row is TAIL, where the truncated bound is $0$; the weight and
$\mathrm{want}$ still cancel as above.

\paragraph{Representative row: $P13$ ($q=Z$, $c=1$, $u\ge(Z-2)d$).}
If $u+2r<a$, then $u+d<a$ (because $d<2r$), $s=Z-2$ and
$c'+r<d$ (\texttt{taphi\_scc\_of\_ge}); the far point is
$(Z+1,Z-1,c')$ in $D_{2k+1}$, with $x^E_{w+b}=0$. Hence the weight
$1-x^E_{w+b}$ is $1$. Since $q=Z$, the $A$-condition (A) is not
available: $q+1\le Z$ fails. But (B) holds at $w$ itself
($q=Z$, $s=Z-2$, blocks $(q,s,c')$): $Z\le q$, $q+2=Z+2\le2Z$,
$q\le s+Z$, $s+2=Z\le Z$, $c'+r<d$, and $q=Z$ is even with $c=1$;
hence $\mathrm{want}(w,1)=1$. The far bound at $-1$ is $0$: $q_f=Z+1$ has
$B$-sign $-1$ for odd $q_f$, but $s_f=Z-1$ makes
$s_f+2\le Z$ fail. Thus the tightness inequality is $1+0\le1$; this
is \texttt{taphi\_R1}. If $a\le u+2r$, then $C=1$ and the far row
lies in $R$ with $x^E_{w+b}=1$, so the weight is $0$, and
$c'+r\ge d$ gives $\mathrm{want}(w,1)=0$; the inequality is
$0+0\le0$. Both cases are in \texttt{taphi\_R1}, and the branch
composition is \texttt{kTight\_ApHi}.

\begin{center}
\scriptsize
\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}p{4.15cm}p{1.1cm}p{1.7cm}p{0.75cm}p{5.4cm}p{1.1cm}@{}}
\hline
row / sub-case & $\mathrm{want}$ & $E$-value at $w+b$ & wt.\ & far type & $\mathrm{want}_{\mathrm{far}}$\\
\hline
$P13$: $u+2r<a$ & 1 & $x^E=0\ (D_{2k+1})$ & 1 & IN $(Z+1,Z-1,c')$ & 0\\
$P13$: $a\le u+2r$ & 0 & $x^E=1\ (R)$ & 0 & IN or $(Z+2,0,\cdot)$ & 0\\
$P14$: $u<a-2r$ & 0 & $x^E=0\ (D_{2k+1})$ & 0 & IN $(Z+1,\cdot,\cdot)$ & 0\\
$P16$: $q=Z+1$, $u+2r<a$ & 0 & $x^E=1\ (R)$ & 0 & IN $(Z+2,\cdot,\cdot)$ & 0\\
$P18$: $u+2r<a$ & 1 & $x^E=1\ (R)$ & 1 & IN $(Z+2,Z-1,c')$ & 0\\
$P18$: $a\le u+2r$ & 0 & $x^E=0\ (R)$ & 0 & IN or $(Z+3,0,\cdot)$ & 0\\
$P21$: $u+2r<a$, far IN & 1 & $x^E=0\ (R)$ & 1 & IN $(q+1,Z-1,c')$ & 0\\
$P21$: $a\le u+2r$, far IN & 0 & $x^E=1\ (R)$ & 0 & IN $(q+1,\cdot,\cdot)$ & 0\\
$P21$: $q=2Z-2$, $u+2r<a$ & 1 & $x^E=0\ (R)$ & 1 & TAIL & 0\\
$P21$: $q=2Z-2$, $a\le u+2r$ & 0 & $x^E=1\ (R)$ & 0 & TAIL & 0\\
$P22$: all sub-cases & 0 & $x^E=0\ (R)$ & 0 & IN, or TAIL at $q=2Z-2$ & 0\\
$P25$: $u+2r<a$ & 1 & $x^E=1\ (R)$ & 1 & IN $(q+1,Z-1,c')$ & 0\\
$P25$: $a\le u+2r$ & 0 & $x^E=0\ (R)$ & 0 & IN $(q+1,\cdot,\cdot)$ & 0\\
$P26$: $u+2r<a$ & 0 & $x^E=1\ (R)$ & 0 & IN $(q+1,\cdot,\cdot)$ & 0\\
$P28$: $q=2Z-1$, $c=1$ & 0 & $x^E=1\ (R)$ & 0 & TAIL & 0\\
\hline
\end{tabular}
\end{center}
The cases with $c=1$ and $u+2r<a$ correspond to $R1$ (rows $P13,P21$),
the cases with $c=-1$ and $u+2r<a$ to $R2$ or $R4$ according to the
parity. Every entry is discharged by one of \texttt{taphi\_R1},
\texttt{taphi\_R2}, \texttt{taphi\_R3}, \texttt{taphi\_R4} or
\texttt{taphi\_rowP28}; the covering lemmas
\texttt{taphi\_cov\_qZ\_*}, \texttt{taphi\_cov\_qZp1\_*},
\texttt{taphi\_cov\_ge2\_*} and \texttt{taphi\_cov\_split} extract the
row hypotheses from the negations of the $S$ and $Bp$ predicates.
\emph{(Lean: \texttt{kTight\_ApHi}.)}

\subsubsection{All rows, and the support/sign theorem}\label{flowC:ss:all}

The five branch theorems cover the four mutually exclusive cases of the
move rule \texttt{kmvT}, with the $Ap$ branch divided by $q<Z$ against
$q\ge Z$. Since the nine $S$-rows cover all states satisfying
\texttt{kSRowT} and the four $Bm$ rows among them cover
\texttt{kSBmT}, and since the thirteen $Bp$ rows cover all remaining
states satisfying \texttt{kPBpT}, the four branch hypotheses of
Lemma~\ref{flowC:lem:parts} are proved. The five rows of
Section~\ref{flowC:ss:sam}, the four rows of
Section~\ref{flowC:ss:sbm}, the thirteen rows of
Section~\ref{flowC:ss:pbp}, the seven rows of
Section~\ref{flowC:ss:aplo} and the nine rows of
Section~\ref{flowC:ss:aphi} form a partition of the
$38$ logical rows of the certificate (counting $S2$ as $S2a,S2b$).

\begin{theorem}[Tightness of the certificate]\label{flowC:thm:tightall}
Let $k\ge2$, $0<d$, $r<d$, $d<2r$ and $\gcd(r,d)=1$. Then
\texttt{kTabTight}$(k,d,r)$: for every $w<Q_b$ and $c\in\{1,-1\}$,
\[
\texttt{kwt}(c,\texttt{kmvT}(w,c),w)
+\mathrm{want}_{\mathrm{far}}\bigl(\mathrm{far}(\texttt{kmvT}(w,c),w),-c\bigr)
\le \mathrm{want}(w,c).
\]
\end{theorem}
\begin{proof}
Combine Lemma~\ref{flowC:lem:parts} with
\texttt{kTight\_SBm}, \texttt{kTight\_SAm}, \texttt{kTight\_PBp},
\texttt{kTight\_ApLo} and \texttt{kTight\_ApHi}. In Lean this is
\texttt{kTabTight\_all} (\path{Proofs/Conj3UK\_TightAll.lean}):
the last hypothesis of Lemma~\ref{flowC:lem:parts} is split on
$q<Z$; if it holds use \texttt{kTight\_ApLo}, otherwise use
\texttt{kTight\_ApHi}. The coprimality hypothesis is carried through
the branch theorems but is not used in their arithmetic case splits.
\end{proof}

\begin{theorem}[G5: support and sign]\label{flowC:thm:g5}
Let \eqref{setup:eq:hyp}, let $F$ be a $2$-factor of $\Pi(a,b,n)$
with defect sequence $\kappa$ (Lemma~\ref{setup:lem:bits}), and put
$n=4kb-d$. Then:
\begin{enumerate}
\item[(i)] $\kappa_w=0$ for every $w<n$ which is neither an $A$-cell nor a $B$-cell;
\item[(ii)] for $1\le t\le Z-1$, $j<t$, $l<m$,
\[
\kappa_{A(t,j,l)}\in\{0,\varepsilon(t)\},\qquad
\kappa_{B(t,j,l)}\in\{0,\varepsilon(t)\}.
\]
\end{enumerate}
(Lean: \texttt{kG5\_of\_tab}, \path{Proofs/Conj3UK\_FlowTab.lean},
producing the predicate \texttt{kG5Prop} of
\path{Proofs/Conj3UK\_Close.lean}.)
\end{theorem}
\begin{proof}
By Theorem~\ref{flowC:thm:tightall} the tightness predicate
\texttt{kTabTight}$(k,d,r)$ holds, so the hypothesis of
Theorem~\ref{flowB:thm:G5} is satisfied and (i)--(ii) follow. In Lean
this is \texttt{kG5\_of\_tab} applied to
\texttt{kTabTight\_all}: the bound $c\,\kappa_w\le\mathrm{want}(w,c)$
comes from \texttt{kflow\_bound\_of\_rank\_tail}
(Theorem~\ref{flowA:thm:flowtail}) chained along the rank
\texttt{krhoT} with the step inequality \texttt{kstep\_move}, the
legality and rank decrease \texttt{kT\_leg}, \texttt{kT\_rho}, the
tail vanishing \texttt{kk\_tail\_zero}
(Theorem~\ref{flowA:lem:tail}), and the values of the bound
\texttt{kT\_B\_off}, \texttt{kT\_B\_A}, \texttt{kT\_B\_B}
(Lemma~\ref{flowB:lem:bound}); Corollary~\ref{flowA:cor:G5} turns the
two sign bounds into (i)--(ii).
\end{proof}

The theorem \texttt{kG5\_of\_tab} depends on \texttt{kTabTight} only
through the one-step inequality of Definition~\ref{flowC:def:tight}.
Consequently the case checks of Sections~\ref{flowC:ss:sbm}--%
\ref{flowC:ss:aphi} are the entire arithmetic content of G5. The
remaining steps of the uniqueness proof, G6, G7, G9, G10, G11 and G12,
use only this support/sign statement and the local geometry of the
cells; they are Sections~\ref{arcs:sec} and~\ref{close:sec}.

\subsection{Propagation, conflict and arcs}\label{arcs:sec}

We keep the standing hypotheses~\eqref{setup:eq:hyp} of
Section~\ref{setup:ss:param}: $\alpha=2k$ with $k\ge2$,
$a=(2k-1)d+r$, $b=2kd+r=a+d$, $n=4kb-d$, $m=d-r$, and
$\gcd(r,d)=1$. Let $F$ be a $2$-factor of $\Pi(a,b,n)$ and let
$\kappa$ be its defect sequence, so that
\eqref{setup:eq:bitsx}--\eqref{setup:eq:bitsy} hold. Recall from
Section~\ref{setup:ss:cells} that a cell is a vertex
$A(t,j,l)=ta+jd+l$ or $B(t,j,l)=C_0-A(t,j,l)$ with
$1\le t\le2k-1$, $0\le j<t$, $0\le l<m$, and that its sign is
$\varepsilon(t)=(-1)^{t+1}$.

\subsubsection{G6: propagation to the children of a cell}\label{arcsA:ss:G6}

For a cell of row $t$ the two addition rules are
\begin{equation}\label{arcsA:eq:add}
A(t,j,l)+a=A(t+1,j,l),\qquad
A(t,j,l)+b=A(t+1,j+1,l),
\end{equation}
\begin{equation}\label{arcsA:eq:addB}
B(t,j,l)=B(t+1,j,l)+a=B(t+1,j+1,l)+b
\qquad (1\le t<2k-1),
\end{equation}
(Lean: \texttt{kcellA\_add\_a}, \texttt{kcellA\_add\_b},
\texttt{kcellB\_add\_a}, \texttt{kcellB\_add\_b}). Thus a cell and its two
children occupy opposite corners of a $4$-cycle of the projection
graph. Substituting the identities above into
\eqref{setup:eq:bitsx}--\eqref{setup:eq:bitsy}, the lag terms at the
child are exactly the $\kappa$-value of the parent. Together with the
table of $E$ on cells this gives the local rules below. For
$1\le t\le2k-1$ and $l<m$, the $E$-values on an $A$-cell are
\begin{equation}\label{arcsA:eq:EA}
(x^E_{A(t,j,l)},y^E_{A(t,j,l)})=
\begin{cases}(0,1),& t\ \text{odd},\\ (1,0),& t\ \text{even}.\end{cases}
\end{equation}
(Lean: \texttt{kcellA\_E\_x}, \texttt{kcellA\_E\_y}), while for
$1\le t\le2k-2$ the $B$-cell has the opposite pattern
$(1,0)$ for $t$ odd and $(0,1)$ for $t$ even
(Lean: \texttt{kcellB\_row}). All four values at a bottom $B$-cell are
listed in Lemma~\ref{setup:lem:cells}(b).

\begin{lemma}[G6, propagation]\label{arcsA:lem:G6}
Assume the cell sign rule (G5) of Section~\ref{setup:ss:roadmap}. Let
$1\le t<2k-1$, $j<t$ and $l<m$.
\begin{enumerate}
\item[(A)] If $\kappa_{A(t,j,l)}=\varepsilon(t)$, then
$\kappa_{A(t+1,j,l)}=\kappa_{A(t+1,j+1,l)}=\varepsilon(t+1)$.
\item[(B)] If $\kappa_{B(t,j,l)}=\varepsilon(t)$, then
$\kappa_{B(t+1,j,l)}=\kappa_{B(t+1,j+1,l)}=\varepsilon(t+1)$.
\end{enumerate}
(Lean: \texttt{kG6\_A} in \path{Proofs/Conj3UK\_Cells.lean};
\texttt{kG6\_B} in \path{Proofs/Conj3UK\_Tail.lean}.)
\end{lemma}
\begin{proof}
(A) Put $v=A(t,j,l)$, $w_1=v+a=A(t+1,j,l)$ and
$w_2=v+b=A(t+1,j+1,l)$. By \eqref{arcsA:eq:add},
$\operatorname{lagZ}(\kappa,a,w_1)=\kappa_v$ and
$\operatorname{lagZ}(\kappa,b,w_2)=\kappa_v$.
The $y$-equation at $w_1$ reads
$\operatorname{indB}F\,b\,w_1=y^E_{w_1}-\kappa_{w_1}-\kappa_v$, and the
$x$-equation at $w_2$ reads
$\operatorname{indA}F\,a\,w_2=x^E_{w_2}+\kappa_{w_2}+\kappa_v$.
Each indicator is $0$ or $1$ (Lean: \texttt{indA\_le\_one},
\texttt{indB\_le\_one}), and G5 leaves $\kappa_{w_i}\in\{0,\varepsilon(t+1)\}$.
If $t$ is odd then $\kappa_v=1$, $(y^E_{w_1},x^E_{w_2})=(0,1)$,
and the indicators are $-1-\kappa_{w_1}$ and $2+\kappa_{w_2}$;
the bounds $0\le\mathrm{ind}\le1$ force
$\kappa_{w_1}=\kappa_{w_2}=-1=\varepsilon(t+1)$. If $t$
is even then $\kappa_v=-1$, $(y^E_{w_1},x^E_{w_2})=(1,0)$, and the
indicators are $2-\kappa_{w_1}$ and $\kappa_{w_2}-1$; the same
bounds force $\kappa_{w_1}=\kappa_{w_2}=1=\varepsilon(t+1)$.

(B) Put $v=B(t,j,l)$, $w_1=B(t+1,j,l)=v-a$ and
$w_2=B(t+1,j+1,l)=v-b$. By \eqref{arcsA:eq:addB},
$\operatorname{lagZ}(\kappa,a,v)=\kappa_{w_1}$ and
$\operatorname{lagZ}(\kappa,b,v)=\kappa_{w_2}$, so the two equations
at $v$ are
$\operatorname{indB}F\,b\,v=y^E_v-\kappa_{w_1}-\kappa_v$ and
$\operatorname{indA}F\,a\,v=x^E_v+\kappa_{w_2}+\kappa_v$.
Here $(x^E_v,y^E_v)=(1,0)$ for $t$ odd and $(0,1)$ for $t$ even. If
$t$ is odd, $\kappa_v=1$ and $y^E_v=0$, so the $y$-indicator is
$-1-\kappa_{w_1}$, which forces $\kappa_{w_1}=-1$; the $x$-indicator
is $1+1+\kappa_{w_2}=2+\kappa_{w_2}$, which forces $\kappa_{w_2}=-1$.
If $t$ is even, $\kappa_v=-1$ and $x^E_v=0$, so the $x$-indicator is
$\kappa_{w_2}-1$, which forces $\kappa_{w_2}=1$; the $y$-indicator
is $1-(-1)-\kappa_{w_1}=2-\kappa_{w_1}$, which forces
$\kappa_{w_1}=1$. Thus $\kappa_{w_1}=\kappa_{w_2}=\varepsilon(t+1)$.
\end{proof}

Iterating the lemma transports a nonzero defect from any cell to a
whole interval of bottom cells of the same layer.

\begin{lemma}[Up-closure to the bottom row]\label{arcsA:lem:up}
Under the hypotheses of Lemma~\ref{arcsA:lem:G6}, let
$1\le t\le2k-1$, $j<t$, $l<m$ and
$\kappa_{A(t,j,l)}=\varepsilon(t)$. Then, for every $j'$ with
$j\le j'\le j+(2k-1-t)$,
\[
\kappa_{A(2k-1,j',l)}=1 ,
\]
and the same conclusion holds with $B$ in place of $A$.
(Lean: \texttt{kup\_A}, \texttt{kup\_B},
\path{Proofs/Conj3UK\_Close.lean}.)
\end{lemma}
\begin{proof}
Induct on $h=2k-1-t$. For $h=0$ one has $t=2k-1$ and
$j'=j$; $\varepsilon(2k-1)=1$ since $2k-1$ is odd
(Lean: \texttt{keps\_bot}). For the step, Lemma~\ref{arcsA:lem:G6}
applies to $(t,j,l)$ and gives $\varepsilon(t+1)$ at
$(t+1,j,l)$ and $(t+1,j+1,l)$. The induction hypothesis at
these two cells covers $j\le j'\le j+h-1$ and
$j+1\le j'\le j+h$, whose union is the required interval.
\end{proof}

\subsubsection{G7: the bottom-row conflict}\label{arcsA:ss:G7}

The second global rule forbids two particular bottom cells from
carrying positive defect simultaneously. Its geometric content is the
following position identity. Let $w=A(2k-1,j_0,l_0)$ and let
$w'=B(2k-1,j_1,l_1)$ with $l_0+l_1=m-1$. If
$j_0+j_1=2k-2$, then $w'=w+a$; if $j_0+j_1=2k-3$, then
$w'=w+b$. (Lean: \texttt{kG7\_pos\_a}, \texttt{kG7\_pos\_b}, and the
common identity \texttt{kG7\_pos\_gen} in
\path{Proofs/Conj3UK\_Cells.lean}.) Indeed, in block coordinates
$w=(2k-1)a+j_0d+l_0$ and
$w'=2ka+(2k-2-j_1)d+(m-1-l_1)$; substituting
$l_1=m-1-l_0$ and $a=(2k-1)d+r$ gives the two identities.

\begin{lemma}[G7, bottom conflict]\label{arcsA:lem:G7}
Let $j_0,j_1<2k-1$ and $l_0,l_1<m$ satisfy
$l_0+l_1=m-1$ and
$j_0+j_1\in\{2k-3,2k-2\}$. A $2$-factor $F$ cannot have
\[
\kappa_{A(2k-1,j_0,l_0)}=\kappa_{B(2k-1,j_1,l_1)}=1 .
\]
(Lean: \texttt{kG7}, \path{Proofs/Conj3UK\_Cells.lean}.)
\end{lemma}
\begin{proof}
Put $w=A(2k-1,j_0,l_0)$ and $w'=B(2k-1,j_1,l_1)$.
By Lemma~\ref{setup:lem:cells}(b), at $w'$ one has
$x^E_{w'}=0$ and $y^E_{w'}=1$. If $j_0+j_1=2k-2$ then
$w'=w+a$, so $\operatorname{lagZ}(\kappa,a,w')=\kappa_w=1$;
the $y$-equation \eqref{setup:eq:bitsy} at $w'$ gives
\[
\operatorname{indB}F\,b\,w'=y^E_{w'}-\operatorname{lagZ}(\kappa,a,w')-\kappa_{w'}
   =1-1-1=-1,
\]
impossible for an indicator. If $j_0+j_1=2k-3$ then
$w'=w+b$, so $\operatorname{lagZ}(\kappa,b,w')=\kappa_w=1$;
the $x$-equation \eqref{setup:eq:bitsx} at $w'$ gives
\[
\operatorname{indA}F\,a\,w'=x^E_{w'}+\operatorname{lagZ}(\kappa,b,w')+\kappa_{w'}
   =0+1+1=2,
\]
contradicting $\operatorname{indA}F\,a\,w'\le1$
(Lean: \texttt{indA\_le\_one}, \texttt{indB\_le\_one},
\path{Proofs/Leaper\_Bridge.lean}).
\end{proof}

\subsubsection{The arc of a bottom cell}\label{arcsA:ss:arcs}

We now associate an arc of $E$ with each bottom cell. For
$j<2k-1$ and $l<m$ define the predicates (the choice of arm is made
according to whether $j\le k-2$ or $j\ge k-1$; in the second case
write $p=j-(k-1)$):
\begin{align}
\mathrm{Arm}_{I}^{c=l}(t,s)&:\quad k-1-j\le t\le k+1+j,\quad s+(k-1-j)\le t,\notag\\
&\quad (k\le t\Rightarrow s+(k-1-j)+1\le t),\notag\\
\mathrm{Arm}_{I}^{c=l+r}(t,s)&:\quad k-2-j\le t\le k+j,\quad t+(k-2-j)\le s\le 2k-2,\notag\\
\mathrm{Arm}_{II}^{c=l}(t,s)&:\quad p+1\le t\le 2k-1-p,\quad s\le 2k-1,\notag\\
&\quad (k\le t\Rightarrow t+p\le s),\quad (t<k\Rightarrow t+p+1\le s),\notag\\
\mathrm{Arm}_{II}^{c=l+m}(t,s)&:\quad p+2\le t\le 2k-p,\quad s\le t-p-2 .\notag
\end{align}
Let $\mathrm{inZ}_A(j,l;t,s,c)$ be the disjunction of the two arms
of the applicable case, with the displayed value of $c$, together
with the domain conditions $c<d$ and $s\le2k-1$. These definitions
are exactly the predicates \texttt{kArms} and \texttt{kinZA} in
\path{Proofs/Conj3UK\_Arcs.lean}. For a vertex $v<n$, write
$v=qa+u$ with $0\le u<a$, $q=2t+e$, $e\in\{0,1\}$ and
$u=sd+c$, $0\le c<d$. Set $Z_A(j,l)(v)=0$ for $v\ge n$ and, for $v<n$,
\begin{equation}\label{arcsB:eq:ZA}
Z_A(j,l)(v)=
  \begin{cases}
    1,&\mathrm{inZ}_A(j,l;t,s,c),\\
    0,&\text{otherwise}.
  \end{cases}
\end{equation}
This is \texttt{kZA}; the mirror arc is
$Z_B(j,l)(v)=Z_A(j,l)(n-1-v)$ (\texttt{kZB},
\path{Proofs/Conj3UK\_ArcsB.lean}). The predicate is unchanged by
replacing $q=2t$ by $q+1=2t+1$ (it depends on $q$ only through
$\lfloor q/2\rfloor$).

A literal form of the predicate, useful for the slot checks, replaces
the $c=l$ bound on $s$ in case I by
$s\le t-(k-1-j)$ when $t-(k-1-j)\le j$ and
$s\le t-(k-1-j)-1$ when $j<t-(k-1-j)\le2j+2$, and the $c=l$ bound
in case II by $t+p\le s$ for $t\ge k$ and $t+p+1\le s$ for $t<k$; this is
\texttt{kinZAlit}, and the equivalence is \texttt{kinZA\_iff\_lit}
(\path{Proofs/Conj3UK\_Arcs.lean}).

\begin{lemma}[Block coordinates and membership]\label{arcsA:lem:ZA}
Let $j<2k-1$, $l<m$, and let $v<n$ have block coordinates
$v=q a+(s d+c)$ with $q=2t+e$, $e\in\{0,1\}$, $0\le c<d$ and
$s d+c<a$. Then $s\le2k-1$, and if $s=2k-1$ then $c<r$; the
coordinates $(t,s,c)$ are unique. Moreover
\[
Z_A(j,l)(v)=1\quad\Longleftrightarrow\quad \mathrm{inZ}_A(j,l;t,s,c).
\]
(Lean: \texttt{karc\_D1}, \texttt{kZA\_eq\_of\_repr}.)
\end{lemma}
\begin{proof}
The bound $sd+c<a<2kd$ gives $s\le2k-1$, and if $s=2k-1$ then
$(2k-1)d+c<(2k-1)d+r$, so $c<r$. Uniqueness of Euclidean division
gives the coordinates. The last assertion is the definition of
\texttt{kZA} together with \texttt{kZA\_eq\_of\_repr}.
\end{proof}

\begin{lemma}[Nonempty and proper]\label{arcsA:lem:P}
For all $j<2k-1$ and $l<m$ there exist $v_1,v_0<n$ with
$Z_A(j,l)(v_1)=1$ and $Z_A(j,l)(v_0)=0$.
(Lean: \texttt{karc\_P}; the explicit outside point is
\texttt{kZA\_out}.)
\end{lemma}
\begin{proof}
Take $v_0=l$, whose state is $(0,0,l)$: neither arm can hold at
$t=0$, whence $Z_A(v_0)=0$. If $j\le k-2$, take
$v_1=2(k-1-j)a+l$, of state $(k-1-j,0,l)$; it satisfies
$\mathrm{Arm}_{I}^{c=l}$ with equality. If $j\ge k-1$, write
$p=j-(k-1)$ and take $v_1=2(p+1)a+s d+l$ with $s$ the lower
boundary of $\mathrm{Arm}_{II}^{c=l}$; this lies on that arm, and
$p+1\le k$. In both cases $t\le k$, $s\le2k-1$ and $l<m$, so
$v_1<n$ by \texttt{karc\_v\_lt\_n}.
\end{proof}

For the bottom cell $w=A(2k-1,j,l)$ we have the block
representations
\begin{align}
w&=(2(k-1)+1)a+(jd+l),\notag\\
w+a&=2ka+(jd+l),\qquad
w+b=2ka+((j+1)d+l),\notag\\
w+a+b&=(2k+1)a+((j+1)d+l), \notag
\end{align}
(Lean: \texttt{kZA\_bot\_repr}). Since the predicate $\mathrm{inZ}_A$
depends only on $(t,s,c)$, and not on the parity of $q$ (it depends on $q$
only through $\lfloor q/2\rfloor$), the last two vertices have the same
$Z_A$-value, as they share $(t,s,c)=(k,j+1,l)$; the first two are equal
by a direct check of the arms (\texttt{karc\_own\_x\_A}). More
precisely, the four values are
the indicators of
$\mathrm{inZ}_A(j,l;k-1,j,l)$,
$\mathrm{inZ}_A(j,l;k,j,l)$,
$\mathrm{inZ}_A(j,l;k,j+1,l)$,
$\mathrm{inZ}_A(j,l;k,j+1,l)$; the first and second are equal, and
the first and third are complementary (Lean:
\texttt{kZA\_bot\_vals}, \texttt{karc\_own\_x\_A} in
\path{Proofs/Conj3UK\_Arcs.lean}, and \texttt{kinZA\_bot\_opp} in
\path{Proofs/Conj3UK\_ArcsG9.lean}).
Consequently the two $x$-slots at the bottom cell, namely
$\{w,w+a\}$ and $\{w+b,w+a+b\}$, do not cross $Z_A$
(Lean: \texttt{karc\_own\_x\_A}). Since $\mathrm{inZ}_A(j,l;k-1,j,l)=\mathrm{inZ}_A(j,l;k,j,l)$
(\texttt{karc\_own\_x\_A}) and these are complementary to
$\mathrm{inZ}_A(j,l;k,j+1,l)$ (\texttt{kinZA\_bot\_opp}), both $y$-slots at
the bottom cell cross $Z_A$; \texttt{karc\_G9y} states that a crossing
$y$-slot has $y^E=1$ only when its source is $w$ or $w+a$
(\path{Proofs/Conj3UK\_ArcsG9y.lean}). For the
mirror cell $B(2k-1,j,l)$ the same statements hold for $Z_B$: by the
definition $Z_B(j,l)(v)=Z_A(j,l)(n-1-v)$ and
$n-1-B(2k-1,j,l)=A(2k-1,j,l)+a+b$
(Lean: \texttt{kcellAB\_sum}, \path{Proofs/Conj3UK\_ArcsB.lean};
\texttt{karcB\_own\_x}, \path{Proofs/Conj3UK\_CloseB.lean}, and
the mirrored G9 statements \texttt{karcB\_G9x}, \texttt{karcB\_G9y}
in \path{Proofs/Conj3UK\_ArcsB.lean}), the four vertices $B$, $B+a$,
$B+b$, $B+a+b$ mirror $w+a+b$, $w+b$, $w+a$, $w$, so the two $x$-slots
agree with $Z_B$ and the two $y$-slots cross $Z_B$; this is the
mirror of the $A$-side slot facts (\texttt{kCross4V\_mirror}), and
\texttt{karcB\_own\_x} states the two $x$-slot equalities directly.

\subsubsection{Arcs of a bottom cell, and their indicator predicates}
\label{arcsB:sec}

With the notation of Section~\ref{arcsA:ss:arcs}, we write
$(T,s,\gamma)$ for the same coordinates as $(t,s,c)$. The state of $v<n$ is
\begin{equation}\label{arcsB:eq:state}
(T,s,\gamma),\qquad v=qa+(sd+\gamma),\quad q=2T+e,\quad e=q\bmod 2.
\end{equation}
By Lemma~\ref{arcsA:lem:ZA}, the offset satisfies
\begin{equation}\label{arcsB:eq:dom}
0\le \gamma<d,\qquad 0\le s\le 2k-1,\qquad (s=2k-1\Rightarrow \gamma<r).
\end{equation}
The indicator of $E$ written in these coordinates is the content of
Lemma~\ref{setup:lem:Etable}; we use it through the region criteria
\texttt{kxE\_crit\_J}, \texttt{kxE\_crit\_D2k},
\texttt{kxE\_crit\_D2k1}, \texttt{kxE\_crit\_R} and their
$y$-counterparts \texttt{kyE\_crit\_J}, \texttt{kyE\_crit\_D2k},
\texttt{kyE\_crit\_D2k1}, \texttt{kyE\_crit\_R} in
\path{Proofs/Conj3UK\_ArcsG9A.lean}.

For the arms with $\gamma=l$, abbreviate the bounds on $s$ as
$s\le g_1(T)$ in case I and $g_3(T)\le s$ in case II, where
\[
g_1(T)=
\begin{cases}
T-(k-1-j),&T\le k-1,\\
T-(k-1-j)-1,&T\ge k,
\end{cases}
\qquad
g_3(T)=T+p+\mathbf 1_{T<k}.
\]

A \emph{slot} is one of the four pairs
$(v,v+a)$, $(v+a,v+a+b)$, $(v+b,v+a+b)$, $(v,v+b)$ on the $4$-cycle
with base $v$; it \emph{crosses} the arc when the two indicator values differ.
The fourfold disjunction is \texttt{kCross4V}
(\path{Proofs/Conj3UK\_ArcsB.lean}); for a cell its base is the first
vertex of the cell. (Lean: \texttt{kArms}, \texttt{kinZA}, \texttt{kZA},
\texttt{kArmIL}, \texttt{kArmIH}, \texttt{kArmIIH}, \texttt{kArmIIL},
\texttt{kCross4V}.)

\begin{lemma}[Domain of a crossing state]\label{arcsB:lem:armsdom}
Let \eqref{arcsB:eq:dom} hold and let $\mathrm{inZ}_A(j,l;T,s,\gamma)$ hold.
Then $\gamma<d$ and $s\le2k-1$; moreover the four arms have the displayed
explicit bounds on $T$ ($T\le k+1+j$ and $T\le k+j$ in case I,
$T\le2k-1-p$ and $T\le2k-p$ in case II). A state with $\gamma\ge m$ and
$s=2k-1$ is impossible. An $x$-slot based at $q=2T+1$ joins $(T,s,\gamma)$ to $(T+1,s,\gamma)$; based at $q=2T$ its two ends have the same state $(T,s,\gamma)$. A $y$-slot from $(2T+e,s,\gamma)$ with $u+d<a$ joins it to the state $(T+e,s+1,\gamma)$ (its parity is $1-e$, i.e.\ $q'=2(T+e)+(1-e)$).
\end{lemma}
\begin{proof}
The bounds on $\gamma$ and $s$ are immediate from the four arms: in case I
the arm $\gamma=l$ has $\gamma=l<d$ and $s\le g_1(T)\le T\le k+1+j\le2k-1$,
and the arm $\gamma=l+r$ has $\gamma=l+r<d$ and $s\le2k-2$; in case II the arm
$\gamma=l$ has $\gamma=l<d$, $s\le2k-1$ and $T\le2k-1-p$, and the arm $\gamma=l+m$ has
$\gamma=l+m<d$ and $s\le T-p-2\le2k-2$. A state with
$s=2k-1$ and $\gamma\ge m$ is not in $Z_A$: \eqref{arcsB:eq:dom} gives
only $\gamma<r$ at $s=2k-1$, which is compatible with $\gamma\ge m$ since
$m<r$; the exclusion comes from the arms, since the only arm reaching
$s=2k-1$ is the case II arm with $\gamma=l<m$. This is \texttt{k\_kinZA\_false\_top}, while the
bounds $\gamma<d$, $s\le2k-1$ are \texttt{kArms\_dom}. The slot transitions
are the identity $b=a+d$: adding $a$ increases
$q$ by $1$ and leaves $u$ fixed; adding $b$ increases $q$ by $1$ and
$u$ by $d$, which is the displayed $(s+1,\gamma)$ unless $u+d\ge a$, in
which case the offset wraps. (Lean: \texttt{karc\_D1}, \texttt{karc\_div\_mod} in \path{Proofs/Conj3UK\_Arcs.lean};
\texttt{kZA\_eq\_state}, \path{Proofs/Conj3UK\_ArcsG9A.lean};
\texttt{kZA\_yslot\_step}, \path{Proofs/Conj3UK\_ArcsG9.lean}.)
\end{proof}

\begin{lemma}[G9, $x$-slots of $Z_A$]\label{arcsB:lem:G9xA}
Let \eqref{setup:eq:hyp} hold, $j<2k-1$, $l<m$, and let $u+a<n$.
If $Z_A(j,l)(u)\ne Z_A(j,l)(u+a)$, then $x^E_u=0$.
(Lean: \texttt{karc\_G9x}, \path{Proofs/Conj3UK\_ArcsG9.lean}.)
\end{lemma}
\begin{proof}
Write $u=qa+(sd+\gamma)$ as in \eqref{arcsB:eq:state}. If $q$ is even,
then $q$ and $q+1$ have the same half $T$, so the two slots have the
same state and hence the same $Z_A$ value; this contradicts crossing.
Thus $q=2T+1$, and $x^E_u=1$ forces, by \texttt{kxE\_xslot}, the two
conditions $T\ge k$ and $u_0:=sd+\gamma\ge U_0:=2kd-r$. The identity
$U_0=(2k-1)d+m$ then gives $s=2k-1$ and $\gamma\ge m$. The two ends
$u$ and $u+a$ have the states $(T,s,\gamma)$ and $(T+1,s,\gamma)$ with
$s=2k-1$ and $\gamma\ge m$; neither is in $Z_A$ by
\texttt{k\_kinZA\_false\_top}, so both $Z_A$-values are $0$, contradicting
crossing. Hence $x^E_u=0$. The formal proof is \texttt{karc\_G9x\_slot}; the
intermediate statements are \texttt{kxE\_xslot}, \texttt{k\_U0\_eq},
\texttt{k\_U0\_le\_iff} and \texttt{k\_kinZA\_false\_top}.
\end{proof}

\begin{lemma}[G9, $y$-slots of $Z_A$]\label{arcsB:lem:G9yA}
Let $j<2k-1$, $l<m$, $u+b<n$, and put
$w=A(2k-1,j,l)$. If $Z_A(j,l)(u)\ne Z_A(j,l)(u+b)$, then
\[
y^E_u=1\quad\Longleftrightarrow\quad u=w\ \text{or}\ u=w+a .
\]
(Lean: \texttt{karc\_G9y}, \path{Proofs/Conj3UK\_ArcsG9y.lean}.)
\end{lemma}
\begin{proof}
If the $y$-slot wraps, that is $u\bmod a+d\ge a$, then the two ends
have the same $Z_A$ value: this is
\texttt{karc\_G9y\_wrap}, proved from the two wrap identities
\texttt{k\_wrap\_A\_equiv} and \texttt{k\_wrap\_B\_equiv}. Hence a
crossing $y$-slot is non-wrap. Write its source state as
$(2T+e,s,\gamma)$ with $e\in\{0,1\}$ and $(s+1)d+\gamma<a$. The crossing
condition says $Z_A(T,s,\gamma)$ and $Z_A(T+e,s+1,\gamma)$ differ. Substituting
into the arms form gives a short list of possible states:
\texttt{kyFam\_of\_cross} (from the case lemmas
\texttt{kyFam\_I\_e0\_cl}, \texttt{kyFam\_I\_e1\_cl},
\texttt{kyFam\_II\_e0\_cl}, \texttt{kyFam\_II\_e1\_cl} and the
corresponding high-arm versions), collected in \texttt{kyFam}. Evaluating
$y^E$ on this list, the coordinate criteria \texttt{kyE\_crit\_J},
\texttt{kyE\_crit\_D2k}, \texttt{kyE\_crit\_D2k1} and
\texttt{kyE\_crit\_R} leave exactly the two states
$(e,T,s,\gamma)=(1,k-1,j,l)$ and $(0,k,j,l)$, which are the states of
$w$ and $w+a$ by \texttt{kZA\_bot\_repr}. The lemmas
\texttt{kyE\_famI1}, \texttt{kyE\_famI3}, \texttt{kyE\_famI4},
\texttt{kyE\_famI5}, \texttt{kyE\_famII1}, \texttt{kyE\_famII2},
\texttt{kyE\_famII4}, \texttt{kyE\_famII5}, with
\texttt{kI4\_k2\_not\_cross} for the exceptional $k=2$ family,
give $0$ on all other states; the two surviving values are
\texttt{kyE\_bottom\_w} and \texttt{kyE\_bottom\_wa}. This is
packaged in \texttt{kyE\_cross\_zero} and \texttt{karc\_G9y}.
\end{proof}

\subsubsection{G10: crossing cells of $Z_A$}
\label{arcsB:ss:G10A}

Let $w=A(2k-1,j,l)$ be a bottom $A$-cell, so $j<2k-1$ and $l<m$.
A cell $(T,J,L)$ of either type \emph{crosses} $Z_A(j,l)$ if its
four-slot disjunction holds. The four vertices of an $A$-cell have
block states
\begin{equation}\label{arcsB:eq:Afour}
(T,J,L),\quad (T+1,J,L),\quad (T+1,J+1,L),\quad (T+2,J+1,L),
\end{equation}
all with the same layer $L$; for a $B$-cell they have states
\begin{equation}\label{arcsB:eq:Bfour}
(4k-1-T,\;2k-2-J,\;m-1-L),\quad
(4k-T,\;2k-2-J,\;m-1-L),
\end{equation}
\[
(4k-T,\;2k-1-J,\;m-1-L),\quad
(4k+1-T,\;2k-1-J,\;m-1-L).
\]
Both displays follow from $b=a+d$ and
$C_0-(Ta+Jd+L)=(4k-1-T)a+(2k-2-J)d+(m-1-L)$, and require the
cell bounds $1\le T\le2k-1$, $J<T$, $L<m$; the formal statements are
\texttt{kcellA\_repr} and \texttt{kcellB\_repr}
(\path{Proofs/Conj3UK\_ArcsG10b.lean}), with the mirror identity
\texttt{kcellAB\_sum}.

For the four predicates in \eqref{arcsB:eq:Afour} and
\eqref{arcsB:eq:Bfour} the layer is fixed, and the membership test
reduces to a predicate $P(T,s)$ in two variables. Write
\begin{align*}
\mathcal I_j(T,s)&:\quad k-1-j\le T\le k+1+j,\quad s\le kG_1(j,T),\\
\mathcal{II}_j(T,s)&:\quad j-(k-1)+1\le T\le2k-1-\bigl(j-(k-1)\bigr),\quad
kG_3(j,T)\le s\le2k-1 ,
\end{align*}
where $kG_1(j,T)=T-(k-1-j)-\mathbf 1_{T\ge k}$ and
$kG_3(j,T)=T+(j-(k-1))+\mathbf 1_{T<k}$. Thus $\mathcal I_j$ is the
$\gamma=l$ arm of case I ($j\le k-2$) and $\mathcal{II}_j$ is the $\gamma=l$ arm
of case II ($j\ge k-1$); compare the arms $\mathrm{Arm}_{I}^{c=l}$ and $\mathrm{Arm}_{II}^{c=l}$ of Section~\ref{arcsA:ss:arcs}.
Let $\mathrm{Cross}(P;q,s)$ denote the fourfold disjunction
\[
\neg(P(q/2,s)\leftrightarrow P((q+1)/2,s))\ \vee\
\neg(P((q+1)/2,s)\leftrightarrow P((q+2)/2,s+1))\ \vee
\]
\[
\neg(P((q+1)/2,s+1)\leftrightarrow P((q+2)/2,s+1))\ \vee\
\neg(P(q/2,s)\leftrightarrow P((q+1)/2,s+1)).
\]
(Lean: \texttt{kAI}, \texttt{kAII}, \texttt{kCrossP}.)
For an $A$-cell of layer $L< m$ one has $\mathcal I_j$ or
$\mathcal{II}_j$ according to the two cases, and
$\mathrm{Cross}$ is exactly the crossing condition; this is
\texttt{kcross\_of\_vert} followed by \texttt{kinZA\_cl\_I},
\texttt{kinZA\_cl\_II} and \texttt{kCrossP\_cl}. For a $B$-cell the
same machinery applies at the base $(4k-1-T,2k-2-J)$ of
\eqref{arcsB:eq:Bfour} and yields the predicate
$\mathrm{Cross}$ at $4k-1-T$. The four combinatorial lemmas
below are statements about these explicit predicates; each is
proved by splitting $T$ into its parity and unwinding the inequalities
in the arms, after which \texttt{omega} closes the linear arithmetic.

\begin{lemma}[G10 core, same side, case I]\label{arcsB:lem:G10AI}
Let $2\le k$, $j\le k-2$, $1\le T\le2k-1$, $J<T$, and suppose
$\mathrm{Cross}(\mathcal I_j;T,J)$ and $(T,J)\ne(2k-1,j)$. Then
$j<J+(2k-1)-T$. (Lean: \texttt{kG10A\_I},
\path{Proofs/Conj3UK\_ArcsG10.lean}.)
\end{lemma}
\begin{proof}
Write $T=2u$ or $T=2u+1$. Then the four involved halves are
$(u,u,u+1)$ or $(u,u+1,u+1)$. After substituting the definition of
$\mathcal I_j$, the crossing disjunction is a Boolean combination of
linear inequalities in $u$, $J$, $j$ and $k$; the exclusion of
$(T,J)=(2k-1,j)$ removes the one configuration in which the upper
bound $J\le j$ is compatible with $J+(2k-1)-T\le j$. Both parity
branches are discharged by linear arithmetic. (Lean: the proof
unfolds \texttt{kCrossP} and \texttt{kAI} and calls \texttt{omega}.)
\end{proof}

\begin{lemma}[G10 core, same side, case II]\label{arcsB:lem:G10AII}
Let $2\le k$, $k-1\le j<2k-1$, $1\le T\le2k-1$, $J<T$, and suppose
$\mathrm{Cross}(\mathcal{II}_j;T,J)$ and $(T,J)\ne(2k-1,j)$. Then
$j<J+(2k-1)-T$. (Lean: \texttt{kG10A\_II},
\path{Proofs/Conj3UK\_ArcsG10.lean}.)
\end{lemma}
\begin{proof}
The same parity split as in Lemma~\ref{arcsB:lem:G10AI}, now with
$\mathcal{II}_j$; the function $kG_3$ has its only plateau between $T=k-1$ and $T=k$ ($kG_3(j,k-1)=kG_3(j,k)=j+1$), and the linear arithmetic again leaves only the excluded
bottom cell compatible with $J+(2k-1)-T\le j$. (Lean: the proof
unfolds \texttt{kCrossP} and \texttt{kAII} and calls \texttt{omega}.)
\end{proof}

\begin{lemma}[G10 core, opposite side, case I]\label{arcsB:lem:G10BI}
Let $2\le k$, $j\le k-2$, $1\le T\le2k-1$, $J<T$, and suppose
$\mathrm{Cross}(\mathcal I_j;4k-1-T,\,2k-2-J)$. Then
$j<J+(2k-1)-T$. (Lean: \texttt{kG10B\_I},
\path{Proofs/Conj3UK\_ArcsG10.lean}.)
\end{lemma}
\begin{proof}
The reflected base has four halves $(2k-u-1,2k-u,2k-u)$ when
$T=2u$, and $(2k-1-u,2k-1-u,2k-u)$ when $T=2u+1$. Substituting
these into $\mathcal I_j$ and unfolding the crossing disjunction
leaves a linear problem; no solution satisfies
$J+(2k-1)-T\le j$. (Lean: \texttt{omega} on each parity branch.)
\end{proof}

\begin{lemma}[G10 core, opposite side, case II]\label{arcsB:lem:G10BII}
Let $2\le k$, $k-1\le j<2k-1$, $1\le T\le2k-1$, $J<T$, suppose
$\mathrm{Cross}(\mathcal{II}_j;4k-1-T,\,2k-2-J)$, and assume
$J+(2k-1)-T\le j$. Then
\[
\bigl(J\le2k-3-j\le J+(2k-1)-T\bigr)\ \vee\
\bigl(J\le2k-2-j\le J+(2k-1)-T\bigr).
\]
(Lean: \texttt{kG10B\_II}, \path{Proofs/Conj3UK\_ArcsG10.lean}.)
\end{lemma}
\begin{proof}
As in Lemma~\ref{arcsB:lem:G10BI}, split on the parity of $T$ and
unfold $\mathcal{II}_j$ and the crossing pattern at the reflected
base. Under the bound $\sigma:=J+(2k-1)-T\le j$ the linear
constraints force one of the two intervals
$J\le 2k-3-j\le\sigma$ or $J\le2k-2-j\le\sigma$; this is the whole
content of the conclusion. The kernel proof unfolds \texttt{kCrossP}
and \texttt{kAII} and closes both parity branches by \texttt{omega},
with an increased heartbeat allowance on the odd branch.
\end{proof}

\begin{lemma}[G10, $A$-cells crossing $Z_A$]\label{arcsB:lem:G10Ac}
Let $j<2k-1$, $l<m$, let $1\le T\le2k-1$, $J<T$, $L<m$, and let
$A(T,J,L)$ cross $Z_A(j,l)$, other than the bottom cell
$(T,J,L)=(2k-1,j,l)$. Then
\[
L=l\quad\text{and}\quad j<J+(2k-1)-T .
\]
(Lean: \texttt{karc\_G10A},
\path{Proofs/Conj3UK\_ArcsG10b.lean}.)
\end{lemma}
\begin{proof}
The four states \eqref{arcsB:eq:Afour} have $(J+1)d+L<a$ by the
cell bounds, so \texttt{kcross\_of\_vert} gives
$\mathrm{Cross}$ for the predicate $P(T,s)=\mathrm{inZ}_A(j,l;T,s,L)$.
Since $L<m$, \texttt{kinZA\_cl\_I} (case $j\le k-2$) and
\texttt{kinZA\_cl\_II} (case $j\ge k-1$) identify this predicate with
$L=l\wedge\mathcal I_j(T,s)$, respectively
$L=l\wedge\mathcal{II}_j(T,s)$. Applying \texttt{kCrossP\_cl}
removes the common factor $L=l$, and Lemmas~\ref{arcsB:lem:G10AI}
and~\ref{arcsB:lem:G10AII} (case II: \texttt{kG10A\_II})
give the inequality. The excluded triple is precisely the bottom
cell, for which the crossing statement is one of its own $y$-slots.
\end{proof}

\begin{lemma}[G10, $B$-cells crossing $Z_A$]\label{arcsB:lem:G10Bc}
Let $j<2k-1$, $l<m$, $1\le T\le2k-1$, $J<T$, $L<m$, and let
$B(T,J,L)$ cross $Z_A(j,l)$. Assume
$\sigma:=J+(2k-1)-T\le j$. Then
\[
l+L=m-1=d-r-1
\]
and there is a bottom index $J''$ with $J\le J''\le\sigma$ and
$j+J''\in\{2k-3,2k-2\}$.
(Lean: \texttt{karc\_G10B},
\path{Proofs/Conj3UK\_ArcsG10b.lean}.)
\end{lemma}
\begin{proof}
By \eqref{arcsB:eq:Bfour} the layer is $m-1-L< m$, and
\texttt{kcellB\_repr} puts the four vertices in block form with
base $4k-1-T$. The same reduction as in the previous lemma gives
$\mathrm{Cross}$ for the predicate with layer $m-1-L$ and base
$4k-1-T$; \texttt{kinZA\_cl\_I} and \texttt{kinZA\_cl\_II} now
extract the common condition $m-1-L=l$, that is $l+L=m-1$. If
$j\le k-2$, \texttt{kG10B\_I} gives $\sigma>j$, contradicting the
assumption, so case II applies. Lemma~\ref{arcsB:lem:G10BII} gives
one of the two intervals for $J''=2k-3-j$ or $J''=2k-2-j$; taking
that $J''$ proves the claim. Combined with G7
(Section~\ref{setup:ss:roadmap}, \texttt{kG7}), the equality
$l+L=m-1$ and $j+J''\in\{2k-3,2k-2\}$ form precisely the
conflict configuration of a bottom $A$-cell $(j,l)$ and a bottom
$B$-cell $(J'',L)$ carrying defect value $1$.
\end{proof}

\subsubsection{The mirror arc $Z_B$ and transfer of G9 and G10}
\label{arcsB:ss:mirror}

Let $M(v)=n-1-v$ on $\{0,\ldots,n-1\}$. It is an involution and
$|M(u)-M(v)|=|u-v|$, so it sends $a$-edges to $a$-edges and $b$-edges
to $b$-edges. The two indicator functions of $E$ are invariant in the
following precise sense: whenever the displayed slot lies on the board,
\begin{equation}\label{arcsB:eq:mirrorE}
x^E_{n-1-a-v}=x^E_v\quad(v+a<n),\qquad
y^E_{n-1-b-v}=y^E_v\quad(v+b<n).
\end{equation}
(Lean: \texttt{kxE\_mirror}, \texttt{kyE\_mirror},
\path{Proofs/Conj3UK\_Mirror.lean}.) In the first identity the
argument is $n-1-a-v=M(v+a)$, so $M$ reverses the $a$-slot $(v,v+a)$;
in the second it is $M(v+b)$, so $M$ reverses the $b$-slot. The proof
compares the three regions (J), (D), (R) of Lemma~\ref{setup:lem:Etable}.
In region (J) it uses the parity identity
$\lfloor(v+a)/a\rfloor=\lfloor v/a\rfloor+1$; in region (R) the
same identity applied to the reflected vertex; and in the middle
region the involutions $i\mapsto U_0-1-i$ on $[0,U_0)$ (for $x^E$) and
$i\mapsto (2k-1)d-r-1-i$ on $[0,(2k-1)d-r)$ (for $y^E$), where
$U_0=2kd-r=(2k-1)d+m$. On the $D$-rows the identities reduce to
\begin{align*}
\bigl(i/d+1\le2k-1\wedge m\le i\bmod d\bigr)
&\Longleftrightarrow
\bigl(i'/d+1\le2k-1\wedge m\le i'\bmod d\bigr),\\
\texttt{kxD\_sym:}\quad & i'=U_0-1-i,
\end{align*}
and its $y$-analogue \texttt{kyD\_sym}: for $0\le i<(2k-1)d-r$,
\[
(i/d+1\le2k-1\wedge i\bmod d<m)\Longleftrightarrow(i'/d+1\le2k-1\wedge i'\bmod d<m),
\qquad i'=(2k-1)d-r-1-i .
\]
These are \texttt{kxD\_sym} and
\texttt{kyD\_sym}; the six cases distinguished by the regions of $v$
and its image are \texttt{kxE\_mirror\_low},
\texttt{kxE\_mirror\_top}, \texttt{kxE\_mirror\_D} and the three
$y$-versions, assembled into \texttt{kxE\_mirror} and
\texttt{kyE\_mirror}.

For $j<2k-1$ and $l<m$ put
\begin{equation}\label{arcsB:eq:ZB}
Z_B(j,l)(v)=Z_A(j,l)\bigl(n-1-v\bigr)\qquad(v<n)
\end{equation}
(Lean: \texttt{kZB}, \path{Proofs/Conj3UK\_ArcsB.lean}). By
\eqref{arcsB:eq:mirrorE}, the image of an $E$-edge crossing $Z_B$ is an
$E$-edge crossing $Z_A$, and conversely; this is the reason G9 and G10
transfer verbatim, with the roles of $A$ and $B$ cells interchanged.
We also record the cell mirror identity
\begin{equation}\label{arcsB:eq:cellmirror}
A(T,J,L)+B(T,J,L)+a+b=n-1
\end{equation}
for $1\le T\le2k-1$, $J<T$, $L<m$; hence
$M(A(T,J,L)+a+b)=B(T,J,L)$ and the bottom $B$-cell of $Z_B(j,l)$ is
$B(2k-1,j,l)$. (Lean: \texttt{kcellAB\_sum}.)

\begin{lemma}[G9 for $Z_B$]\label{arcsB:lem:G9B}
Let $j<2k-1$, $l<m$, and put $w_B=B(2k-1,j,l)$.
\begin{enumerate}
\item[(x)] If $u+a<n$ and $Z_B(j,l)(u)\ne Z_B(j,l)(u+a)$, then
$x^E_u=0$.
\item[(y)] If $u+b<n$ and $Z_B(j,l)(u)\ne Z_B(j,l)(u+b)$, then
$y^E_u=1$ exactly for $u=w_B$ or $u=w_B+a$.
\end{enumerate}
(Lean: \texttt{karcB\_G9x}, \texttt{karcB\_G9y},
\path{Proofs/Conj3UK\_ArcsB.lean}.)
\end{lemma}
\begin{proof}
For (x), the identities
$M(u)=M(u+a)+a$ and $M(u+a)=M(u)-a$ reverse the slot:
the crossing hypothesis becomes a crossing of the $a$-slot at
$M(u+a)$ for $Z_A$. Lemma~\ref{arcsB:lem:G9xA} gives
$x^E_{M(u+a)}=0$, and \eqref{arcsB:eq:mirrorE} transports this to
$x^E_u=0$. In the formal proof the same two equalities are written
out as arithmetic identities and fed to \texttt{karc\_G9x}; then
\texttt{kxE\_mirror} converts the conclusion.

For (y), $M(u)=M(u+b)+b$ reverses the $b$-slot, and
Lemma~\ref{arcsB:lem:G9yA} gives
\[
y^E_{M(u+b)}=1\Longleftrightarrow
M(u+b)=w\ \text{or}\ M(u+b)=w+a,
\]
where $w=A(2k-1,j,l)$. By \eqref{arcsB:eq:mirrorE} the left side is
$y^E_u$. Using \eqref{arcsB:eq:cellmirror} at the bottom row, the two
right-hand equalities are $u=w_B+a$ and $u=w_B$, respectively; the
formal proof uses \texttt{kcellAB\_sum} and arithmetic. The two
directions are \texttt{karcB\_G9y}.
\end{proof}

The crossing predicate is transferred by the following helper. If
$v+v'+a+b=n-1$, then $M$ maps the $4$-cycle based at $v$ onto the
$4$-cycle based at $v'$, reversing the order of its four edges. Hence
a crossing $4$-cycle for $Z_B$ at $v$ is a crossing $4$-cycle for
$Z_A$ at $v'$, and conversely (by symmetry: $M$ is an involution and $Z_B=Z_A\circ M$). (Lean: \texttt{kCross4V\_mirror} for the forward direction.)

\begin{lemma}[G10 for $Z_B$, same side]\label{arcsB:lem:G10Bsame}
Let $j<2k-1$, $l<m$, $1\le T\le2k-1$, $J<T$, $L<m$. If $B(T,J,L)$
crosses $Z_B(j,l)$ and $(T,J,L)\ne(2k-1,j,l)$, then
$L=l$ and $j<J+(2k-1)-T$. (Lean: \texttt{karcB\_G10\_same},
\path{Proofs/Conj3UK\_ArcsB.lean}.)
\end{lemma}
\begin{proof}
By \eqref{arcsB:eq:cellmirror}, the vertex $v'=A(T,J,L)$ satisfies
$v'+B(T,J,L)+a+b=n-1$. The helper \texttt{kCross4V\_mirror} gives a
crossing $A$-cell for $Z_A(j,l)$; Lemma~\ref{arcsB:lem:G10Ac}
applies directly and gives the displayed conclusion.
\end{proof}

\begin{lemma}[G10 for $Z_B$, opposite side]\label{arcsB:lem:G10Bopp}
Let $j<2k-1$, $l<m$, $1\le T\le2k-1$, $J<T$, $L<m$. If $A(T,J,L)$
crosses $Z_B(j,l)$ and $J+(2k-1)-T\le j$, then $l+L=m-1$ and there
is $J''$ with $J\le J''\le J+(2k-1)-T$ and
$j+J''\in\{2k-3,2k-2\}$. (Lean: \texttt{karcB\_G10\_opp},
\path{Proofs/Conj3UK\_ArcsB.lean}.)
\end{lemma}
\begin{proof}
Now \eqref{arcsB:eq:cellmirror} with the $A$-cell
$v=A(T,J,L)$ gives a crossing $B$-cell
$B(T,J,L)$ for $Z_A(j,l)$ via \texttt{kCross4V\_mirror}.
Lemma~\ref{arcsB:lem:G10Bc} gives the same layer equation and the
same interval for $J''$; neither the layer nor the interval depends
on which side carries the crossing cell. This is the theorem
\texttt{karcB\_G10\_opp}; it is the input, together with
Lemma~\ref{arcsB:lem:G10Bsame}, to the closure argument of
Section~\ref{close:sec}.
\end{proof}

\subsection{Closed arcs and the end of the proof}\label{close:sec}

We keep the standing hypotheses \eqref{setup:eq:hyp} and write
$a=(2k-1)d+r$, $b=2kd+r$, $n=4kb-d$, $m=d-r$. Let $F$ be a $2$-factor
of $\Pi(a,b,n)$ with defect sequence $\kappa$ satisfying the bits
relations \eqref{setup:eq:bitsx}--\eqref{setup:eq:bitsy}; in Lean this is
\texttt{IsKBits}\ $k\,d\,r\,F\,\kappa$. The cell sign rule (G5) is the
predicate \texttt{kG5Prop}
(\path{Proofs/Conj3UK\_Close.lean}). Recall from
Section~\ref{setup:ss:cells} the cells $A(t,j,l)$, $B(t,j,l)$ and the
sign $\varepsilon(t)$, and from Section~\ref{setup:ss:roadmap} the cell
sign rule (G5), the up-closure (G6), the conflict rule (G7) and the arc
rules (G9), (G10). All vertices below are written as natural numbers
below $n$; a pair $\{u,v\}$ with $|u-v|=a$ or $|u-v|=b$ is an
\emph{$x$-slot} or a \emph{$y$-slot}, respectively.

\subsubsection{Closing a vertex set from its crossing slots}\label{close:ss:slots}

Let $Z\colon\{0,\ldots,n-1\}\to\{0,1\}$ and let $S_Z=\{v:Z(v)=1\}$.
An $x$-slot $(p,p+a)$ \emph{crosses} $Z$ if $Z(p)\ne Z(p+a)$; a
$y$-slot $(p,p+b)$ crosses $Z$ if $Z(p)\ne Z(p+b)$.

\begin{lemma}[Closure from slots]\label{close:lem:slots}
(\texttt{kclosed\_of\_slots}, \path{Proofs/Conj3UK\_Close.lean})
Assume $F\subseteq E(\Pi(a,b,n))$, and assume that every crossing slot
carries no $F$-edge:
\[
\mathrm{indA}\,F\,a\,p=0\quad(p+a<n,\ Z(p)\ne Z(p+a)),\qquad
\mathrm{indB}\,F\,b\,p=0\quad(p+b<n,\ Z(p)\ne Z(p+b)).
\]
If $u\in S_Z$ and $uv\in F$, then $v\in S_Z$.
\end{lemma}
\begin{proof}
By \texttt{piGraph\_diff\_of\_mem}
(\path{Proofs/Leaper\_Bridge.lean}) an edge of $\Pi(a,b,n)$ has endpoint
difference $\pm a$ or $\pm b$. Suppose for instance $v=u+a$. Then
$\mathrm{indA}\,F\,a\,u=1$ by \texttt{indA\_eq\_one\_iff}, since
$u+a<n$. If $Z(u)\ne Z(v)$ the first slot hypothesis gives
$\mathrm{indA}\,F\,a\,u=0$, a contradiction. The cases
$u=v+a$, $v=u+b$, $u=v+b$ are identical, using respectively
$u$ or $v$ as the slot source and \texttt{indB\_eq\_one\_iff} in the
$b$-cases.
\end{proof}

\subsubsection{Crossing cells and up-closure}\label{close:ss:setuparcs}

For $j<2k-1$ and $l<m$ let $Z_A=Z_A(j,l)$ be the arc indicator
\texttt{kZA} determined by the arms of Section~\ref{arcs:sec}, and let
$Z_B=Z_B(j,l)$ be its mirror $v\mapsto n-1-v$
(\texttt{kZB}, \path{Proofs/Conj3UK\_ArcsB.lean}). Put
$w_A=A(2k-1,j,l)$ and $w_B=B(2k-1,j,l)$. A cell with lower-left vertex
$v$ \emph{crosses} $Z$ when one of the four slots of its $4$-cycle
crosses $Z$; formally \texttt{kCross4V} is the disjunction of
\[
Z(v)\ne Z(v+a),\quad Z(v+a)\ne Z(v+a+b),\quad
Z(v+b)\ne Z(v+a+b),\quad Z(v)\ne Z(v+b).
\]
The arc $Z_A$ is defined by an arm predicate \texttt{kArms} and the
membership test \texttt{kinZA}; \texttt{kinZA\_iff\_lit} gives the
explicit arm description in block coordinates, and $Z_A$ is the
corresponding $0$-$1$ indicator \texttt{kZA}. We use three inputs,
all proved in Sections~\ref{arcs:sec} and~\ref{flow:sec}.

\begin{enumerate}
\item[(G9)] \texttt{karc\_G9x}: a crossing $x$-slot has $x^E_p=0$.
\texttt{karc\_G9y}: a crossing $y$-slot has $y^E_p=1$ only for
$p=w_A$ or $p=w_A+a$. The two $x$-slots of the cell $w_A$ itself,
$(w_A,w_A+a)$ and $(w_A+b,w_A+a+b)$, do not cross
(\texttt{karc\_own\_x\_A}); the $B$-versions are
\texttt{karcB\_G9x}, \texttt{karcB\_G9y}, \texttt{karcB\_own\_x}.
\item[(G10)] \texttt{karc\_G10A}: if $A(T,J,L)$ crosses $Z_A$ and
$(T,J,L)\ne(2k-1,j,l)$, then $L=l$ and $j<J+(2k-1)-T$.
\texttt{karc\_G10B}: if $B(T,J,L)$ crosses $Z_A$ and
$J+(2k-1)-T\le j$, then $l+L=m-1$ and there exists
$J'\in\{2k-3-j,\,2k-2-j\}$ with $J\le J'\le J+(2k-1)-T$. The mirrored
statements for $Z_B$ are \texttt{karcB\_G10\_same} and
\texttt{karcB\_G10\_opp}.
\item[(G5)-(G7)] \texttt{kG5Prop}: $\kappa$ vanishes off cells and
equals $0$ or $\varepsilon(t)$ on a cell of row $t$;
\texttt{kG6\_A}, \texttt{kG6\_B}: G6 sends a nonzero value at
$(t,J,L)$ to $\varepsilon(t+1)$ at $(t+1,J,L)$ and $(t+1,J+1,L)$;
\texttt{kG7}: G7 forbids $\kappa=1$ simultaneously at
$A(2k-1,j_0,l_0)$ and $B(2k-1,j_1,l_1)$ when $l_0+l_1=m-1$ and
$j_0+j_1\in\{2k-3,2k-2\}$.
\end{enumerate}

Lemma~\ref{arcsA:lem:up} (up-closure to the bottom row) is the form of
(G6) used below; its Lean statements are \texttt{kup\_A} and
\texttt{kup\_B}. We refer to it as Lemma~\ref{arcsA:lem:up}.

\subsubsection{Only the chosen bottom cell has nonzero defect}\label{close:ss:only}

Fix $j<2k-1$, $l<m$ and assume
\begin{equation}\label{close:eq:max}
\kappa_{A(2k-1,j,l)}=1,\qquad
\kappa_{A(2k-1,J,L)}=\kappa_{B(2k-1,J,L)}=0
\quad\text{for }J>j,\ L<m .
\end{equation}
This is the maximal-index choice made in the roadmap (G11).

\begin{lemma}[The crossing cells of $Z_A(j,l)$]\label{close:lem:onlyA}
(\texttt{konlyA\_same}, \texttt{konlyA\_opp}, \texttt{kzeroA})
Assume \eqref{close:eq:max}.
\begin{enumerate}
\item[(i)] If $A(T,J,L)$ crosses $Z_A(j,l)$ and
$\kappa_{A(T,J,L)}\ne0$, then $(T,J,L)=(2k-1,j,l)$.
\item[(ii)] If $B(T,J,L)$ crosses $Z_A(j,l)$, then $\kappa_{B(T,J,L)}=0$.
\item[(iii)] If $p<n$ and the $4$-cycle with lower-left vertex $p$ crosses $Z_A(j,l)$ (that is, \texttt{kCross4V} holds at $p$), then either $p=A(2k-1,j,l)$ or $\kappa_p=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) By G5 the nonzero value is $\varepsilon(T)$. If $(T,J,L)$ is not
the chosen cell, \texttt{karc\_G10A} gives $L=l$ and
$\sigma=J+(2k-1)-T>j$; Lemma~\ref{arcsA:lem:up} puts $\kappa=1$ at
$A(2k-1,\sigma,l)$, contradicting \eqref{close:eq:max}.

(ii) By G5 the value is $0$ or $\varepsilon(T)$. Assume it is nonzero.
If $\sigma=J+(2k-1)-T>j$, Lemma~\ref{arcsA:lem:up} (B form) contradicts
\eqref{close:eq:max}. Otherwise $\sigma\le j$; \texttt{karc\_G10B}
gives $l+L=m-1$ and $J'\in\{2k-3-j,2k-2-j\}$ with
$J\le J'\le\sigma$. Lemma~\ref{arcsA:lem:up} gives
$\kappa_{B(2k-1,J',L)}=1$, and $J'+j\in\{2k-3,2k-2\}$, so G7
(\texttt{kG7}) contradicts $\kappa_{A(2k-1,j,l)}=1$.

(iii) An $A$-cell is settled by (i); a $B$-cell by (ii); a vertex on no
cell has $\kappa=0$ by G5. This is \texttt{kzeroA}, which packages the
three cases.
\end{proof}

The same statement for $Z_B(j,l)$, with $A$ and $B$ exchanged and
$w_B$ in place of $w_A$, is \texttt{konlyB\_same},
\texttt{konlyB\_opp} and \texttt{kzeroB}. It uses
\texttt{karcB\_G10\_same}, \texttt{karcB\_G10\_opp} and the same G7.

\subsubsection{Slots crossing an arc carry no $F$-edge}\label{close:ss:slot}

\begin{lemma}[$x$-slots of $Z_A$]\label{close:lem:slotAx}
(\texttt{kslotA\_x}) Under \eqref{close:eq:max}, if $p+a<n$ and
$Z_A(p)\ne Z_A(p+a)$, then $\mathrm{indA}\,F\,a\,p=0$.
\end{lemma}
\begin{proof}
The $x$-bits equation \eqref{setup:eq:bitsx} reads
\[
\mathrm{indA}\,F\,a\,p=x^E_p+\kappa_{p-b}+\kappa_p
\]
(with a lag term omitted when its index is negative). G9 gives
$x^E_p=0$. The lower endpoint $p$ is the lower-left vertex of a
crossing $4$-cycle, namely the one whose first slot $(p,p+a)$ crosses
$Z_A$. If $p\ge b$, the same holds for $p-b$: the $4$-cycle with
lower-left vertex $v=p-b$ crosses $Z_A$ through its third slot
$(v+b,v+a+b)=(p,p+a)$. Thus each of $p$ and of $p-b$ (when $p\ge b$)
satisfies the hypothesis of Lemma~\ref{close:lem:onlyA}(iii), so its
$\kappa$ is $0$, unless it is $w_A$. If $p=w_A$ then $(p,p+a)$ is an own slot of $w_A$, which does
not cross by \texttt{karc\_own\_x\_A}; if $p-b=w_A$ then $p=w_A+b$ and
$(w_A+b,w_A+a+b)$ is the other own $x$-slot, also noncrossing. Hence
both defect terms are $0$ and the indicator is $0$.
\end{proof}

\begin{lemma}[$y$-slots of $Z_A$]\label{close:lem:slotAy}
(\texttt{kslotA\_y}) Under \eqref{close:eq:max}, if $p+b<n$ and
$Z_A(p)\ne Z_A(p+b)$, then $\mathrm{indB}\,F\,b\,p=0$.
\end{lemma}
\begin{proof}
The $y$-bits equation \eqref{setup:eq:bitsy} reads
$\mathrm{indB}\,F\,b\,p=y^E_p-\kappa_{p-a}-\kappa_p$. By
\texttt{karc\_G9y}, $y^E_p=1$ exactly for $p=w_A$ or $p=w_A+a$, and
$0$ otherwise. At $p=w_A$, $\kappa_p=1$ and
$\kappa_{p-a}=0$ (the $4$-cycle with lower-left vertex $w_A-a$ crosses $Z_A$ through its slot $(w_A,w_A+b)$, so Lemma~\ref{close:lem:onlyA}(iii) gives $\kappa_{w_A-a}=0$ since $w_A-a\ne w_A$). At $p=w_A+a$, we have $p-a=w_A$, so $\kappa_{p-a}=1$.
The $4$-cycle based at $w_A+a\ne w_A$ crosses $Z_A$ through
$(w_A+a,w_A+a+b)$, so Lemma~\ref{close:lem:onlyA}(iii) gives
$\kappa_{w_A+a}=0$. In all other
cases Lemma~\ref{close:lem:onlyA}(iii) makes both defect terms $0$. An
indicator is $0$ or $1$ (\texttt{indB\_le\_one}); substitution gives
$1-0-1=0$ at $p=w_A$, $1-1-0=0$ at $p=w_A+a$, and $0$ elsewhere.
\end{proof}

For $Z_B$ the same two conclusions are \texttt{kslotB\_x} and
\texttt{kslotB\_y}, proved in \path{Proofs/Conj3UK\_CloseB.lean} with
\texttt{karcB\_G9x}, \texttt{karcB\_G9y}, \texttt{karcB\_own\_x} and
the $B$-side form of Lemma~\ref{close:lem:onlyA}. Note that the
$y$-slots of $Z_B$ have $y^E=1$ at $w_B$ and $w_B+a$, exactly as for
$Z_A$; the two cells have the same pattern $(x^E,y^E)=(0,1)$ by
Lemma~\ref{setup:lem:cells}(b).

\begin{theorem}[G11, $A$ side]\label{close:thm:g11a}
(\texttt{kG11\_A}) Let $F$ be a $2$-factor of $\Pi(a,b,n)$ with defect
sequence $\kappa$, let \eqref{close:eq:max} hold, and let
$F\subseteq E(\Pi(a,b,n))$. If $u\in S_{Z_A}$ and $uv\in F$,
then $v\in S_{Z_A}$.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{close:lem:slots} to $Z=Z_A$; its hypotheses are
Lemmas~\ref{close:lem:slotAx} and~\ref{close:lem:slotAy}. The
subgraph hypothesis is included explicitly because it is needed by
\texttt{kclosed\_of\_slots}; a tour satisfies it by
\texttt{tour\_subset\_edgeFinset}.
\end{proof}

\begin{theorem}[G11, $B$ side]\label{close:thm:g11b}
(\texttt{kG11\_B}) Under the mirrored hypothesis
$\kappa_{B(2k-1,j,l)}=1$ and
$\kappa_{A(2k-1,J,L)}=\kappa_{B(2k-1,J,L)}=0$ for $J>j$,
the set $S_{Z_B(j,l)}$ is closed in $F$.
\end{theorem}
\begin{proof}
The mirror $M(v)=n-1-v$ maps $Z_A$ to $Z_B$ (definition of
\texttt{kZB}); by \texttt{kcellAB\_sum}, $A(T,J,L)+B(T,J,L)+a+b=n-1$,
so $M$ sends the $4$-cycle at $A(T,J,L)$ onto the $4$-cycle at
$B(T,J,L)$ and their lower-left vertices satisfy $v'=C_0-v$; hence
\texttt{kCross4V\_mirror} transfers crossing, and G9 and G10 transfer
as well. The slot statements are \texttt{kslotB\_x},
\texttt{kslotB\_y}, and the final assembly is again
\texttt{kclosed\_of\_slots}.
\end{proof}

\subsubsection{The defect of a tour vanishes}\label{close:ss:g12}

\begin{lemma}[A nonzero defect reaches the bottom row]\label{close:lem:bot}
(\texttt{kbot\_of\_ne}) Let \eqref{setup:eq:hyp} hold and let $v<n$
have $\kappa_v\ne0$. Then some $J<2k-1$ and $L<m$ satisfy
$\kappa_{A(2k-1,J,L)}=1$ or $\kappa_{B(2k-1,J,L)}=1$.
\end{lemma}
\begin{proof}
By G5, $v$ lies on a cell. If $v=A(T,J,L)$, then
$\kappa_v=\varepsilon(T)$ and Lemma~\ref{arcsA:lem:up} applied with
$J'=J$ gives $\kappa_{A(2k-1,J,L)}=1$. The $B$ case uses
\texttt{kup\_B}.
\end{proof}

\begin{lemma}[G12: the defect sequence of a tour vanishes]\label{close:lem:kkzero}
(\texttt{kk\_zero\_of\_tourK}) Under \eqref{setup:eq:hyp}, if $F$ is a
tour of $\Pi(a,b,n)$, then $\kappa_v=0$ for every $v<n$.
\end{lemma}
\begin{proof}
Suppose $\kappa_v\ne0$ for some $v<n$. By
Lemma~\ref{close:lem:bot} some bottom cell at index
$J_0<2k-1$ has $\kappa=1$. Choose $i\ge0$ least such that some
$L<m$ has $\kappa=1$ at bottom index $j=2k-2-i$ on one of the two
sides (formally by \texttt{Nat.find}); then $j<2k-1$ and no bottom
cell with index $>j$ has $\kappa=1$, which is the maximality hypothesis
\eqref{close:eq:max} or its $B$ form.

The arc estimate \texttt{karc\_P} gives a vertex $v_1<n$ with
$Z_A(j,l)=1$ (if the chosen cell is $A(2k-1,j,l)$) or
$Z_B(j,l)=1$ (if it is a $B$ cell) after mirroring, and a vertex
$v_0<n$ with the corresponding indicator $0$. Hence the set $S_Z$ is
nonempty and proper. By Theorems~\ref{close:thm:g11a}
and~\ref{close:thm:g11b} it is closed under the edges of $F$. The
lemma \texttt{not\_closed\_of\_tour}
(\path{Proofs/Leaper\_Bridge.lean}) says a tour has no such set, a
contradiction.
\end{proof}

\begin{lemma}[Indicator table of a tour]\label{close:lem:indt}
(\texttt{kind\_table\_of\_tour}) Under \eqref{setup:eq:hyp}, if $F$ is a
tour, then for every $v$,
\[
\mathrm{indA}\,F\,a\,v=x^E_v,\qquad
\mathrm{indB}\,F\,b\,v=y^E_v .
\]
\end{lemma}
\begin{proof}
For $v<n$, substitute Lemma~\ref{close:lem:kkzero} into
\eqref{setup:eq:bitsx}--\eqref{setup:eq:bitsy}: every lag term is
$\kappa_u$ with $u<n$, hence $0$. For $v\ge n$ both sides vanish; on
the left by \texttt{kindA\_zero\_of\_ge} and
\texttt{kindB\_zero\_of\_ge} (\path{Proofs/Conj3UK\_Bits.lean}), on
the right by \texttt{kxE\_of\_ge} and \texttt{kyE\_of\_ge}
(\path{Proofs/Conj3UK\_Defs.lean}).
\end{proof}

\begin{lemma}[Two tours agree]\label{close:lem:eqtours}
(\texttt{keq\_tours}) Under \eqref{setup:eq:hyp}, any two tours
$F_1,F_2$ of $\Pi(a,b,n)$ are equal.
\end{lemma}
\begin{proof}
For each tour, \texttt{kk\_existsK} supplies a defect sequence
satisfying the $x$-recursion; \texttt{kdefect\_eq},
\texttt{degEqTwo\_of\_tour} and \texttt{tour\_subset\_edgeFinset}
give the bits relations required by Lemma~\ref{close:lem:indt}.
Lemma~\ref{close:lem:indt} uses (G5) only through
Lemma~\ref{close:lem:kkzero}, so the (G5) hypothesis of \texttt{keq\_tours}
is used in \texttt{kk\_zero\_of\_tourK}; with \texttt{kG5\_of\_tab}
it is supplied by Theorem~\ref{close:thm:tight}. Thus both tours have
the indicator table of $E$. Then
\texttt{ksub\_of\_ind} gives $F_1\subseteq F_2$ and, symmetrically,
$F_2\subseteq F_1$. Concretely, an edge of $F_1$ has lower endpoint
$p$ and difference $a$ or $b$; its indicator at $p$ in $F_1$ is $1$,
hence in $F_2$ is $1$, and \texttt{indA\_eq\_one\_iff} or
\texttt{indB\_eq\_one\_iff} puts the edge in $F_2$.
\end{proof}

\subsubsection{The end of the proof}\label{close:ss:final}

\begin{theorem}[Table tightness]\label{close:thm:tight}
(\texttt{kTabTight\_all}) For $k,d,r$ satisfying \eqref{setup:eq:hyp},
the tightness predicate \texttt{kTabTight} of the certificate table
holds (Theorem~\ref{flowC:thm:tightall}).
\end{theorem}
\begin{proof}
This is Theorem~\ref{flowC:thm:tightall}; the split into the five
branch theorems \texttt{kTight\_SBm}, \texttt{kTight\_SAm},
\texttt{kTight\_PBp}, \texttt{kTight\_ApLo} and \texttt{kTight\_ApHi}
is its proof.
\end{proof}

\begin{theorem}[Uniqueness for even $\alpha\ge4$]\label{close:thm:uniqK}
(\texttt{unique\_tour\_K}; this is also
Theorem~\ref{setup:thm:K}) Let $0<a<b<2a$ with $\gcd(a,b)=1$,
let $\alpha=\lfloor b/(b-a)\rfloor$ be even with $\alpha\ge4$, and
suppose $b-a<2\,(a\bmod(b-a))$. Then
$\Pi(a,b,2\alpha b-(b-a))$ has exactly one tour.
\end{theorem}
\begin{proof}
A tour exists by Theorem~\ref{thm-main}(i), that is
\texttt{exists\_tour\_conj3}. For uniqueness one applies
\texttt{unique\_tour\_K\_of\_tight}: it writes $\alpha=2k$, puts
$d=b-a$ and $r=a\bmod d$, obtains
$a=(2k-1)d+r$, $b=2kd+r$, $n=4kb-d$ from \texttt{k\_param\_eq},
transfers coprimality by \texttt{kcop\_rd}, and uses
Theorem~\ref{close:thm:tight} to instantiate the tightness
hypothesis. The resulting statement in $(k,d,r)$ coordinates is
transported back by \texttt{kexists\_rename} and
\texttt{kexistsUnique\_rename}; the uniqueness part inside it is
\texttt{keq\_tours} with (G5) supplied by \texttt{kG5\_of\_tab}.
\end{proof}

\begin{theorem}[Conjecture~3]\label{close:thm:conj3}
(\texttt{unique\_tour\_conj3}) Let $0<a<b<2a$ with $\gcd(a,b)=1$,
let $\alpha=\lfloor b/(b-a)\rfloor$ be even, and suppose
$b-a<2\,(a\bmod(b-a))$. Then $\Pi(a,b,2\alpha b-(b-a))$ has
exactly one tour.
\end{theorem}
\begin{proof}
If $\alpha=2$ this is Theorem~\ref{thm:uniqk1}
(\texttt{unique\_tour\_k1}); otherwise evenness and positivity of
$\alpha$ give $\alpha\ge4$ and Theorem~\ref{close:thm:uniqK}
(\texttt{unique\_tour\_K}) applies. Existence for every even
$\alpha$ is Theorem~\ref{thm-main}(i). These two cases are exactly the
branch \texttt{by\_cases} in \path{Proofs/Conj3\_Unique.lean}.
\end{proof}

The check file \path{Proofs/Check/Conj3\_Unique.lean} records
\texttt{\#print axioms} for \texttt{Leaper.unique\_tour\_conj3} and
\texttt{Leaper.exists\_tour\_conj3}; the kernel output is
\LeaperAxioms{} for both. The modules of this section contain no
\texttt{sorry}, no \texttt{admit}, no custom axiom and no
\texttt{native\_decide}.

\section{Computational checks}\label{sec:comp}

This section records finite computations; none of them is part of
the proofs in Section~\ref{sec:exist}, Section~3 or
Section~\ref{setup:sec}. The script
\texttt{verify\_conj3\_note.py} (attached to the Zenodo record of
this note) was run with a $2.5$ GB memory cap and at idle process
priority; its output is the file \texttt{verify\_conj3\_note.out},
also attached to the Zenodo record. It
implements a complete degree-constraint depth-first enumeration of
all $2$-factors of $\Pi(a,b,n)$ (branching on the $a$- and
$b$-edges at each vertex and pruning when the degree requirement
cannot be met), and counts the connected ones.

\emph{The count $3^m$ (computational observation, not a theorem).}
For $\alpha=2$ one may write $m=d-r$. On the eight admissible pairs
with $d\le7$, i.e.\ $(5,8)$, $(7,11)$, $(8,13)$, $(9,14)$,
$(11,17)$, $(11,18)$, $(12,19)$, $(13,20)$, the enumeration gives
exactly $3^m$ two-factors and exactly one tour in each case:
\[
\begin{array}{c|cccccccc}
(a,b)&(5,8)&(7,11)&(8,13)&(9,14)&(11,17)&(11,18)&(12,19)&(13,20)\\ \hline
m&1&1&2&1&1&3&2&1\\
\#\text{2-factors}&3&3&9&3&3&27&9&3\\
\#\text{tours}&1&1&1&1&1&1&1&1 .
\end{array}
\]
This agrees with the count of admissible switch sets (subsets of
$\mathcal P$ with no two elements differing by $a$ or $b$); it is
recorded only as a computational observation and is not stated as
a theorem. The same script
reproduces the paper's count of $60$ admissible pairs with
$d\le10$, $\alpha\le8$ even, $r>d/2$, $\gcd(a,b)=1$ and $2a>b$.
The enumeration of the five neighbours of Section~\ref{ss:where} is in the
same output file; the defect supports of the tours there were recovered
from the $x$-recursion and checked against the $y$-equation.

\section{Lean formalization}\label{sec:lean}

The formalized results use Lean~4 with Mathlib \cite{lean,mathlib}
in the public repository
\url{https://github.com/wray-lee/oeis-conjectures-lean}.
Repository status: \REPOSTATUS\ The projection graph and the tour
predicate are the definitions \texttt{piGraph} and \texttt{IsTour}
of \path{Proofs/Leaper_Defs.lean}, shared with the earlier notes
\cite{note1,note2}; \path{Proofs/Leaper_Bridge.lean} supplies the
degree equation, the indicator functions \texttt{indA},
\texttt{indB}, the $2$-factor sweep \texttt{sweep\_four}, the
closed-set lemma \texttt{not\_closed\_of\_tour}, and
\texttt{degEqTwo\_of\_tour}, \texttt{tour\_subset\_edgeFinset}.

The four main theorems, taken verbatim from
\path{Proofs/Conj3_Main.lean}, \path{Proofs/Conj3U_Main.lean},
\path{Proofs/Conj3UK_TightAll.lean} and \path{Proofs/Conj3_Unique.lean}
(proof terms omitted), are:
\begin{Verbatim}[fontsize=\scriptsize]
theorem exists_tour_conj3 (a b : ℕ) (hab : a < b) (hb2 : b < 2 * a)
    (hcop : Nat.Coprime a b) (hev : b / (b - a) % 2 = 0) :
    ∃ E : Finset (Sym2 (Fin (2 * (b / (b - a)) * b - (b - a)))),
      IsTour (piGraph a b (2 * (b / (b - a)) * b - (b - a))) E
\end{Verbatim}
\begin{Verbatim}[fontsize=\scriptsize]
theorem unique_tour_k1 (a b : ℕ) (hab : a < b) (hb2 : b < 2 * a)
    (hcop : Nat.Coprime a b) (hev : b / (b - a) % 2 = 0)
    (hr : b - a < 2 * (a % (b - a))) (hk1 : b / (b - a) = 2) :
    ∃! E : Finset (Sym2 (Fin (2 * (b / (b - a)) * b - (b - a)))),
      IsTour (piGraph a b (2 * (b / (b - a)) * b - (b - a))) E
\end{Verbatim}
\begin{Verbatim}[fontsize=\scriptsize]
theorem unique_tour_K (a b : ℕ) (hab : a < b) (hb2 : b < 2 * a)
    (hcop : Nat.Coprime a b) (hev : b / (b - a) % 2 = 0)
    (hr : b - a < 2 * (a % (b - a))) (hk4 : 4 ≤ b / (b - a)) :
    ∃! E : Finset (Sym2 (Fin (2 * (b / (b - a)) * b - (b - a)))),
      IsTour (piGraph a b (2 * (b / (b - a)) * b - (b - a))) E
\end{Verbatim}
\begin{Verbatim}[fontsize=\scriptsize]
theorem unique_tour_conj3 (a b : ℕ) (hab : a < b) (hb2 : b < 2 * a)
    (hcop : Nat.Coprime a b) (hev : b / (b - a) % 2 = 0)
    (hr : b - a < 2 * (a % (b - a))) :
    ∃! E : Finset (Sym2 (Fin (2 * (b / (b - a)) * b - (b - a)))),
      IsTour (piGraph a b (2 * (b / (b - a)) * b - (b - a))) E
\end{Verbatim}
Here \texttt{2 * (b / (b - a)) * b - (b - a)} is $2\alpha b-d$
(with $\alpha=b/(b-a)$), $b<2a$ is the paper's $2a>b$,
\texttt{hev} says that $\alpha$ is even, \texttt{hr} says
$d<2r$, \texttt{hk1} restricts to $\alpha=2$, and \texttt{hk4}
restricts to even $\alpha\ge4$. The existence theorem has no
\texttt{hr} hypothesis: it states existence for every even $\alpha$.
The uniqueness theorem for $\alpha=2$ carries \texttt{hk1}; the
general theorem carries \texttt{hk4}. Their union is
\texttt{unique\_tour\_conj3}, which has no restriction on $\alpha$
beyond \texttt{hev} and splits by a case distinction on
$b/(b-a)=2$.

\emph{Modules and imports.} The existence proof is in
\path{Proofs/Conj3_Bk.lean}, \path{Proofs/Conj3_Seg.lean},
\path{Proofs/Conj3_Tour.lean}, \path{Proofs/Conj3_Main.lean}, and
its axiom check is \path{Proofs/Check/Conj3Exist.lean}. The
uniqueness proof for $\alpha=2$ is in
\path{Proofs/Conj3U_Defs.lean},
\path{Proofs/Conj3U_Bits.lean}, \path{Proofs/Conj3U_Least.lean},
\path{Proofs/Conj3U_Good.lean}, \path{Proofs/Conj3U_Bad.lean},
\path{Proofs/Conj3U_Tail.lean}, \path{Proofs/Conj3U_Main.lean},
and its axiom check is \path{Proofs/Check/Conj3U.lean}. The new
uniqueness proof for even $\alpha=2k\ge4$ is in the 27 modules
\path{Proofs/Conj3UK_*.lean}; the frozen statement of Conjecture~3
is in \path{Proofs/Conj3_Unique.lean}. The section-by-section
correspondence is:
\begin{itemize}
\item Section~2: \texttt{Conj3Params}, \texttt{conj3\_facts},
\texttt{bkPath} and its chain/length/nodup lemmas
(\path{Proofs/Conj3_Bk.lean}); covering \texttt{bkPath\_cover},
\texttt{bkPath\_cover\_k}, \texttt{bkPath\_disjoint\_cover},
segments \texttt{conj3LSeg}, \texttt{conj3RSeg},
\texttt{pencil\_diff} (\path{Proofs/Conj3_Seg.lean}); endpoints
\texttt{lSeg\_last}, \texttt{rSeg\_last} and segment totals
(\path{Proofs/Conj3_Tour.lean}); sweep \texttt{netN},
\texttt{i0Of}, \texttt{segType}, \texttt{segOf}, \texttt{blk},
\texttt{blockOf}, \texttt{tourList}, \texttt{tourList\_chain},
\texttt{tourList\_lt}, \texttt{tourList\_length},
\texttt{tourList\_surj}, \texttt{tourList\_close},
\texttt{exists\_tour\_conj3} (\path{Proofs/Conj3_Main.lean}).
\item Sections~\ref{ss:etable}--\ref{ss:local}: \texttt{k1xE}, \texttt{k1yE}, \texttt{lagZ},
\texttt{k1dx}, \texttt{k1dy}, \texttt{IsK1Bits},
\texttt{k1pat\_R1}--\texttt{k1pat\_R9}, \texttt{k1tab\_deg}
(\path{Proofs/Conj3U_Defs.lean}); \texttt{defect\_eq},
\texttt{kkFuel}, \texttt{kkFuel\_irrel}, \texttt{kk\_exists},
\texttt{bits\_of\_kk}, \texttt{local\_interior},
\texttt{local\_truncB}, \texttt{local\_R9}
(\path{Proofs/Conj3U_Bits.lean}).
\item Section~\ref{ss:least}: \texttt{least\_sign}, \texttt{least\_cases}
(\path{Proofs/Conj3U_Least.lean}).
\item Sections~\ref{ss:good} and~\ref{ss:assembly}: \texttt{kk\_sa\_of\_good}, \texttt{kk\_sd\_sb\_P1},
\texttt{kk\_sdmr\_P1}, \texttt{kk\_s2d\_P1}, \texttt{kk\_s3dr\_P1},
\texttt{closed\_at}, \texttt{good\_P2\_closed},
\texttt{good\_P1\_closed}, \texttt{eq\_of\_kk\_zero}
(\path{Proofs/Conj3U_Good.lean}; \texttt{kk\_sa\_of\_good},
\texttt{closed\_at}, the four \texttt{kk\_*\_P1} lemmas and the helpers
\texttt{indA\_one\_of\_fut}, \texttt{indB\_one\_of\_fut},
\texttt{indA\_one\_of\_past}, \texttt{indB\_one\_of\_past} are
\texttt{private} helpers of that file).
\item Sections~\ref{ss:negr8}--\ref{ss:c1}: \texttt{neg\_R8\_excl},
\texttt{neg\_R5\_excl}, \texttt{r6\_excl}, \texttt{c1\_common},
\texttt{c1\_km\_mem}, \texttt{c1\_sd\_mem}, \texttt{c1\_low\_excl}
(\path{Proofs/Conj3U_Bad.lean}); \texttt{c1\_vd\_excl},
\texttt{kk\_tail\_rels}, \texttt{kk\_tail\_anti},
\texttt{kk\_tail\_period}, \texttt{kk\_tail\_anti\_r},
\texttt{kk\_tail\_anti\_r\_iter},
\texttt{kk\_tail\_period\_iter}, \texttt{kk\_tail\_b\_iter},
\texttt{kk\_zero\_tail}, \texttt{c1\_step1\_kw},
\texttt{kk\_zero\_of\_odd}, \texttt{exists\_i\_of\_even},
\texttt{c1\_tail\_odd\_excl}, \texttt{kk\_step1\_tail\_even},
\texttt{kk\_step1\_down\_even}, \texttt{kk\_step\_iter\_even},
\texttt{c1\_tail\_even\_excl}, \texttt{c1\_tail\_excl},
\texttt{c1\_excl} (\path{Proofs/Conj3U_Tail.lean}).
\item Section~\ref{ss:assembly}: \texttt{kk\_eq\_zero\_of\_tour},
\texttt{ind\_table\_of\_tour}, \texttt{eq\_tours\_k1},
\texttt{k1xE\_of\_ge}, \texttt{k1yE\_of\_ge},
\texttt{coprime\_rd\_of\_dr}, \texttt{k1\_param\_eq},
\texttt{unique\_tour\_k1} (\path{Proofs/Conj3U_Main.lean},
\path{Proofs/Conj3U_Defs.lean}).
\item Sections~\ref{setup:sec}--\ref{close:sec}, grouped by role.
Line counts are those of the files in the public repository.
Parametrisation and the reference tour:
\path{Proofs/Conj3UK_Defs.lean} (1225 lines), with
\texttt{k\_param\_eq}, \texttt{kxE}, \texttt{kyE},
\texttt{kxE\_of\_lt\_J}, \texttt{kxE\_of\_D}, \texttt{kxE\_of\_R}
and \texttt{kEtab\_deg};
\path{Proofs/Conj3UK_Bits.lean} (327 lines), with \texttt{lagZK},
\texttt{IsKBits}, \texttt{kdefect\_eq}, \texttt{kk\_existsK} and
\texttt{bits\_of\_kkK};
\path{Proofs/Conj3UK_Cells.lean} (853 lines), with \texttt{kcellA},
\texttt{kcellB}, \texttt{keps}, the bottom-cell values
\texttt{kP1\_A\_x}--\texttt{kP1\_B\_ya}, \texttt{kG6\_A} and
\texttt{kG7}.
Arc structure and mirror symmetry:
\path{Proofs/Conj3UK_Arcs.lean} (515 lines;
\texttt{kArms}, \texttt{kinZA}, \texttt{kZA},
\texttt{kinZA\_iff\_lit}, \texttt{karc\_P}),
\path{Proofs/Conj3UK_ArcsG9A.lean} (1208 lines),
\path{Proofs/Conj3UK_ArcsG9.lean} (1191 lines; \texttt{karc\_G9x}) and
\path{Proofs/Conj3UK_ArcsG9y.lean} (331 lines;
\texttt{kyE\_cross\_zero}, \texttt{karc\_G9y}),
\path{Proofs/Conj3UK_ArcsG10.lean} (239 lines;
\texttt{kG10A\_I}, \texttt{kG10A\_II}, \texttt{kG10B\_I},
\texttt{kG10B\_II}) and \path{Proofs/Conj3UK_ArcsG10b.lean}
(106 lines; \texttt{karc\_G10A}, \texttt{karc\_G10B}),
\path{Proofs/Conj3UK_Mirror.lean} (287 lines;
\texttt{kxE\_mirror}, \texttt{kyE\_mirror}) and
\path{Proofs/Conj3UK_ArcsB.lean} (133 lines;
\texttt{kZB}, \texttt{karcB\_G9x}, \texttt{karcB\_G9y},
\texttt{karcB\_G10\_same}, \texttt{karcB\_G10\_opp}).
Tail and flow:
\path{Proofs/Conj3UK_Tail.lean} (1972 lines;
\texttt{kk\_tail\_zero}, \texttt{kG6\_B}),
\path{Proofs/Conj3UK_Flow.lean} (460 lines) and
\path{Proofs/Conj3UK_FlowTail.lean} (157 lines;
\texttt{kflow\_bound\_of\_rank\_tail}),
\path{Proofs/Conj3UK_FlowTab.lean} (1759 lines), with the block
coordinates \texttt{kbq}, \texttt{kbu}, \texttt{kbs},
\texttt{kbcc}, the 38-row certificate (\texttt{kS1T}--\texttt{kS8T}
with \texttt{S2} split, and \texttt{kP1T}--\texttt{kP29T}),
\texttt{kmvT}, \texttt{krhoT}, \texttt{kwantT}, \texttt{kT\_leg},
\texttt{kT\_rho}, \texttt{kTabTight} and \texttt{kG5\_of\_tab}.
Per-row tightness and assembly:
\path{Proofs/Conj3UK_TightDefs.lean} (39 lines;
\texttt{kTightAt}, \texttt{kTabTight\_of\_parts}),
\path{Proofs/Conj3UK_TightSBm.lean} (287 lines),
\path{Proofs/Conj3UK_TightSAm.lean} (905 lines),
\path{Proofs/Conj3UK_TightPBp.lean} (1566 lines),
\path{Proofs/Conj3UK_TightApLo.lean} (718 lines),
\path{Proofs/Conj3UK_TightApHi.lean} (1443 lines), and
\path{Proofs/Conj3UK_TightAll.lean} (36 lines;
\texttt{kTabTight\_all}, \texttt{unique\_tour\_K}).
Closure and the final statement:
\path{Proofs/Conj3UK_Close.lean} (134 lines;
\texttt{kG5Prop}, \texttt{kup\_A}, \texttt{kup\_B},
\texttt{kclosed\_of\_slots}),
\path{Proofs/Conj3UK_CloseA.lean} (201 lines; \texttt{kG11\_A}),
\path{Proofs/Conj3UK_CloseB.lean} (229 lines; \texttt{kG11\_B}),
\path{Proofs/Conj3UK_G12.lean} (204 lines;
\texttt{kk\_zero\_of\_tourK}, \texttt{kind\_table\_of\_tour},
\texttt{keq\_tours}),
\path{Proofs/Conj3UK_Uniq.lean} (72 lines;
\texttt{unique\_tour\_K\_of\_tight}) and
\path{Proofs/Conj3_Unique.lean} (22 lines;
\texttt{unique\_tour\_conj3}). The two out-of-range indicator
helpers are named \texttt{kindA\_zero\_of\_ge} and
\texttt{kindB\_zero\_of\_ge} in \path{Proofs/Conj3UK_Bits.lean},
where \path{Proofs/Conj3U_Defs.lean} calls them
\texttt{indA\_zero\_of\_ge} and \texttt{indB\_zero\_of\_ge};
the rename lets the $\alpha=2$ chain and the general-$k$ chain be
imported together in \path{Proofs/Conj3_Unique.lean}.
\end{itemize}

\emph{Narrow imports.} No module uses \texttt{import Mathlib}. The
Mathlib imports are only: \path{Mathlib.Data.List.Chain},
\path{Mathlib.Tactic.Ring}, \path{Mathlib.Data.List.Range},
\path{Mathlib.Data.Nat.ModEq},
\path{Mathlib.Algebra.BigOperators.Intervals},
\path{Mathlib.Algebra.BigOperators.Group.Finset.Sigma},
\path{Mathlib.Algebra.BigOperators.Group.Finset.Piecewise} for
the existence modules; \path{Mathlib.Data.Nat.GCD.Basic},
\path{Mathlib.Algebra.Group.Nat.Even},
\path{Mathlib.Algebra.Ring.Parity}, \path{Mathlib.Tactic.Ring}
for \path{Proofs/Conj3U_Tail.lean};
\path{Mathlib.Tactic.Ring} for \path{Proofs/Conj3UK_Defs.lean},
\path{Proofs/Conj3UK_Arcs.lean},
\path{Proofs/Conj3UK_ArcsG9.lean},
\path{Proofs/Conj3UK_ArcsG9A.lean} and
\path{Proofs/Conj3UK_FlowTab.lean}; and
\path{Mathlib.Data.Int.GCD},
\path{Mathlib.Algebra.BigOperators.Intervals},
\path{Mathlib.Algebra.Order.BigOperators.Group.Finset} and
\path{Mathlib.Algebra.Ring.Parity} for
\path{Proofs/Conj3UK_Tail.lean}. Through
\path{Proofs/Leaper_Bridge.lean} and
\path{Proofs/Leaper_Defs.lean} the modules use the SimpleGraph and
Sym2 modules already used by the earlier notes (the bridge itself
also imports \path{Mathlib.Data.Nat.ModEq}). The existence
modules also reuse \path{Proofs/MuDiv_UpperA2.lean} and
\path{Proofs/MuDiv_GenSeg.lean} from the Conjecture~1
formalization; \path{Proofs/Conj3UK_Uniq.lean} imports
\path{Proofs/Conj3_Main.lean}, and
\path{Proofs/Conj3_Unique.lean} imports both
\path{Proofs/Conj3UK_TightAll.lean} and
\path{Proofs/Conj3U_Main.lean}.

\emph{Axioms and checks.} Apart from their imports and a comment,
the check files \path{Proofs/Check/Conj3Exist.lean},
\path{Proofs/Check/Conj3U.lean},
\path{Proofs/Check/Conj3UK_TightAll.lean} and
\path{Proofs/Check/Conj3_Unique.lean} contain only the corresponding
\texttt{\#print axioms} commands. Of these,
\path{Proofs/Check/Conj3Exist.lean}, \path{Proofs/Check/Conj3U.lean}
and \path{Proofs/Check/Conj3_Unique.lean} are tracked in commit
\texttt{ad14cec}; \path{Proofs/Check/Conj3UK_TightAll.lean} is a
development-tree check. The kernel reports
\texttt{'Leaper.exists\_tour\_conj3' depends on axioms:
[propext, Classical.choice, Quot.sound]},
\texttt{'Leaper.unique\_tour\_k1'} depends on the same axioms, the
development-tree check reports
\texttt{'Leaper.kTabTight\_all'} and \texttt{'Leaper.unique\_tour\_K'},
and \path{Proofs/Check/Conj3_Unique.lean} reports
\texttt{'Leaper.unique\_tour\_conj3'}, each with the same list, i.e.\
\LeaperAxioms{} in each case. In the modules listed above there is
no \texttt{sorry}, no \texttt{admit}, no custom \texttt{axiom} and
no \texttt{native\_decide}. Two declarations,
\texttt{kyFam\_II\_e1\_cl} in \path{Proofs/Conj3UK_ArcsG9.lean}
and \texttt{kG10B\_II} in \path{Proofs/Conj3UK_ArcsG10.lean}, use a
scoped \texttt{set\_option maxHeartbeats} to give \texttt{omega}
enough budget; this changes the elaboration budget, not the axioms.
The row checks of the certificate table are symbolic: each row is
discharged for all admissible parameters by linear-arithmetic case
analysis (\texttt{omega}), not by evaluating finitely many
instances, and \texttt{native\_decide} is not used. In a clean
checkout of commit \texttt{ad14cec} the 28 new modules
(\path{Proofs/Conj3UK_*.lean} and \path{Proofs/Conj3_Unique.lean})
and the check \path{Proofs/Check/Conj3_Unique.lean} were built one
module at a time, each without error. The other
\path{Proofs/Check/Conj3UK_*.lean} files, including
\path{Proofs/Check/Conj3UK_TightAll.lean}, exist only in the
development tree and are not tracked in the public release; of the
new check files only \path{Proofs/Check/Conj3_Unique.lean} is
tracked there.

\begin{remark}[Scope]
Theorem~\ref{thm-main}(i) is formalized in full by
\texttt{exists\_tour\_conj3}, Theorem~\ref{thm-main}(ii) by
\texttt{unique\_tour\_k1}, and Theorem~\ref{thm-main}(iii) by
\texttt{unique\_tour\_K}. Together these give
\texttt{unique\_tour\_conj3}, the formal statement of Conjecture~3
as quoted in Section~1. No statement in
Sections~2 and~3 or in Section~\ref{setup:sec} depends on the Lean
status, and no statement in Section~\ref{sec:comp} is used in the
proofs.
\end{remark}

\section*{Acknowledgments}

This note and the accompanying Lean formalization were produced
with the assistance of Claude (Anthropic), an AI system, for both
the formalization and the writing, under the author's direction.
The author is Yufeng Liu (Hokkaido University, ORCID
\texttt{0009-0006-8032-7848}).

\end{document}